\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb}
\usepackage[protrusion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}

\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{linkblue}{RGB}{16,76,130}
\definecolor{edgeblue}{RGB}{12,101,162}
\definecolor{poleorange}{RGB}{177,66,17}
\usepackage[unicode,colorlinks,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={First exit in delayed Hopf bifurcation with weak complex diffusion},
  pdfauthor={Haibo Lu},pdfsubject={Nonlinear first exit in a slowly swept complex Ginzburg--Landau equation},
  pdfkeywords={delayed Hopf bifurcation, first exit, weak diffusion, complex Ginzburg-Landau equation}}
\pdftrailerid{}
\newcommand{\mapMathSizes}[2]{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\mapMathSizes{parenleft}{0028}\mapMathSizes{parenright}{0029}
\mapMathSizes{bracketleft}{005B}\mapMathSizes{bracketright}{005D}
\mapMathSizes{braceleft}{007B}\mapMathSizes{braceright}{007D}
\mapMathSizes{angbracketleft}{27E8}\mapMathSizes{angbracketright}{27E9}
\mapMathSizes{radical}{221A}
\pdfglyphtounicode{vextendsingle}{007C}\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{summationtext}{2211}\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{integraltext}{222B}\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{hatwide}{02C6}\pdfglyphtounicode{tildewide}{02DC}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\od}{\mathrm{o}}
\newcommand{\ev}{\mathrm{e}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\sref}[1]{Section~\ref{#1}}
\newcommand{\thm}[1]{Theorem~\ref{#1}}
\newcommand{\lem}[1]{Lemma~\ref{#1}}
\newcommand{\prop}[1]{Proposition~\ref{#1}}
\newcommand{\cor}[1]{Corollary~\ref{#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{#1}}
\newcommand{\smax}{s_\infty(\rho)}
\newcommand{\srms}{s_2(\rho)}
\begin{document}
\title[First exit in delayed Hopf bifurcation]{First exit in delayed Hopf bifurcation\\
with weak complex diffusion}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{}
\begin{abstract}
A dissipative cubic can advance the first exit from a fixed
neighborhood of zero during slow passage through a Hopf bifurcation.
We prove this for a complex Ginzburg--Landau equation on the circle
with weak complex diffusion and a prescribed analytic source.
Two waves with wave numbers of order $\varepsilon^{-1/2}$ grow
first, where $\varepsilon$ is the sweep rate. They saturate at
vanishing amplitude. Their interaction with the forced response
excites a low-frequency oscillation that reaches a fixed level
earlier than the linear solution by a slow time of order
$\varepsilon^{3/4}\log(1/\varepsilon)$. We express the first supremum
exit in terms of complex singularities of the two wave amplitudes.
At this exit the root mean square still tends to zero.
For small fixed levels the additional delay in slow time is of
order $\varepsilon^{3/4}$, with coefficient given by a spatial quantile.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

In slow passage through a Hopf bifurcation an oscillation can
remain small long after the equilibrium loses stability
\cite{ber,neish09,shishkova}. If the parameter $s$ increases
at rate $\eps$ in physical time, a delay is long when the
solution stays small over a positive interval of $s$ independent
of $\eps$. In a spatially extended system there are two questions
even after one has located the first growing Fourier modes.
Do these modes carry the solution out of a fixed neighborhood?
How much longer must we wait for the root mean square
to reach the same level as the maximum?

On the circle $\T=\R/(2\pi\Z)$ we consider the complex field $u(s,X)$ given by
\begin{equation}\label{eq:local}
 \begin{gathered}
 \eps u_s=(s-\ii)u+\eps(R-\ii D)u_{XX}
                    +b|u|^2u+\sqrt\eps f(X),\qquad u(-T,X)=0,\\
 f(X)=\sum_{j\in\Z}\widehat f_j\ee^{\ii jX},\qquad
 \widehat f_j=\frac{\mu\ee^{-\sigma|j|}}{(1+|j|)^4},\qquad
 0<R<D,\quad \mu,\sigma>0 .
 \end{gathered}
\end{equation}
The source is analytic for $|\im X|<\sigma$. Our main result
concerns the dissipative sign
\begin{equation}\label{eq:negative}
 b=-\beta,\qquad \beta=1+\ii\chi,\quad \chi\in\R,\qquad
 p=R/D,\quad \Lambda=p-\ii .
\end{equation}
For $\re b<0$ this normalization amounts to multiplying $u,\mu$
and the observed level by $\sqrt{-\re b}$ and taking
$\chi=\im b/\re b$. We require $|\chi|$ to be sufficiently small.
Choose $p<q<1$ and a fixed entry time $-T$ with $T>1$ such that
\begin{equation}\label{eq:entryT}
 \frac{q(p+1)}{T-1}
 <\min\left\{\frac p2,\frac1{2(1+q(p+1))}\right\}.
\end{equation}
For $j=\infty,2$ let
\[
 s_j(\rho)=\inf\{s\ge0:\|u(s,\cdot)\|_j=\rho\},\qquad
 \|u\|_\infty=\max_{X\in\T}|u(X)|,\qquad
 \|u\|_2^2=\frac1{2\pi}\int_\T |u(X)|^2\dd X .
\]
We use $+\infty$ for a missing hit.

For fixed $\eps>0$ the unforced frozen equation first loses
stability at $s=0$ on the constant mode. Its spatially uniform
periodic solutions for small $s>0$ have modulus $\sqrt s$.
The spectral gap in real parts to the next modes is only $\eps R$.
In fact the linear multiplier on mode $j$ is $s-\zeta_j$, where
\begin{equation}\label{eq:freq}
  \omega_j=1-D\eps j^2,\qquad
  \zeta_j=p(1-\omega_j)+\ii\omega_j .
\end{equation}
The rotation almost stops near $|j|=(D\eps)^{-1/2}$.
Although the source has exponentially small coefficients there,
two bands near these wave numbers grow first. We prove that they
remain small while a new oscillation, slowly varying in space
on the scale of their wavelength, grows to order one.

\subsection{Two exit times}
At each sweep rate we can calculate the leading terms of
both exit times from the Fourier data. Write $\eta=\eps^{1/4}$, $\delta=\eta^2$ and $L=\log(1/\eta)$. Set
\begin{equation}\label{eq:clock}
 \begin{gathered}
 c=1-p^2,\qquad H=\sqrt{2\sigma/\sqrt D},\qquad
 M=H/\sqrt c,\qquad B=cM,\qquad Y=\pi/(2M),\\
 s_0=p+B\eta-\tfrac14 pH^2\eta^2+\tfrac{15}{2M}\eta^3L,
 \qquad t=(s-s_0)/\eta^3.
 \end{gathered}
\end{equation}
For small $\eta$ take $N$ to be a nearest odd integer to
$k_0=\sqrt{1-pM\eta}/(\sqrt D\,\delta)$, breaking ties by the
smaller integer, and put $J=(N-1)/2$. Define the incident waves by
\begin{equation}\label{eq:incident}
 d_j=\sqrt{2\pi/\eta}\,\widehat f_j
      \exp\left(\frac{(s_0-\zeta_j)^2}{2\eps}\right),\qquad
 C_\pm(X)=\sum_{|m|\le J}d_{\pm N+m}\ee^{\ii mX}.
\end{equation}
The phases in this sum matter. With $P=|C_+(X)|^2$ and
$Q=|C_-(X)|^2$, set
\begin{equation}\label{eq:g}
 \begin{gathered}
 \mathcal T(P,Q)=\frac12\int_0^1
     \frac{\sqrt v\dd v}{\sqrt{(P-Q)^2v+4PQ}},\qquad
 t_X=\frac{\log(2M\mathcal T(P,Q))}{2M},\\
 t_*=\min_X t_X,\qquad g(X)=t_X-t_*,\qquad
 F_\eta(h)=\frac{|\{X:g(X)\le h\}|}{2\pi}.
 \end{gathered}
\end{equation}
At a common zero take $t_X=+\infty$. For $0<r<1$ write
$h_\eta(r)=\inf\{h:F_\eta(h)\ge r\}$.
When finite, $t_X$ is the real part of a singularity of the
wave amplitudes at imaginary height $Y$. The minimum determines
the first supremum hit to leading order through the time
\begin{equation}\label{eq:sa}
 s_a=s_0+\eta^3(t_*+Y/p).
\end{equation}
The root mean square depends on the length of the region in
which the low frequencies have already grown.

\begin{theorem}\label{thm:switch}
Fix $D,R,\sigma,\mu,q,T$ as in \eqref{eq:local}--\eqref{eq:entryT}.
Then $t_*=O(1)$. There exist $\chi_0,h_1>0$ and
$0<\rho_0<\sqrt p$ such that for \eqref{eq:negative} with
$|\chi|\le\chi_0$ the following hold as $\eps\downarrow0$.
\begin{enumerate}
\item[(1)] For each fixed $0<\rho\le\sqrt p$ the first supremum hit
exists and
\begin{equation}\label{eq:firstmax}
 \smax=s_a+O_\rho(\eps L),\qquad
 \sup_{-T\le s\le\smax}\|u(s,\cdot)\|_2=o(1).
\end{equation}
\item[(2)] Uniformly for $0\le h\le h_1$,
\begin{equation}\label{eq:distribution}
 \|u(s_a+\eta^3h,\cdot)\|_2^2=p F_\eta(h)+o(1).
\end{equation}
For each fixed $0<\rho\le\rho_0$ the first root-mean-square
hit exists and
\begin{equation}\label{eq:qexit}
 \begin{gathered}
 \srms=s_a+\eta^3 h_\eta(\rho^2/p)+O_\rho(\eps L),\\
 0<\liminf_{\eta\downarrow0} h_\eta(\rho^2/p)
 \le\limsup_{\eta\downarrow0} h_\eta(\rho^2/p)<h_1 .
 \end{gathered}
\end{equation}
\end{enumerate}
The estimates are uniform in $\chi$ on the stated interval
for each fixed $p\in(0,1)$.
\end{theorem}

In particular, both hits tend to $p$ for small fixed $\rho$, but
$\srms-\smax\asymp_\rho\eps^{3/4}$. In the original units the
upper level $\sqrt p$ in \eqref{eq:firstmax} is
$\sqrt{p/(-\re b)}$. The quantile uses the phases in \eqref{eq:incident}
at each sweep rate. For $b=0$ we obtain the later exit
times of \prop{prop:lin},
\begin{equation}\label{eq:linpreview}
 s_j^{\rm lin}(\rho)=s_0+\eta^3\left(\frac{L}{2M}+O_\rho(1)\right),
 \qquad j=\infty,2 .
\end{equation}
Thus the dissipative reaction advances each hit by
$\eta^3L/(2M)+O_\rho(\eta^3)$ in the common range of levels.

At the next order one can distinguish the effects of
different harmonics. Write
\begin{equation}\label{eq:switchpars}
 \Gamma=\frac{3p-4\chi-p\chi^2}{144(1+p^2)},\qquad
 s_c=s_a+\eps\left(\frac8{3p}-\Gamma\right)L .
\end{equation}
Outside a finite set $\mathcal P\subset(0,1)$ of diffusion ratios
defined in \eqref{eq:exception}, we obtain
\begin{equation}\label{eq:ordinary}
 \smax=s_c+O_\rho(\eps)\quad(0<\rho<\sqrt p),\qquad
 s_\infty(\sqrt p)=s_c+\frac{\eps}{2p}L+O(\eps).
\end{equation}
For every $p$ we give a formula with error $o_\rho(\eps)$
for the supremum hit, including the endpoint $\sqrt p$.
It involves a low-frequency amplitude computed before the rapid
growth. The corresponding error for small fixed root-mean-square
levels is $O_\rho(\eps)$, improving to $o_\rho(\eps)$ off
$\mathcal P$ (\thm{thm:resolved}). The restriction on $p$ in
\eqref{eq:ordinary} concerns possible destructive interference
in this amplitude.

\subsection{Long delay in evolution equations}
For infinite-dimensional fast systems, Avitabile, Desroches,
Veltz and Wechselberger \cite[Section~5.2, in particular
Lemma~5.6 and the discussion after Remark~5.7]{advw}
reduce a problem with a simple imaginary pair to a finitely
smooth normal form. They explain on p.~5740 why loss of
analyticity in the reduction leaves the question of long delay
open. For an isolated pair with a uniformly stable complement,
a long delay for analytic semilinear parabolic equations under
local entry hypotheses is obtained in \cite[Theorem~2.6]{lu}.
In \eqref{eq:local} the number of weakly damped modes near the
crossing grows without bound. The proof of \thm{thm:switch}
uses the diffusion symbol, the specified source and the zero
initial data at $-T$.

Kaper and Vo \cite[(5)--(9) and Fig.~4]{kv} relate their buffer
curve for a Gaussian source to the concentration of energy in
low modes. At fixed diffusivity they neglect terms of order
$\eps^2 j^4$ at wave number $j$ in deriving their equation~(7).
Here $\eps^2 j^4\asymp1$ in the bands near $|j|=(D\eps)^{-1/2}$.

Goh, Kaper and Vo \cite{gkv22,gkv25} study spatial variation
of the delay by means of buffer curves and surfaces.
After conjugation, the differential
expression in \eqref{eq:local} agrees with the base scaling in the real-line problem
\cite[(1.1)]{gkv22} at frequency one, diffusivity $R+\ii D$
and cubic phase coefficient $-\chi$. The complex heat evolution
of the source in \cite[(2.6) and the discussion following
it]{gkv22} requires analytic continuation in time. In the periodic problem its Fourier
multipliers at complex time $z$ are $\exp(-(R+\ii D)zj^2)$.
When $\re((R+\ii D)z)<0$, the decay $\exp(-\sigma|j|)$ in
\eqref{eq:local} cannot compensate for their growth. We use
different integration paths for different $j$ and control their
products on one common domain. The nonlinear iteration in
\cite[Section~6]{gkv22} is described as formal in
\cite[Section~11.3]{gkv22}. See also the end of
\cite[Section~2]{gkv25} and the linear memory and buffer
surfaces in \cite[Section~3]{gkv25}.

For analytic ordinary differential equations, Christensen and
Kristiansen \cite[Theorem~1.2 and Corollary~1.5]{ck}
relate maximal delay to splitting near a complex zero of
a fast eigenvalue. In \cite[Theorem~1]{n26}, Neishtadt uses
a complex singularity of the continued equilibrium to locate
a buffer point. In \eqref{eq:local} the singularities relevant
to the nonlinear exit arise in the amplitudes of the waves
generated during the sweep.

The analysis of the incident waves in \cite[Sections~2--4]{modes}
covers both signs of $\re b$. When $\re b>0$ the waves themselves
produce a fixed small supremum hit \cite[Theorems~2.1 and 7.6]{modes}.
For the dissipative sign \eqref{eq:negative} their coupled
amplitudes are bounded on the real axis. With $T$ sufficiently
large, the PDE solution then satisfies $\|u(s)\|_\infty=O(\sqrt\eta)$
on $0\le s\le s_0+\eta^3(t_*+\ell_1)$ for some fixed $\ell_1>0$
\cite[Proposition~4.2]{modes}.
We include the entrance estimates from \cite{modes} and follow
the subsequent transfer to low frequencies through the first
hit in each norm.

\subsection{How the low frequencies grow}
The waves on the time scale $t$ have the form
$\sqrt\eta\,\ee^{\pm\ii NX}a_\pm(t,X)$. Their leading
amplitudes satisfy
\begin{equation}\label{eq:pair}
 \begin{gathered}
 \dot a_\pm=\lambda a_\pm-\beta a_\pm(|a_\pm|^2+2|a_\mp|^2),
 \qquad \lambda=M(1-\ii p),\\
 \lim_{t\to-\infty}\ee^{-\lambda t}a_\pm(t,X)=C_\pm(X).
 \end{gathered}
\end{equation}
The two placements of a wave in the unbarred factors of
$u^2\bar u$ account for the coefficient two.
Odd harmonics alone cannot produce the constant harmonic of
the fast angle $NX$. The source supplies an even component.
The cubic terms coupling it to the waves include
$2a_+a_-$ times its reflection.

Near the earliest singularities $t_X+\ii Y$ of \eqref{eq:pair},
the low frequencies have leading exponential
$\exp(\Lambda(t-t_X-\ii Y)/\eta)$. Its modulus is one
on the line of slope $-p$ through the singularity. This line
meets the real axis at $t_X+Y/p$. The third harmonics shift
the relevant time by $-\eta\Gamma L$ on the $t$ scale.
Just before this shifted point we separate a free oscillation
from a larger forced term of order $\eta^2$. We divide the
free amplitude by $\eta^{8/3}$. Growth at rate $p$ in physical
time from this scale accounts for $8\eps L/(3p)$ in
\eqref{eq:switchpars}.

The scale alone would give no upper bound on the first exit
time if the free oscillation could vanish throughout a spatial
interval. We relate its coefficient to a singularity of an
inverse Laplace transform. A rational enclosure for one
coefficient, together with variation of the incident phase,
bounds the order of any spatial cancellation. After amplification,
the squared modulus approaches $p$ where the transition has
occurred. This gives the factor $p$ in \eqref{eq:distribution}.

\noindent\textbf{Organization.}
\sref{sec:entrance} derives the incident data and proves
\eqref{eq:linpreview}, with the contour estimates in
Appendix~\ref{sec:cut}. Sections~\ref{sec:pair} and
\ref{sec:jets} follow the complex amplitudes and control all
spatial harmonics up to the real section. In \sref{sec:radiation}
we use an inverse Laplace transform and the coefficient bound
\eqref{eq:arcbound} on the full diffusion arc (Appendix~\ref{sec:arc})
to prove the uniform amplitude bound \eqref{eq:nonzeroq} for
$p\notin\mathcal P$. In \sref{sec:moving} we bound the order of
spatial cancellation for every fixed $0<p<1$.
Sections~\ref{sec:growth} and \ref{sec:switch}
compare the growth to the real PDE and determine the first hits.

\noindent\textbf{Conventions and notation.}
We use mild solutions. Write $\av u=(2\pi)^{-1}\int_\T u\dd X$
and $\widehat u_j=\av{u\ee^{-\ii jX}}$. In complex time and space
an overbar on real data continues by analytic reflection.
In evolution equations we treat the reflected field as an
independent unknown. We write $\asymp$ for upper and lower
bounds by positive constant multiples. All limits in $\eps$
are through positive values. Constants may change from line to line.

\section{The two bands of incident waves}\label{sec:entrance}

When $b=0$, integration of a single Fourier coefficient from
$-T$ gives
\begin{equation}\label{eq:integral}
 \widehat u_j(s)=\frac{\widehat f_j}{\delta}
 \exp\left(\frac{(s-\zeta_j)^2}{2\eps}\right)
 \int_{-T}^s \exp\left(-\frac{(z-\zeta_j)^2}{2\eps}\right)\dd z .
\end{equation}
For $||j|-N|=O(1)$ the integral at $s=s_0$ is asymptotic
to $\sqrt{2\pi}\delta$. We first identify the cost of exciting
these modes. We then show that their linear coefficients
prescribe the past of \eqref{eq:pair} in the nonlinear problem.

\subsection{Balance of the Fourier exponent and the source}
Using \eqref{eq:freq} and completing a square in \eqref{eq:integral} gives
\begin{equation}\label{eq:square}
 \re\frac{(p+l\eta-\zeta_j)^2}{2\eps}
 =\frac{l^2/c-c(\omega_j/\eta-pl/c)^2}{2\delta}.
\end{equation}
At $l=B$ the maximum over the continuous variable $\omega_j$ is
$H^2/(2\delta)$ and occurs at $\omega_j=pM\eta$.
This gain equals the leading cost $\sigma |j|$ at $|j|=k_0$.
At this balance $s-\re\zeta_j\sim M\eta$, so the cubic is
comparable with linear growth already at amplitude $\sqrt\eta$.
The next terms in $s_0$ balance the lower order exponential
and polynomial factors in \eqref{eq:incident}.

The coefficients in each sum in \eqref{eq:incident} are
concentrated at bounded integer offsets. For $|m|\le J$,
with $c_1>0$ a constant that may decrease, we have
\begin{equation}\label{eq:lattice}
\begin{gathered}
 |d_{\pm N+m}|\le C\ee^{-c_1m^2},\qquad |d_N|\ge c_1,\\
 |d_{N+m}|^2=2\pi\mu^2D^4\exp(C_0-Q_0(N+m-\kappa_0)^2)
       +O(\eta L\ee^{-c_1m^2}),\\
 Q_0=4Dc,\qquad \kappa_0=k_0-H^2/(8\sqrt D),\qquad
 C_0=H^4(1+p^2)/(16c).
\end{gathered}
\end{equation}
To check the expansion let $j=N+m$,
$w=(\omega_j-pM\eta)/\delta$.
For $|j-k_0|\le1/\eta$ we have
$w=-2\sqrt D(j-k_0)+O(\eta|j-k_0|)$.
Inserting \eqref{eq:clock} in \eqref{eq:square} and using
$\sqrt{1-\omega_j}=1-\omega_j/2-\omega_j^2/8+O(\eta^3)$
gives
\[
 \log\frac{|d_j|^2}{2\pi\mu^2D^4}=
 p^2(w-H^2/4)^2-w^2+H^2w/2+H^2p^2M^2/8+
 O(\eta L(1+m^2)).
\]
The terms of order $\eta^{-1}$ and the logarithms cancel.
Completing the square gives \eqref{eq:lattice} on this range.
On the rest of the band use
$|\omega_j-pM\eta|\asymp\delta|j-k_0|$ in \eqref{eq:square},
with an $O(|j-k_0|)$ change in the spatial cost.

To pass from growth at one point to a spatial average we
need two properties of the lattice sums. Near the minimum of
$t_X$ both waves are present, and the level sets of $g$ are
thin uniformly in the lattice phases.
\begin{lemma}\label{lem:lattice}
The minimum $t_*$ in \eqref{eq:g} stays bounded. There are
$g_0,c_0>0$ and a positive integer $d_0$ such that on
$g\le 3g_0$ both $|C_\pm|\ge c_0$ and
$\max_{1\le j\le d_0}|\partial_X^j g|\ge c_0$.
On a uniform complex neighborhood of this set $g$ has a bounded
analytic continuation. Uniformly for $0\le h\le2g_0$ and
$0<v\le g_0$,
\begin{equation}\label{eq:sublevel}
 |\{X:|g(X)-h|\le v\}|\le C v^{1/d_0}.
\end{equation}
\end{lemma}

\begin{proof}
We give the argument of \cite[Lemma~6.1 and Corollary~6.4]{modes}
in two steps, keeping the dependence on $h$ uniform. By \eqref{eq:g},
$1/3\le(P+Q)\mathcal T\le1/2$ when $P+Q>0$. Thus the minimum
stays bounded by \eqref{eq:lattice} and Parseval.

\textbf{Step 1. Zeros of the data.}
Along subsequences $C_+$ converges on compact strips to
\[
 d\,\Theta(\ee^{Q_0\xi+\ii(\alpha+X)}),\qquad
 \Theta(z)=\sum_{m\in\Z}\mathfrak q^{m^2}z^m,\qquad \mathfrak q=\ee^{-Q_0/2-4\ii pD},
\]
where $d=\lim d_N\ne0$, $\xi=\lim(\kappa_0-N)$ and $\alpha$
is a limit modulo $2\pi$ of $2DN(s_0-p+2p\omega_N)$.
Indeed the phase difference from $d_N$ is
\[
 D(s_0-p+2p\omega_N)(2Nm+m^2)-pD^2\eps(2Nm+m^2)^2
 \pmod{2\pi}.
\]
The other limit is obtained by $X\mapsto-X$.
The identity $\Theta(\mathfrak q^2z)=(\mathfrak q z)^{-1}\Theta(z)$ gives a
difference of one in winding numbers at radii $r$ and $|\mathfrak q|^2r$
when the circles avoid zeros. The argument principle
therefore gives one simple zero in each intervening annulus.
Varying $r$ shows that all zeros in $\C\setminus\{0\}$ are simple.

Use $P,Q$ also for the squared moduli in a limit. A minimum
cannot occur with $P>0,Q=0$. For $v=Q/P>0$ small,
$2P\mathcal T\le1-c_1 v\log(1/v)$, since the integrand
$((1-v)^2+4v/u)^{-1/2}$ is at most one on $0<u\le1$ and
its deficit is at least $c_2 v/u$ on $4v\le u\le1$.
At distance $r$ from the zero we have $Q\asymp r^2$ and on
at least one side $P\ge P(0)-C r^2$ in a coordinate centered
at the zero. This contradicts minimality. Interchanging the
inputs gives the other case, and a common zero has infinite
time. Compactness proves the uniform lower bounds near the
minima. The integral in \eqref{eq:g} gives the analytic assertion
by reflection of the spatial functions.

\textbf{Step 2. Variation of the time.}
The limiting $\mathcal T$ cannot be constant on a real interval
with positive inputs. The entire extensions of $P,Q$ satisfy
$Q(X)=P(-X)$ and $|P|+|Q|\le C\exp(C|X|^2)$.
If $P=Q$ identically, $\mathcal T=1/(6P)$ and $P$ has complex
zeros by Step 1. Otherwise, on an interval with $P\ne Q$
and $\mathcal T=T_0$ integration in \eqref{eq:g} gives
\[
 \log(P/Q)=\frac{P^2-Q^2}{2PQ}-\frac{T_0(P-Q)^3}{PQ}=:F .
\]
Since $F'=P'/P-Q'/Q$ has at most simple poles, the meromorphic
function $F$ is entire and $\ee^F=P/Q$. The circular means
of $|\log|P||$ and $|\log|Q||$ on circles of radius $r$ about
an interior point are $O(1+r^2)$ by the upper bounds and
subharmonicity. Hence so is the mean of $|\re F|$.
If $F$ has Taylor coefficients $a_k$ at the center,
the $k$th Fourier coefficient of $\re F$ on the circle is
$a_kr^k/2$ for $k>0$. Thus $|a_k|\le C(1+r^2)r^{-k}$ and
$a_k=0$ for $k>2$. The polynomial $F$ is periodic by its
meromorphic expression, hence constant. By reflection and
positivity $P/Q=1$, a contradiction.

If the finite derivative bound failed, compactness with all
derivatives would give a limiting analytic time with all positive
derivatives zero at an interior point. This is excluded by Step 2.
We can therefore cover the relevant region by a bounded number
of intervals on each of which a single derivative of order
$1\le j\le d_0$ has absolute value at least $c_0/2$.
If the set in \eqref{eq:sublevel} has length $l>0$ in such an
interval, it contains $j+1$ points separated by $l/(3j)$,
by successive removal of intervals of this radius. The divided
difference of $g-h$ there has modulus at most $C_jv/l^j$ and
at least $c_0/(2j!)$ by Rolle's theorem. This proves the estimate.
\end{proof}

\subsection{The two wave amplitudes before the transition}
We next verify the time of divergence implicit in
\eqref{eq:g}. At a fixed spatial point, use stars for the
fields equal to $\bar a_\pm$ on the real axis.
Put $P(v)=\ee^{-2Mt}a_+a_+^*$ and
$Q(v)=\ee^{-2Mt}a_-a_-^*$. From \eqref{eq:pair} we obtain
\begin{equation}\label{eq:prod}
 P'=2P(P+2Q),\qquad
 Q'=2Q(Q+2P),\qquad v=-\ee^{2Mt}/(2M)
\end{equation}
with $P(0)=|C_+|^2$, $Q(0)=|C_-|^2$. These initial values are
the arguments of $\mathcal T$ in \eqref{eq:g}.
We recover the factor multiplying $\ee^{\lambda t}C_+$ by
exponentiating $\beta\int_0^v(P+2Q)\dd v$. Interchanging
$P,Q$ gives the other factor. These formulas give existence
and uniqueness with the specified past.

The products vanish identically at a common zero.
Otherwise write $D_0=P(0)-Q(0)$ and $J_0=4P(0)Q(0)$. As long as the products are finite, the
quantity $w=\exp(-2\int_0^v(P+Q)\dd v)$ satisfies
\begin{equation}\label{eq:inv}
 \begin{aligned}
 P-Q&=D_0/w,\qquad 4PQ=J_0/w^3,\qquad
 P+Q=\sqrt{D_0^2w+J_0}/w^{3/2},\\
 \mathcal T-v&=F(w),\qquad
 F(w)=\tfrac12\int_0^w \frac{\sqrt z\dd z}{\sqrt{D_0^2z+J_0}} .
 \end{aligned}
\end{equation}
These identities follow by differentiating the difference and
product and using $w(0)=1$. For real nonnegative inputs, $F$
increases from zero to infinity on the positive axis.

In particular $F(1)=\mathcal T(P(0),Q(0))$. At $v=\mathcal T$ the variable $w$ reaches zero
and the sum of the products diverges. At $v<0$ we have $w\ge1$.
On the real $t$ axis the squared moduli also satisfy
\[
 \frac{\mathrm d}{\mathrm dt}|a_j|^2
 =2|a_j|^2(M-|a_j|^2-2|a_{-j}|^2).
\]
Thus they are bounded by $M$ for all real $t$.

The Taylor coefficients of the products in \eqref{eq:prod}
are nonnegative for nonnegative initial data. The integral
iterates on the positive $v$ axis are bounded by the solution
up to each $v<\mathcal T$ and reproduce every fixed coefficient
after finitely many steps. Hence the series converge absolutely
for $|v|<\mathcal T$. By the same majorant with the moduli of
the initial products, the factored waves are uniformly bounded
for $\re t\le t_*-h_0/2$ on a narrow complex spatial strip, for
any fixed $h_0>0$. Indeed \eqref{eq:lattice} gives a uniformly
small change of the initial data on a sufficiently narrow strip,
and \eqref{eq:g} preserves a positive time margin there.

\subsection{A complex section for the nonlinear equation}
An algebraically small error on a real time slice may overwhelm
the low-frequency oscillation after amplification. We prepare
the data on a vertical segment of complex time instead.
For fixed $\eps$ we can start the real solution in absolutely
summable Fourier series by contraction, since multiplication
is bounded in this space and the heat multiplier has modulus
at most one. In the continuation we use two fields.

We write $t=x+\ii y$ and adjoin the analytic reflection
$v(t,X)=\overline{u(\bar t,\bar X)}$, suppressing the affine
change from $s$ to $t$ in the arguments of $u,v$. Define the
physical bands and the strip norm by
\[
 U_n(t,X)=\sum_{|m|\le J}\widehat u_{nN+m}(s_0+\eta^3t)\ee^{\ii mX},
 \qquad
 |U|_r=\sum_{n,m}(1+|n|)\ee^{r|m|}|\widehat U_n(m)|.
\]
Thus $u=\sum_n\ee^{\ii nNX}U_n$. We use $V_n$ for $v$ and
include the reflected assertions in estimates. For a single band or an
ordinary spatial function the strip norm is the sum with
weight $\ee^{r|m|}$. Multiplication in the bands
uses convolution followed by replacing $(n,m)$ with
$(n+j,m-jN)$ so that $|m-jN|\le J$. We denote it by $\star$.
For a triple product $j=0,\pm1$. A change of index decreases
$|m|$, so this product is bounded uniformly in $|\cdot|_r$.
The equations are
\begin{equation}\label{eq:band}
 \begin{split}
 \partial_t\widehat U_n(m)
 &=L_{n,m}(t)\widehat U_n(m)+\eta^{-1}b
      \widehat{(U\star U\star V)}_n(m)+\eta\widehat f_{nN+m},\\
 L_{n,m}(t)&=(s_0-\zeta_{nN+m})/\eta+\eta^2t.
 \end{split}
\end{equation}
Reflection conjugates the coefficients. For any index set
$S$ write $U_S$ for restriction to $S$. The subscripts $\od$
and $\ev$ denote the odd and even bands.

We call the bands $n=\pm1$ the carriers.
The next estimate identifies the forced response in the
zero band and specifies the accuracy needed in the other bands.
We include $b=0$ with $a_\pm=\ee^{\lambda t} C_\pm$.
\begin{proposition}\label{prop:entrance}
Let $x_i$ be bounded. In the case \eqref{eq:negative} require
$x_i\le t_*-h_0$ for some fixed $h_0>0$. For every fixed $Y_0<\infty$ there is a fixed
$r>0$ such that on a complex neighborhood of
$x_i+\ii[-Y_0,Y_0]$ the solution is holomorphic and satisfies
\begin{equation}\label{eq:initialsection}
 \begin{aligned}
 |U_{\pm1}/\sqrt\eta-a_\pm|_r+
   |U_{\od\setminus\{\pm1\}}/\sqrt\eta|_r&\le C\eta,\\
 |U_0/\eta^2+f/\Lambda|_r+
       |U_{\ev\setminus\{0\}}/\eta^2|_r&\le C\eta .
 \end{aligned}
\end{equation}
The comparisons with $a_\pm$ and $f$ use their complete Fourier
series, extending the band coefficients by zero. On the real axis up to $x_i$ we have
$\sup_{-T\le s\le s_0+\eta^3x_i}\|u(s)\|_\infty=O(\sqrt\eta)$.
\end{proposition}

For the proof we start much earlier, at $x=-L_0$, where
$L_0=A_0 L$. Put $W(t)=\exp(M(x+p|y|))$.
Let $\mathcal D_\pm(t)$ denote \eqref{eq:incident} with $s_0$
in the exponent replaced by $s_0+\eta^3t$. The estimate on this
earlier section uses the contours of \cite[Sections~3--4]{modes}.
We prove it in Appendix~\ref{sec:cut}.
\begin{lemma}\label{lem:cut}
For every fixed $B_0>0$, $A_0$ sufficiently large and some fixed
$r>0$, on $x=-L_0$, $|y|\le q(B_0+L_0)$ one has
\begin{gather*}
 |U_{\pm1}/\sqrt\eta-\mathcal D_\pm|_r+
       |U_{|n|\ge2}/\sqrt\eta|_r\le C\eta W,\\
 |\widehat U_0(m)|\le C\eta^2\ee^{-2r|m|}+Q_m,\qquad
        \sum_m\ee^{r|m|}Q_m\le C\eta^{3/2} W ,
\end{gather*}
with $Q_m\ge0$. The supremum on the preceding real interval
is $o(\sqrt\eta)$. The solution is holomorphic on the interior of the domain in
Appendix~\ref{sec:cut}, with continuous values on the section.
\end{lemma}

\begin{proof}[Proof of \prop{prop:entrance}]
Choose $B_0$ large enough that the required segment lies
strictly inside $|y|\le q(B_0-x)$, $x\le x_i+h_0/2$.
For $b=0$ use $h_0=1$. We work in the part
of this domain with $x\ge-L_0$. First we control all bands and
then separate the even ones.

\textbf{Step 1. The two carriers.}
Use $Z=U/\sqrt\eta$ and the reflected variables. In these
equations the cubic has coefficient $b$ and the source is
$\sqrt\eta f$. Direct expansion gives
\begin{equation}\label{eq:firstL}
 \begin{aligned}
 |L_{\pm1,m}-\lambda|&\le C\eta(1+|m|)+\eta^2|t|,\\
 \re((1-\ii q)L_{0,m})&\le-c_1/\eta,\qquad
 \re L_{n,m}\le-c_1 n^2/\eta\quad (|n|\ge2).
 \end{aligned}
\end{equation}
Indeed $\omega_m\ge3/4-o(1)$ for $|m|\le J$, and
$|nN+m|\ge(|n|-1/2)N$. The paths are horizontal except
for $Z_0$ and its reflection, which have slopes $-q$ and
$q$ respectively. All stay inside the domain on tracing them
to the left. The weight $W$ increases along each path, and
$W\le C\ee^{M(1-pq)x}$.

On a fixed sufficiently narrow strip,
$|a|_r\le C W$ and
$|a-\ee^{\lambda t}(C_+,C_-)|_r\le C W\ee^{2Mx}$ by the power
series argument for \eqref{eq:prod}. We pass from supremum bounds to the
strip sum by shifting the Fourier integrals and decreasing the
strip width. We use the comparison
\[
 A^0_\pm=\mathcal D_\pm(t)+\Pi_J(a_\pm-\ee^{\lambda t}C_\pm),
\]
where $\Pi_J$ restricts to $|m|\le J$. The difference from $a$
is bounded by $C\eta(1+|t|)^2 W$ by \eqref{eq:lattice} and
\eqref{eq:firstL}. On a narrower fixed strip its residual in
the carrier equations with only carrier inputs is bounded by
\[
 C\eta(1+|t|)^2W^3+C\ee^{-c_2 N}.
\]
Indeed the linear difference acts only on the nonlinear part
$a-\ee^{\lambda t}C$ and costs $C\eta(1+|t|)$ by the spare
width. The unaltered fundamental terms are the two cubics
of \eqref{eq:pair}. Discarded Fourier tails, reductions of
indices and the carrier source are exponentially small there.
At $x=-L_0$ the error is $O(\eta W)$ by \lem{lem:cut}.

In a strip of width $r(x)=r_1-C_3\eta(x+L_0)\ge r_1/2$,
with $r_1$ sufficiently small and $C_3$ large, the horizontal
carrier propagator from $x'$ to $x$ has norm at most
$C\ee^{M(x-x')}$. This follows from the first bound of
\eqref{eq:firstL} after using the loss $r(x')-r(x)$.
For $n=0$ allow separately the coefficient majorant
\[
 P_m=K_1\eta^{3/2}\ee^{-2r_1|m|}(1+|m|)^{-2}.
\]
In estimating products split the modulus at this value, using
the excess in the remaining estimate. Assume temporarily that
the carrier error has norm at most $W$ and the noncarriers,
counting only the excess at zero, have norm at most $K_2\eta W$.

The initial majorant, the integrated source and the product
of three $P$ terms without reduction are absorbed in $P$
for $K_1$ large and $\eta$ small. Here the integration length
is $O(\eta)$ by \eqref{eq:firstL}, and
$(P*P*P)_m\le C K_1^2\eta^3P_m$. The product of three $P$
terms with a reduction has exponentially small norm by the
additional width in $P$. The other products have at least
one factor of norm $O(W)$ and give $C\eta W$ after integration
on the noncarrier paths, independently of $K_2$ if
$K_2\eta\le1$. This improves the noncarrier bound for $K_2$
large. Let $E(x)$ be the supremum of the carrier error
divided by $W$ at real part $x$, including reflection.
A product containing a noncarrier, apart from the three
$P$ terms, costs at most
$C(\eta W^3+\eta^{3/2}W^2+\eta^3W)$.
The horizontal ratio of $W$ is exactly $\ee^{M(x-x')}$.
Hence with $w(x)=C\ee^{M(1-pq)x}$,
\[
 E(x)\le C\eta+C\int_{-L_0}^x
   [w(z)^2E(z)+\eta(1+|z|)^2w(z)^2+
                  \eta^{3/2}w(z)+\eta^3]\dd z .
\]
Gronwall gives $E=O(\eta)$. For fixed $\eta$ the diagonal
horizontal evolution is bounded on bounded forward segments,
and the weighted sum space has bounded multiplication. Local integral
iteration from points of the preceding domain, holomorphic
in the initial point for a fixed real increment, therefore
continues the solution to successive slices. Uniqueness on
overlaps gives holomorphy and path independence for each
coefficient. The strict improvements give continuation to the
required segment with room to spare.

\textbf{Step 2. The forced even harmonics.}
On a slightly smaller domain and strip the first step gives
$|Z|_r\le C$ and $|Z_{\ev}|_r\le C\eta$ at bounded times.
An unreduced product contributing to even indices has at
least one even input. All reductions are exponentially small
on a narrower strip. Starting a fixed distance to the left,
the propagators in \eqref{eq:firstL} therefore give
$|Z_{\ev}|_r\le C(\eta^2+\eta^{3/2})$. Repeating the argument
on a smaller neighborhood gives
$|Z_{\ev\setminus\{0\}}|_r\le C\eta^{5/2}$, since the source
on these bands is exponentially small. In the equation of
$U_0/\eta^2$ the source and leading linear part are
$(f+\Lambda U_0/\eta^2)/\eta$ up to bounded terms on a
smaller strip. Indeed the term in $m^2$ has coefficient
$-D\Lambda\eta^3$, and the even cubic terms after scaling
are bounded. Subtraction of $-f/\Lambda$ and one more tilted
integration prove \eqref{eq:initialsection}. The real estimates
follow from Step 1 and \lem{lem:cut}.
\end{proof}

\subsection{First exit without the cubic}
We can now isolate the effect of linear amplification in the
same initial value problem. For a pair $A=(A_+,A_-)$ write
\[
 \mathcal M_\infty(A)=\max_X(|A_+|+|A_-|),\qquad
 \mathcal M_2(A)=\langle |A_+|^2+|A_-|^2\rangle^{1/2}.
\]
In the next statement $C=(C_+,C_-)$ and
$\mathcal D=(\mathcal D_+,\mathcal D_-)$.
\begin{proposition}\label{prop:lin}
For $b=0$, fixed $\rho>0$ and $j=\infty,2$, let $t_j$
be the root near $L/(2M)$ of
$\sqrt\eta\,\mathcal M_j(\mathcal D(t_j))=\rho$.
It is unique in a sufficiently large fixed neighborhood
of this time and
\begin{equation}\label{eq:linearhit}
 \begin{aligned}
 t_j&=\frac L{2M}+\frac1M\log\frac{\rho}{\mathcal M_j(C)}
                                    +O_\rho(\eta L),\\
 s_j^{\rm lin}(\rho)&=s_0+\eta^3t_j+O_\rho(\eta^5).
 \end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
Take any fixed $C_1>0$. Uniformly for
$0\le t\le L/(2M)+C_1$ the field is
\[
 \sqrt\eta\sum_{\pm}\ee^{\pm\ii NX}\mathcal D_\pm(t,X)
                                            +O(\eta^2)
\]
in the supremum norm. Indeed, in the proof of
\eqref{eq:kplain} we may take the real endpoint
$s=s_0+\eta^3t$ with the same $q$ and $T$.
For $\delta |j|$ small the integrated solution is
$O(\delta|\widehat f_j|)$. For the other modes write $U=s-\re\zeta_j$, $V=\omega_j$.
As in Appendix~\ref{sec:cut}, let $\alpha$ be $V/U$ clipped
to $[-q,q]$ if $U>0$, and $q\,\sgn V$ otherwise. The
exponential gain is bounded by $\exp(G/\eps)$, where
$2G=(U-\alpha V)_+^2/(1-\alpha^2)$. For $G=0$ the coefficient
is bounded by $C|\widehat f_j|$, with exponentially small sum
over these modes.

For $G>0$ we have $U,|V|=O(\eta)$ and $U-pV=s-p\asymp\eta$.
In the clipped case the
strict gain inequality
$c(1-q^2)<(1-pq)^2$ gives a loss bounded below by
$c_2\eta^2$ before division by $\eps$. This dominates the
$O(1/\eta+L)$ change in the spatial cost and maximal exponent
from their leading balance. In the unclipped case the two
Gaussian rays of Appendix~\ref{sec:cut} give the asserted
coefficient with exponentially small relative error.
The incident polynomials themselves have exponentially small
tails outside the unclipped region, since there
$||j|-N|\ge c_3/\eta$ within the carrier bands. In fact
\eqref{eq:lattice} and the quadratic exponent give, on any
fixed spatial strip,
\[
 \ee^{-\lambda t}\mathcal D(t)=C+O(\eta L),\qquad
 \partial_t(\ee^{-\lambda t}\mathcal D(t))=O(\eta).
\]
These bounds also hold with one spatial derivative on a
smaller strip.

For $L^2$ use Parseval on the two disjoint bands.
For the supremum, starting at a maximizer of the sum of
the two moduli, align the fast phases at a distance
at most $\pi/N$ while keeping the amplitudes fixed.
The resulting error from their spatial variation is
$O(1/N)=O(\eta^2)$ after scaling. The two
$\mathcal M_j(C)$ are uniformly positive and bounded by
\eqref{eq:lattice}. By the derivative bound and the norm
inequality, $\sqrt\eta\,\mathcal M_j(\mathcal D(t))$ has
logarithmic derivative $M+O(\eta)$ almost everywhere,
since $|\ee^{\lambda t}|=\ee^{Mt}$. This
also gives strict increase through ties of maximizers.
Thus there is a unique root in the stated window, with the
expansion in \eqref{eq:linearhit}. The norm errors displace
the first hit by $O_\rho(\eta^2)$ in $t$ since the earlier
real interval is covered by \prop{prop:entrance}.
\end{proof}

\section{Complex singularities and the third harmonics}\label{sec:pair}

The amplitudes in \eqref{eq:pair} are bounded for real time. In complex
time they become large enough for the third harmonics of
\eqref{eq:local} to affect the location of the transition. We
first continue the solution of \eqref{eq:prod} beyond its disk
of convergence, then compute the correction before estimating
the other harmonics.

\subsection{Continuation to a slit plane}
We use the inverse function in \eqref{eq:inv}. The following
choice of branch determines the continuation along the paths
used for the low frequencies.
\begin{lemma}\label{lem:slit}
For real nonnegative initial products with positive sum,
$P,Q$ and the factors $\ee^{-\lambda t}a_\pm$ and
$\ee^{-\bar\lambda t}a_\pm^*$ continue holomorphically in $v$ to
$\C\setminus[\mathcal T,\infty)$. The solutions on compact
subsets away from the cut depend analytically on the data
locally, including at equality of the two positive inputs.
If both inputs vanish, the products are identically zero.
\end{lemma}
\begin{proof}
If $J_0D_0=0$, \eqref{eq:inv} can be inverted directly with
$F$ proportional to $w$ or $w^{3/2}$. Otherwise take the
square roots from the positive axis. The derivative of $F$
has positive real part in the upper half-plane since
$z/(D_0^2z+J_0)$ has positive imaginary part there. Integration
on line segments gives injectivity. The boundary values of $F$
on the real line have nonpositive imaginary part. In fact
on $-J_0/D_0^2<z<0$ the derivative on the upper side is
positive imaginary and the integral runs to the left. On
the remaining real intervals the derivative is real, and the
singularity at $-J_0/D_0^2$ is integrable.
Moreover $F(w)=w/(2|D_0|)+O(1+\log|w|)$ uniformly at infinity
in the upper half-plane, by integrating the expansion of $F'$
on a ray. Thus the part of the image in the open upper half-plane
is both open and relatively closed there. It is nonempty by
the positive derivative on the positive axis. The lower half-plane
follows by reflection. The inverses agree across the positive
axis by local uniqueness. This proves the assertion for the
products, and the integrals for the individual factors are
single valued on the slit plane. Local analytic dependence
on data, including perturbations in complex space, follows by
continuation of the polynomial differential equations along
compact paths from zero.
\end{proof}

\subsection{Local form near the upper singularity}
We give the constants for the two independent fields. For the
fundamental frequencies use the ordering $(a_+,a_-,a_+^*,a_-^*)$,
where $a_\pm^*$ is the reflected amplitude at the opposite
frequency in the second field. At points with $g\le 3g_0$ write
\begin{equation}\label{eq:polar}
 d=t_X+\ii Y-t,\qquad
 \Phi_j=\ee^{-\ii(p+\chi)Mt_X}\frac{C_j}{|C_j|}|C_j|^{-\ii\chi}
 \quad(j=+,-).
\end{equation}
Here and below powers of $d$ use the branch real in the logarithm
at $d>0$. The expansion on every closed subsector
$|\arg d|\le\pi-\epsilon_0$, $\epsilon_0>0$, is
\begin{equation}\label{eq:polarform}
 \begin{aligned}
 a_j&=\ii\ee^{p\pi/2}\Phi_j(6d)^{-\beta/2}
                 (1+O(d^{1/3})),\\
 a_j^*&=\ii\ee^{-p\pi/2}\bar\Phi_j(6d)^{-\bar\beta/2}
                 (1+O(d^{1/3})).
 \end{aligned}
\end{equation}
The lower singularity follows by reflection. The expansions
hold on spatial disks of radius $c_1|d|$ about the real
point, with the local value $t_{X'}$ used in $d$ on the disk
and analytic continuations of all coefficients.

Indeed, $\mathcal T-v=\mathcal T(1-\ee^{-2Md})$ and
$F(w)=w^{3/2}(1+O(w))/(3\sqrt{J_0})$. Inversion gives
convergent power series in $(\mathcal T-v)^{1/3}$ for
$(\mathcal T-v)P(v)$ and $(\mathcal T-v)Q(v)$.
On the line $t=t_X-r+\ii Y$
with $r>0$ small, the individual factors reduce after division
by $\ii\ee^{\pm p\pi/2}$ to the positive-sign pair with
coefficient $\beta$ at $t_X-r$ and its reflection. For this
pair the squared moduli are
$\ee^{2M(t_X-r)}P(v),\ee^{2M(t_X-r)}Q(v)$, both
$(6r)^{-1}(1+O(r^{1/3}))$ by \eqref{eq:inv}. The phase of
component $j$ is
\[
 \frac{C_j}{|C_j|}\ee^{-\ii pM(t_X-r)}
  \left(\frac{\text{modulus of component }j}
  {\ee^{M(t_X-r)}|C_j|}\right)^{\ii\chi}.
\]
This gives \eqref{eq:polarform} with the indicated branches.
Analytic continuation gives the expansions in the sector.
The positive lower bounds of \lem{lem:lattice} give uniform
coefficients, also on sufficiently small complex neighborhoods.
The estimates for derivatives follow by Cauchy's inequality
on slightly smaller sectors and disks.

\subsection{A shift due to the third harmonics}
The third harmonics shift the center of the approximation
near the upper singularity. In the time variable for the final
growth this shift is of order $L$, so it affects even the order
of magnitude of the outgoing oscillation. We compute the shift
before estimating the error in the full equation.

For a four-vector $A=(A_+,A_-,A_+^*,A_-^*)$ write
$P_j=A_j A_j^*$, and use $-j$ for the other sign. Define
\begin{equation}\label{eq:vec}
 \begin{aligned}
 \mathcal F_j(A)&=\lambda A_j-\beta A_j(P_j+2P_{-j}),\\
 c_3&=-\beta/(8\Lambda),\qquad
 \mathcal G_j(A)=-\beta A_j(2c_3P_jP_{-j}+\bar c_3 P_{-j}^2).
 \end{aligned}
\end{equation}
The starred components interchange the variables and conjugate
the coefficients. In the scaling $U=\sqrt\eta A$ on the odd
bands, the leading third harmonic at frequency $3j$ is
$\eta c_3 A_j^2 A_{-j}^*$. Its multiplier has leading part
$-8\Lambda/\eta$. In the fundamental equation the two terms
from this harmonic and the one from the reflected third
harmonic give $\eta\mathcal G$.

With $\Gamma$ as in \eqref{eq:switchpars}, set
\begin{equation}\label{eq:shift}
 T_X=t_X-\eta\Gamma L,\qquad z_0=T_X+\ii Y-t,
 \qquad t'=t+\eta\Gamma\Log(1/z_0).
\end{equation}
Thus $t_X+\ii Y-t'=z_0+\eta\Gamma\Log(z_0/\eta)$.
Let $\mathcal H(z_0)$ be the diagonal matrix with the four
leading terms in \eqref{eq:polarform} evaluated at $z_0$
on the diagonal. The matrix
\begin{equation}\label{eq:relJ}
 (\mathcal J v)_j=\tfrac{\beta}{6}
  [v_j+v_j^*+2(v_{-j}+v_{-j}^*)]
\end{equation}
with corresponding starred rows has eigenvalues
$1,-1/3,0,0$. On half sums of each pair $v_j,v_j^*$
it acts by the matrix with diagonal $1/3$ and off-diagonal
$2/3$. On half differences divided by $\ii$ the output
is $\chi$ times the same image. In particular it is
diagonalizable. The eigenprojection for $1$ maps $v$ to
the mean of its four entries times
$\mathbf b=(\beta,\beta,\bar\beta,\bar\beta)$.

Define $\mathbf q$ by $q_j=-\beta(2c_3+\bar c_3)/36$ for
both unstarred entries and use conjugates for the other two. Direct expansion gives
\[
 2\re q_j=\frac{3p-4\chi-p\chi^2}{144(1+p^2)}=\Gamma .
\]
Consequently there is a unique vector $v_0$ of mean zero
such that
\[
 (I-\mathcal J)v_0=\mathbf q-\tfrac12\Gamma\mathbf b .
\]
Define the comparison vector
\begin{equation}\label{eq:corrected}
 A^0(t)=a(t')+\frac{\eta}{z_0}\mathcal H(z_0)v_0
\end{equation}
with the two reflected components of $a$ included.
We estimate the residual and the linearization in the same
coordinates. Write $m(r)=1+\log(r/\eta)$ for $r\ge\eta$.

\begin{lemma}\label{lem:shift}
Let $r=|z_0|$, $K\eta\le r\le r_0$ with $K$ sufficiently
large and $r_0$ sufficiently small. In a fixed closed subsector
of the slit plane, uniformly on spatial disks of radius $c_1 r$
with a sufficiently small $c_1$, one has
\begin{equation}\label{eq:rescomp}
 \begin{aligned}
 \mathcal H^{-1}A^0&=\mathbf e+
 O(r^{1/3}+\eta m(r)/r),\\
 |\partial_t A^0-\mathcal F(A^0)-\eta\mathcal G(A^0)|
 &\le C\eta r^{-5/2}
          \big(r^{1/3}+\eta m(r)/r\big).
 \end{aligned}
\end{equation}
Here $\mathbf e$ has four entries equal to one and in spatial
disks the formulas use the analytically continued parameters.
For $\mathcal H$ at the central spatial point,
\begin{equation}\label{eq:variation}
 \mathcal H^{-1}\mathcal F'(A^0)\mathcal H
       -\mathcal H^{-1}\partial_t\mathcal H
 =\mathcal J/z_0+
  O\left((r^{1/3}+\eta m(r)/r+|X'-X|/r)/r\right)
\end{equation}
at $X'$ in the disk.
\end{lemma}

\begin{proof}
The relative change from $z_0$ to $t_X+\ii Y-t'$ has
modulus $O(\eta m(r)/r)$, small for large $K$. This proves
the first estimate by \eqref{eq:polarform}. For
$A=\mathcal H\mathbf e$ both products equal $-1/(6z_0)$.
The derivative on the factor $A_j$ in the cubic of
\eqref{eq:vec} therefore has coefficient $\beta/(2z_0)$.
This cancels the corresponding entry of
$\mathcal H^{-1}\partial_t\mathcal H$, leaving precisely
\eqref{eq:relJ} divided by $z_0$ from the product derivatives.
The linear part is bounded. Variation of the leading terms
on the spatial disk is relative $O(|X'-X|/r)$.
This proves \eqref{eq:variation}.

In the residual of $a(t')$ the derivative of the time shift
contributes, after multiplication by $\mathcal H^{-1}$,
$\eta\Gamma\mathbf b/(2z_0^2)$ to leading order. The quintic
contributes $-\eta\mathbf q/z_0^2$. By \eqref{eq:variation}
the additional term in \eqref{eq:corrected} contributes
$\eta(I-\mathcal J)v_0/z_0^2$, so these terms sum to zero.
Here the calculation on the spatial disk is pointwise,
using the local $\mathcal H$ at each point. All substitutions
in the leading terms have relative error at most
$C(r^{1/3}+\eta m(r)/r)$ in this scale. The terms at least
quadratic in the correction to $a(t')$ in the cubic and the
change in the quintic are bounded by $C\eta^2/r^3$ after
division by $\mathcal H$. Since $\|\mathcal H\|\le C r^{-1/2}$,
this proves \eqref{eq:rescomp}.
\end{proof}

Outside a fixed small neighborhood of the singularity we use
the original pair $a(t)$. On an overlap at a fixed positive
distance, $A^0-a(t)=O(\eta)$ with the same estimate for
spatial derivatives of each fixed order. At the lower
singularity we use the reflected construction.

\section{Passage near a pair of complex singularities}\label{sec:jets}

A complex contour that passes the first singularity at one
spatial point may already cross a cut at a neighboring point.
We therefore work near a chosen center $X$. In each slowly
varying factor we retain a Taylor polynomial about $X$, keeping
every harmonic of the fast angle. On a spatial interval of length $O(\eta)$ the
Taylor remainder must stay small even after amplification by
$\exp(C/\eta)$. This explains the choice of degree of order
$1/\eta$ and the need to estimate the residual in the PDE.

\subsection{A local system with all fast harmonics}
Decrease $h_0,g_0>0$ in \prop{prop:entrance} and
\lem{lem:lattice} if necessary. We first take $g(X)\le g_0$,
$T_X$ as in \eqref{eq:shift}, and a large fixed $K_*>1$.
We choose $x_i=t_X-\Delta_0$ with $\Delta_0=h_0+2g_0$,
so the initial section is strictly before $t_*-h_0$.
The length of the time interval will then be independent of
the central spatial point.
Since
$\re(\Lambda(1-\ii p))=0$, the zero harmonic of $u$ has no
leading exponential growth on a line of slope $-p$.
A line with this slope through the shifted center
$T_X+\ii Y$ meets the real axis at $T_X+Y/p$. For the
reflected field we use slope $p$. We stop short of both
centers by working on the triangle
\begin{equation}\label{eq:triangle}
 x_i\le x\le x_f=T_X+(Y-K_*\eta)/p,\qquad
 |y|\le p(x_f-x),\qquad t=x+\ii y .
\end{equation}
Figure~\ref{fig:triangle} shows the paths for the zero harmonics
$u_0,v_0$ of the two local fields and the horizontal paths for
$n\ne0$. The dots at the ends of the cuts mark singularities
of \eqref{eq:pair}. The dot at $x_f$ marks the real vertex.
The open circles are the shifted centers for \eqref{eq:corrected}.
We draw the case $\Gamma>0$, which holds for sufficiently small
$|\chi|$.
\begin{figure}[tbp]
 \centering
 % Schematic in t, with Re t measured from T_X. The two oblique
% upper lines have slope -0.4. The 0.16 gap and shift are enlarged.
\begin{tikzpicture}[x=2.5cm,y=2.5cm,>=Stealth,font=\small,
                     line join=round,line cap=round]
  \coordinate (L) at (-1,1.24);
  \coordinate (B) at (-1,-1.24);
  \coordinate (V) at (2.1,0);
  \coordinate (S) at (0,1);
  \coordinate (P) at (.42,1);
  \fill[edgeblue!6] (L)--(V)--(B)--cycle;
  \draw[->,thin] (-1.42,0)--(3.04,0) node[right] {$\re t$};
  \draw[thin,densely dotted] (0,-1)--(0,1);
  \draw[thick] (B)--(L);
  \node[below left] at (-1,0) {$x_i$};
  \node[below left] at (0,0) {$T_X$};
  \draw[edgeblue,very thick] (L)--(V)--(B);
  \draw[edgeblue,very thick,->] (L)--(.58,.608);
  \draw[edgeblue,very thick,->] (B)--(.58,-.608);
  \draw[->,thin] (-1,.34)--(.42,.34);
  \node[above] at (-.47,.34) {$n\ne0$};
  \node[edgeblue,below left] at (1.00,.44) {$u_0$};
  \node[edgeblue,above left] at (1.00,-.44) {$v_0$};
  \draw[dashed,thick] (-1,1.4)--(2.5,0);
  \draw[thin] (2.5,.04)--(2.5,-.04);
  \draw[thin] (2.5,-.04)--(2.88,-.25) node[below] {$T_X+Y/p$};
  \fill[edgeblue] (V) circle (1.45pt);
  \draw[thin,edgeblue] (V)--(2.1,-.15) node[below] {$x_f$};
  \draw[thick,poleorange] (P)--(2.4,1) (.42,-1)--(2.4,-1);
  \foreach \a in {1,-1} {
    \draw[fill=white,thick] (0,\a) circle (1.7pt);
    \fill[poleorange] (.42,\a) circle (1.8pt);
  }
  \draw[thin] (0,1.04)--(0,1.33) node[above] {$T_X+\ii Y$};
  \node[above right,poleorange] at (.42,1) {$t_X+\ii Y$};
  \node[below right,poleorange] at (.42,-1) {$t_X-\ii Y$};
  \node[below] at (0,-1.04) {$T_X-\ii Y$};
  \node[right,edgeblue] at (1.33,-.45) {slope $p$};
  \node[right] at (1.46,.54) {slope $-p$};
\end{tikzpicture}
 \caption{Paths in complex time, with the shift and the margin
 $K_*\eta/p$ at the real vertex exaggerated.}
 \label{fig:triangle}
\end{figure}

For small $h_0,g_0$ the left edge of \eqref{eq:triangle}
lies in $|y|<3Y/2$. Put
\begin{equation}\label{eq:dr}
 r(t)=\min(1,|T_X+\ii Y-t|,|T_X-\ii Y-t|).
\end{equation}
It is comparable to
$\min(1,K_*\eta+|x-T_X|+||y|-Y|)$ throughout the triangle.
Near the upper singularity the number $z_0$ of \eqref{eq:shift}
satisfies
\[
 \re(\Lambda z_0)=p(T_X-x)+Y-y\ge K_*\eta .
\]
Thus its argument stays in a fixed closed subsector of
$(-\pi,\pi)$, and likewise after reflection near the other
singularity. For $g(X)>g_0$ we shall need just the triangle
with $x_i=t_*-h_0$, $T_X$ replaced by $t_*+g_0/2$ and $r(t)=1$.
In this case the unshifted pair is uniformly regular on a
neighborhood of the triangle by \lem{lem:slit}. Indeed, each
ray of the cut in the $t$ plane starts at $t_X+(2j+1)\ii Y$
and goes horizontally to the right. Compactness also covers
data tending to a common zero. The same argument gives uniform
bounds in the first triangle outside fixed neighborhoods of
$T_X\pm\ii Y$.

For the local fields $u_n,v_n$ let $Z$ denote slow spatial
displacement from $X$. For $C_*,R_*>1$ and $\kappa>0$ use
\begin{equation}\label{eq:radius}
 m_*=\lceil C_*/\eta\rceil,\qquad
 a(x)=R_*\eta(1+x_f-x)+\kappa(T_X-x)_+^{5/4}.
\end{equation}
Here $a(x)$ denotes a radius only when used in a norm
or with the real argument $x$ in this section. For the
regular triangle omit the last term. Let $[\,\cdot\,]$ be
Taylor projection to powers $0,\ldots,m_*$ of $Z$.
We use the norms
\[
 |P|_a=\sum_{j=0}^{m_*}|P_j|a^j\quad
 (P=\textstyle\sum_j P_j Z^j),\qquad
 \|u\|_a=\sum_n(1+|n|)|u_n|_a .
\]
All products in the local system use ordinary convolution in
$n$ and Taylor projection in $Z$. Their norm is bounded by the
product of the norms. In particular there is no reduction of
a large slow frequency modulo $N$.

Start at $x=x_i$ with $u_n=[U_n(t,X+Z)]$,
$v_n=[V_n(t,X+Z)]$ from \prop{prop:entrance}. For $u_n$
take slope $d_n=0$ if $n\ne0$, $d_0=-p$. For $v_n$ reverse
the slopes. With $f_X=[f(X+Z)]$ solve
\begin{equation}\label{eq:jets}
 \begin{aligned}
 (\partial_x+d_n\partial_y)u_n&=(1+\ii d_n)\mathcal A_n(u,v),\\
 \mathcal A_n(u,v)&=L_{n,0}(t)u_n+\mathcal D_n u_n
       -\eta^{-1}\beta [u^2v]_n+\eta f_X\mathbf1_{\{n=0\}},\\
 \mathcal D_n&=2\ii D\Lambda nN\eta^3\partial_Z
                     +D\Lambda\eta^3\partial_Z^2 .
 \end{aligned}
\end{equation}
In the second field interchange $u,v$ and use
$\overline{L_{n,0}(\bar t)}$, $\bar\beta$, and
$2\ii D\bar\Lambda nN\eta^3\partial_Z+D\bar\Lambda\eta^3\partial_Z^2$.
In particular $v_n(x,0,Z)=\overline{u_{-n}(x,0,\bar Z)}$
by uniqueness. In formulas such as $u_n(x,0,Z)$ the first
two arguments are the real and imaginary parts of time.

Use the scaled fields
\begin{equation}\label{eq:scaledfields}
 A=(u_1,u_{-1},v_{-1},v_1)/\sqrt\eta,\quad
 O_n=u_n/\sqrt\eta\ \ (n\text{ odd}),\quad
 E_n=u_n/\eta^2\ \ (n\text{ even})
\end{equation}
and write $O^*,E^*$ for the corresponding sequences of the
second field, in their ordinary order of frequencies. In
particular $O^*_{-j}=A_j^*$. Put
$h=-f_X/\Lambda$, $k=-f_X/\bar\Lambda$.

To compare the local and physical solutions we need estimates
both near the singularities and on the real axis. In small disks
about $T_X\pm\ii Y$ we use $[A^0]$ from \eqref{eq:corrected}
and its reflection, with the slow argument $X+Z$. Outside
the disks we use $[a(t,X+Z)]$ for $[A^0]$. The disks can
be chosen with the same fixed small radius, less than $h_0/4$.
The estimates agree on their boundaries up to a change of
constants.

\begin{proposition}\label{prop:jets}
Given any $B_*>0$ one can take $C_*$ sufficiently large and
then $R_*$ arbitrarily large, $\kappa$ sufficiently small
and $K_*$ sufficiently large, all fixed before taking $\eta$
small. The local solution exists throughout \eqref{eq:triangle}
and its regular variant. With $a=a(x)$, $r=r(t)$ it satisfies
\begin{equation}\label{eq:localbounds}
 \begin{aligned}
 \|A-[A^0]\|_a+\|O_{|n|\ge3}\|_a&\le C\eta r^{-3/2},\\
 \|E_{\ne0}\|_a&\le C\eta/r,\\
 |E_0-h|_a+|E_0^*-k|_a&\le C(\eta/r)^{2/3}.
 \end{aligned}
\end{equation}
Bounds on a sequence include the corresponding reflected bound.
In a fixed neighborhood of the upper singularity,
with $z=\Lambda(T_X+\ii Y-t)/\eta$, one also has
\begin{equation}\label{eq:incoming}
 \begin{aligned}
 |E_0^*-k|_a&\le C\eta/r,\\
 |E_0-h|_a&\le C\eta m(r)/r\qquad(\im z\le0).
 \end{aligned}
\end{equation}
The defect $(\partial_y-\ii\partial_x)(u,v)$ has norm
$\le\exp(-B_*/\eta)$. On $|Z|\le R_*\eta/2$, the function
\begin{equation}\label{eq:reconstruct}
 \widetilde u(s,X+Z)=
        \sum_{n\in\Z}\ee^{\ii nN(X+Z)}u_n(x,0,Z),
 \qquad s=s_0+\eta^3 x,\quad Z\in\R ,
\end{equation}
has initial error and residual in \eqref{eq:local} bounded by
$\exp(-B_*/\eta)$, with $B_*$ prescribed in advance.
On this real interval $|\widetilde u|\le C\sqrt\eta$.
\end{proposition}

The proof of \prop{prop:jets} occupies the rest of this section. First we control spatial
derivatives and the error in analytic continuation.
We next estimate the odd components along horizontal paths,
including the variation of the carrier amplitudes caused by
the third harmonics. Finally we use the two different slopes
for the low frequencies. The real part of the coefficient of
a simple pole in their equations gives the exponent $2/3$.

\subsection{Derivative losses and the two time directions}
We first justify differentiation and changes of path for the
Taylor polynomials. For each fixed $\eta$ local existence follows by variation of constants
along the lines of \eqref{eq:jets}, whose backward portions
remain in the triangle. The translations in $y$ preserve suprema, and the
diagonal evolution on $|n|\ge2$ is bounded by
$\exp(-c_1 n^2(x-x')/\eta)$. In the finite space of
polynomials the operator $\partial_Z$ is bounded.
Consequently the term with $n\partial_Z$ in the integral has
at most an integrable $(x-x')^{-1/2}$ singularity. Contraction
on short intervals in the sum norm, with continuous dependence
on the initial values, gives continuation while the norm is
bounded. The same iteration for the $y$ derivative is linear
once the solution is known. Equivalently, one may first
differentiate the iterates and use convergence on shorter
intervals. The equations hold componentwise, also at the edges
by one-sided limits.

For fixed $\eta$ the sum norm also stays finite with the weight
$(1+|n|)^3$.
To see this at entry, Cauchy's inequality bounds the time
derivative of the actual solution on a narrower strip near
the initial segment. Since $|L_{n,m}|\ge c_1 n^2/\eta$ when
$|n|\ge2$, solving \eqref{eq:band} for $\widehat U_n(m)$
gives two additional powers of $|n|$ in the sum. For a product
we can put the weight on one factor at a time, since
$(1+|n_1+n_2+n_3|)^3\le9\sum_j(1+|n_j|)^3$.
The integral bound for $n\partial_Z$ then gives a linear
inequality for the higher norm with locally integrable
kernel, while the original norm stays bounded. Subdivision
into short intervals bounds the higher norm. This justifies
the differentiations in \eqref{eq:reconstruct}. For uniform
bounds below one may use finite partial sums before
summing nonnegative upper bounds.

For a polynomial $P$ put
$N_a(P)=\sum j|P_j|a^j$. Along a path parametrized by $x$
the upper derivative of $|P|_{a(x)}$ includes the contribution
$(a'/a)N_a(P)$. The spatial costs satisfy
\begin{equation}\label{eq:derjet}
 |\partial_ZP|_a\le N_a(P)/a,\qquad
 |\partial_Z^2P|_a\le m_* N_a(P)/a^2 .
\end{equation}
For bounded slopes their contribution is at most
\[
 C\big(|n|\eta+\eta^3 m_*/a\big)N_a(P)/a .
\]
For $|n|\le1$ this costs at most half the available decrease
since $-a'\ge R_*\eta$ and $a\ge R_*\eta$.
For $|n|\ge2$ we also use
$\eta|n|m_*/a\le C C_* |n|/(R_*\eta)$ and absorb it
in the negative real part. Thus on the horizontal paths the
high frequencies retain damping $c_2 n^2/\eta$. These estimates
also hold in any fixed equivalent norm on the four fundamental
components, on increasing $R_*$. We shall use a change of
coordinates with bounded condition number, depending on $t$
but independent of $Z$.

Assume for now that $\|O\|_a\le C_1r^{-1/2}$ and
$\|E\|_a\le C_2$ and use the reflected assumptions. We justify
changes of path despite Taylor projection. Put
$\mathcal R=(\partial_y-\ii\partial_x)(u,v)$. On the initial
section its norm is at most $\exp(-3B_*/\eta)$, with any
prescribed increase of $B_*$ if needed. To see this, for
each slope $d$ use
\[
 \partial_y u_n-\ii\partial_xu_n
       =(1+\ii d)(\partial_y u_n-\ii\mathcal A_n).
\]
The actual data are holomorphic and satisfy \eqref{eq:band}.
On the narrower initial strip a reduction of indices in a
product costs $C\ee^{-c_3 N}$ since the old offset exceeds
$J$ and the new modulus does not exceed the old modulus.
The same bound applies to the difference between the original
source and $f_X$ in the zero band with no source elsewhere.
The factors $1+|n|$ are harmless. For the derivatives in
$\mathcal D_n$ the only additional discrepancy comes from
powers $m_*+1,m_*+2$ of the original series in $Z$.
The initial moment bound on a fixed larger spatial disk costs
at most a power of $\eta^{-1}$ by \eqref{eq:band}.
Taking $a(x_i)$ less than a quarter of the
available radius gives an error bounded by $C\eta^{-C}4^{-m_*}$.
These bounds give the assertion at entry by the choices of
$C_*$ and $\kappa$.

Applying $\partial_y-\ii\partial_x$ to \eqref{eq:jets}
gives the system linearized at the local solution, since all
explicit time coefficients are holomorphic. For $n=0$ the
leading coefficient $(1-\ii p)\Lambda/\eta$ has zero real part,
and for the reflected field the same holds on its own slope.
Using \eqref{eq:derjet} we obtain a Gronwall bound for the
supremum in $y$ of the norm of $\mathcal R$, with coefficient
\[
 C\left(1+\sup_y r(x+\ii y)^{-1}\right)
 \le C'\left(1+\frac1{K_*\eta+|x-T_X|}\right).
\]
Here the product derivative costs
$C\eta^{-1}(\sqrt\eta\,r^{-1/2}+\eta^2)^2$.
For the sum over $n$ integrate the horizontal components
together at fixed $y$, and take the two zero components
separately on their slopes before taking suprema. The total
loss is at most a power of $\eta^{-1}$. In particular the
defect stays below $\exp(-2B_*/\eta)$.
On another path of bounded slope $d'$ the equation for $u_n$
now has right hand side $(1+\ii d')\mathcal A_n$ up to
$(d'-d_n)\mathcal R_n/(1+\ii d_n)$.
This also proves the defect estimate needed after scaling.

\subsection{Odd harmonics and the carrier error}
On a horizontal segment the leading pair can be large only near
one of the two singularities. We use the following elementary
geometric bounds. Along the segment before an endpoint with
distance $r_e$, $r\ge c_4 r_e$. When the segment passes $T_X$,
the part to its right has length at most $||y|-Y|/p$ up
to the cap in \eqref{eq:dr}, and $r$ there is comparable
to the distance at $T_X$. On the left the distance is comparable
to $|x-T_X|+||y|-Y|$ in the disks. In particular
\begin{equation}\label{eq:horizontal}
 \int \frac{r^{1/3}+\eta m(r)/r+a(x)/r}{r}\dd x\le C,\qquad
 \int \frac{\eta\,\dd x}{r^2}\le C/K_* .
\end{equation}
The integrals are over any such segment. For the radius term
use $a(x)\le C R_*\eta+\kappa r^{5/4}$ near either singularity
and take $K_*$ large compared with $R_*$. The same choices
give $a(x)$ smaller than a fixed small fraction of the disk of
analyticity in \lem{lem:shift}. Thus the norm of the Taylor
projection of an analytic comparison is bounded by twice its
supremum there. Its derivatives of orders one and two cost
$C/r$ and $C/r^2$. Commuting projection with these derivatives
costs at most $C\,2^{-m_*}$ times the corresponding bounds
by the spare radius.

We derive the first estimate of \eqref{eq:localbounds} under
the additional provisional bound
\begin{equation}\label{eq:provisional}
 \|A-[A^0]\|_a\le L_1\eta r^{-3/2}
\end{equation}
for a large fixed $L_1$ and $K_*\gg L_1$. At the boundaries
of the disks, the right side may be increased by a fixed
multiple of $\eta$ when changing comparisons. In the odd
equations the terms with two even factors cost
$C\eta^3\|O\|_a\|E\|_a^2$. The remaining nonlinearities are
ordinary cubics in the odd fields.
The high odd components have size at most $C\eta r^{-3/2}$
by \eqref{eq:derjet}, since the integrated exponential on the
horizontal path costs $C\eta$ on sources of size $Cr^{-3/2}$.
The initial terms obey the same estimate by
\eqref{eq:initialsection}.

More precisely, let $S$ consist of the two terms
$\eta c_3[(A^0_j)^2(A^0_{-j})^*]$ at $3j$ and zeros at the
other high odd frequencies, with the reflected formula for
the other field. Between changes of comparison, starting at
$x_b$, we have
\begin{equation}\label{eq:slave}
 \|O_{|n|\ge3}-S\|_a
 \le C(1+L_1)\eta^2 r^{-5/2}
          +C\eta\exp(-c_5(x-x_b)/\eta).
\end{equation}
Indeed $-8\Lambda S/\eta$ cancels the cubic of the comparison
carriers in the high equations. The true carrier difference
and products containing a high harmonic each cost at most
$C(1+L_1)\eta r^{-5/2}$ before integration. The time derivative
of $S$ is bounded by $C\eta r^{-5/2}$ by
\eqref{eq:corrected}. The difference $L_{3j,0}+8\Lambda/\eta$
is bounded, and the spatial terms on $S$ have bound
$C\eta(\eta/r+\eta^3/r^2)r^{-3/2}$.
Integration gives \eqref{eq:slave}, since at the starting
sections the distance has a fixed positive lower bound.
We apply this estimate with a fresh initial bound at a
change of comparison.

Put $B_1=A-[A^0]$. Its equation has the linear term
$\mathcal F'(A^0)B_1$ with Taylor projection and the spatial
operators on $B_1$. The remaining inhomogeneity satisfies
\begin{equation}\label{eq:carrierres}
 \begin{split}
 \|{\rm inhomogeneity}\|_a\le{}&
 C\eta r^{-5/2}
 \left(r^{1/3}+(m(r)+L_1+L_1^2)\eta/r\right)\\
 &+C\eta r^{-1}\exp(-c_5(x-x_b)/\eta).
 \end{split}
\end{equation}
To verify this, the terms linear in $S$ with two comparison
carriers are exactly $\eta\mathcal G(A^0)$ of \eqref{eq:vec}.
All terms with two errors or two high harmonics are bounded
by $C(1+L_1)^2\eta^2 r^{-7/2}$. The error
\eqref{eq:slave} has multiplier $O(1/r)$.
The detuning $L_{\pm1,0}-\lambda$ is $O(\eta)$ and the
spatial terms on the comparison cost
$C(\eta/r+\eta^3/r^2)r^{-1/2}$. The remaining comparison
error is \eqref{eq:rescomp} in the disks, and $O(\eta)$
outside. These estimates give \eqref{eq:carrierres}.

Inside a disk, divide by the central $\mathcal H$ and
diagonalize $\mathcal J$. The Taylor norm of the error matrix
in \eqref{eq:variation} is bounded by
$C(r^{1/3}+\eta m(r)/r+a(x)/r)/r$, using the Taylor series
for the spatial difference on the larger disk. Its integral
is bounded by \eqref{eq:horizontal}. The two spatial derivative
terms on the unknown are absorbed by \eqref{eq:derjet} in
these coordinates. In the diagonal norm the real upper rate is
\[
 \max\{\re(1/z_0),-\tfrac13\re(1/z_0),0\}.
\]
While $x\le T_X$ its integral is the logarithm of the ratio
of initial to final distance, since
$\partial_x\log|z_0|=-\re(1/z_0)$. For $x>T_X$ the ratio
of distances stays bounded by the horizontal geometry.
Undoing $\mathcal H$ adds the power $1/2$ of this ratio.
The linear bound from $x'$ to $x$ is therefore
$C(r(x'+\ii y)/r(x+\ii y))^{3/2}$.
It also holds through regular portions by bounded evolution,
since there are only a bounded number of changes.

Using this bound in \eqref{eq:carrierres}, adding the initial
error in \eqref{eq:initialsection} and the changes of
comparison, gives
\begin{equation}\label{eq:improved}
 \|B_1\|_a\le C\eta r^{-3/2}
          \big(1+(L_1+L_1^2)/K_*\big).
\end{equation}
Indeed the leading two integrals are bounded by
\eqref{eq:horizontal}, and the last exponential has integral
$O(\eta)$. Thus we can choose $L_1$ and then $K_*$
to improve \eqref{eq:provisional} by a fixed factor.
This also bounds the total odd norm by a fixed multiple of
$r^{-1/2}$ independent of $K_*$.

\subsection{The even response}
In the even equations for $E,E^*$ from \eqref{eq:scaledfields}
the terms with two odd inputs have
bounded coefficients away from the singularities. Near a
singularity one zero component can be estimated on a path
with exponential damping. For the other zero component
we retain the leading diagonal term. We give the estimates
first near the upper singularity, then between the two
singularities.

\textbf{Step 1. Damping.}
Under $\|E\|_a\le C_2$ the high even bound is
$C(1+C_2)\eta/r$. Indeed their sources have norm at most
$C C_2/r+C\eta^3 C_2^3$, and the paths are horizontal.
Take $\eta$ small after $C_2$. In the upper region
$y\ge Y-\delta_0$ with fixed small $\delta_0>0$, we have
$x\le T_X+\delta_0/p$. Choose $h_0,g_0,\delta_0$ small
enough that the backward line of slope $q>p$ from every
such point stays in the triangle, with positive imaginary
part up to $x_i$. Indeed the total drop on the line is
at most $q(h_0+2g_0+\delta_0/p+o(1))$. Along this line
the rate on $E_0^*$ has real part
$(p-q)/\eta+O(1)$. After subtraction of $k$, the source
has norm at most $C(1+C_2)/r$, including the exponentially
small defect. For any point a real length $l$ back on this
line, the reciprocal distance there is at most
$C(1+l/\eta)/r_e$ by the Lipschitz bound on $r$ and
$r\ge c K_*\eta$. Hence
\begin{equation}\label{eq:opposite}
 |E_0^*-k|_a\le C(1+C_2)\eta/r .
\end{equation}

\textbf{Step 2. The undamped direction.}
Write $a^0$ for the sequence consisting of the two unstarred
comparison carriers and $a^{0*}$ for the other two, with their
actual signs of frequency. Define the scalar polynomials
\[
 D_1=-2\beta [a^0 a^{0*}]_0,\qquad
 D_2=-\beta [(a^0)^2]_0,\qquad
 D_3(t)=(s_0-p)/\eta+\eta^2 t .
\]
Here and below subscript zero on a product denotes its constant
coefficient in the fast angle. On each piece of the comparison
$|D_j|_a\le C/r$, $|\partial_t D_j|_a\le C/r^2$.
The zero equation, expressed as a complex derivative along
its own line, reads
\begin{equation}\label{eq:zero}
 \begin{split}
 \frac{(\partial_x-p\partial_y)E_0}{1-\ii p}
 ={}&\Lambda(E_0-h)/\eta+\mathcal D_0 E_0
        +(D_3+D_1)E_0+D_2 E_0^*+R_0,\\
 |R_0|_a\le{}& C(1+C_2)^2\eta/r^2 .
 \end{split}
\end{equation}
The estimates for the odd terms and the high even components
give the last bound, since replacing one odd input costs
$C\eta r^{-3/2}$ and the even cubic costs $C\eta^3 C_2^3$.

Subtract the first algebraic correction as well as the constant,
by setting
\begin{equation}\label{eq:alg}
 P_0=-\frac{\eta}{\Lambda}\big[(D_3+D_1)h+D_2 k\big],
 \qquad Z_0=E_0-h-P_0 .
\end{equation}
We have $|P_0|_a\le C\eta/r$,
$|\partial_tP_0|_a\le C\eta/r^2$.
The term $\mathcal D_0(h+P_0)$ satisfies the second bound
as well, since the analytic comparison has a spare radius
of order $r$ and $r\ge c K_*\eta$. Any change of $P_0$ at
a boundary costs $O(\eta)$.
On the upper region use \eqref{eq:opposite} in
\eqref{eq:zero}. The equation for $Z_0$ has the same diagonal
and spatial operators and a source of size
$C(1+C_2)^2\eta/r^2$. In the disk,
\begin{equation}\label{eq:diagalpha}
 \left|D_1-\frac{\alpha}{z_0}\right|_a
 \le\frac C r\left(r^{1/3}+\frac{\eta m(r)+a(x)}r\right),
 \qquad \alpha=2\beta/3 .
\end{equation}
In fact each of the two unstarred carriers times its partner
has leading product $-1/(6z_0)$. Estimate \eqref{eq:rescomp}
and the spare radius give the error.

On a path of slope $-p$, $\Lambda z_0=u+\ii v$ has constant
$u\ge K_*\eta$ and $\dd v/\dd x=1+p^2$. Thus the integral of
the error in \eqref{eq:diagalpha} is bounded, exactly as in
\eqref{eq:horizontal} with distance comparable to $u+|v|$
in the disk. The leading scalar evolution of $Z_0$ from $t'$ to $t$
is
\[
 \exp(\Lambda(t-t')/\eta)
   \left(\frac{z_0(t')}{z_0(t)}\right)^\alpha .
\]
Its modulus is at most $C(r(t')/r(t))^{2/3}$ since the
arguments stay bounded. The integrated diagonal error and
\eqref{eq:derjet} therefore give this same bound with a larger
constant on the full upper path.

The initial error is $O(\eta)$ by \prop{prop:entrance}.
The integral of the source is bounded by
\[
 C(1+C_2)^2\eta r_e^{-2/3}
 \left(1+\int_{-\infty}^{v_e}(u+|v|)^{-4/3}\dd v\right).
\]
This is at most $C(1+C_2)^2(\eta/r_e)^{2/3}$, and at most
$C(1+C_2)^2\eta/r_e$ when $v_e\le0$. This proves the upper
estimates including \eqref{eq:incoming}. Reflection treats
$y\le-Y+\delta_0$.

\textbf{Step 3. The middle region.}
Use the algebraic corrections \eqref{eq:alg} for both zero
components. Here $r$ has a fixed positive lower bound, and
one may use the unshifted pair, choosing the disks small enough.
After subtraction, the off-diagonal coefficients are bounded,
and the two sources are $O((1+C_2)^2\eta)$. On tracing a path
backwards, stop at the first contact with one of the two
regions of Step 2 or at $x_i$. The initial errors there are
$O((1+C_2)^2\eta^{2/3})$. Gronwall in $x$ for the suprema
over the middle region gives the same bound throughout.
The regular triangle needs only this last argument, with
initial errors $O(\eta)$ and no contact with a singular region.

\begin{proof}[Completion of the proof of \prop{prop:jets}]
The choices can be made in the following order. Choose $C_*$
for the requested exponential accuracy and then $R_*$ for
\eqref{eq:derjet}, allowing an increase of $R_*$ for the
real comparison. Choose $\kappa$ small for the initial and
comparison disks. Take $C_1$ larger than twice the leading
odd bound and $C_2$ larger than twice the bounds of $h,k$
plus one. For fixed $C_2$ the terms $\eta^3 C_2^j$ in the
odd and even estimates are negligible. Take $L_1$ large
in \eqref{eq:improved}, and $K_*$ large compared with these
constants. At $r\ge cK_*\eta$ all the provisional estimates
then improve strictly, including those on the even components.
Choosing $\eta$ small completes the continuation argument.
At a change of comparison the jump $O(\eta)$ is included
in the bound used to choose $L_1$. The same estimates apply
uniformly for $\chi$ in a fixed bounded interval.

For \eqref{eq:reconstruct}, differentiating twice in $Z$
and the fast angle gives exactly the linear operators in
\eqref{eq:jets}. The time derivative has the exponentially
small defect already estimated. At $|Z|\le R_*\eta/2$
the omitted powers of the cubic cost at most $2^{-m_*}$
times the product of the polynomial norms at radius $a(x)$.
The initial data and $f$ have the same Taylor tail bound by
their fixed larger radius. This proves the requested estimates
after choosing $C_*$ with a strict margin. For real time the
distance to the singularities has a fixed positive lower
bound, giving the asserted physical bound.
\end{proof}

At fixed $\eta$ the transport equations give only approximate
holomorphy. The defect estimate allows changes of path and gives
exact holomorphy after passage to the limit.

\section{The oscillation transmitted to low frequencies}\label{sec:radiation}

At the real vertex of \eqref{eq:triangle}, \prop{prop:jets}
bounds the difference between $E_0$ and the forced term by
$O(\eta^{2/3})$. To prove exit we must find how small this
difference can be. Throughout this section $g(X)\le g_0$,
and we evaluate the local equations at $Z=0$.
Define
\begin{equation}\label{eq:q}
 Q_\eta(X)=\eta^{-2/3}\left(E_0(x_f,0,0)+\frac{f(X)}{\Lambda}\right).
\end{equation}
The degree, radii and margin $K_*$ are those of
\prop{prop:jets}. In the joint limit $\eta,\chi\to0$,
vanishing of $Q_\eta$ along a convergent subsequence of the
rescaled fields will be equivalent to cancellation of two
complex amplitudes. Unequal moduli give a uniform estimate.

\begin{proposition}\label{prop:radiation}
There is a finite set $\mathcal P\subset(0,1)$, given by
\eqref{eq:exception}, such that for every fixed
$p\in(0,1)\setminus\mathcal P$ there are positive constants
$\chi_0,c_1,C_1$ with the following property. For all sufficiently
small $\eta$, $|\chi|\le\chi_0$ and $g(X)\le g_0$,
\begin{equation}\label{eq:nonzeroq}
 c_1\le |Q_\eta(X)|\le C_1 .
\end{equation}
\end{proposition}

The upper bound follows from \prop{prop:jets}. We prove the
lower bound by taking any sequence with $\eta\to0$,
$\chi\to0$ and $g(X)\le g_0$, allowing $X$ to vary.
If the quantity in \eqref{eq:q} tends to zero, we shall
obtain a limiting solution whose outgoing coefficient
vanishes. We shall test this possibility by an inverse Laplace transform.
The criterion will also be useful at $p\in\mathcal P$.

\subsection{A limiting equation on a half-plane}
Take any sequence with $\eta\to0$, $\chi\to0$ and $g(X)\le g_0$.
Near the upper center we rescale time by writing
\begin{equation}\label{eq:half}
 z=\Lambda(T_X+\ii Y-t)/\eta .
\end{equation}
On compact subsets of $\re z\ge K_*$ the lower edge
and left edge of \eqref{eq:triangle} disappear in the limit.
No other restriction remains. The upper edge is the vertical
line $\re z=K_*$. The motion towards real $t$ along this
line is in the direction of increasing $\im z$.

Choose real angles $\phi,\theta$ modulo $2\pi$ so that
\[
 \ee^{\ii(\phi\pm\theta)}
    =\Phi_\pm\,\eta^{-\ii\chi/2}.
\]
The phases $\Phi_\pm$ are from \eqref{eq:polar}. We take
principal square roots and put
\begin{equation}\label{eq:innerconstants}
 d_+=\ii\ee^{p\pi/2+\ii\phi},\qquad
 d_-=\ii\ee^{-p\pi/2-\ii\phi},\qquad d_+d_-=-1.
\end{equation}
Divide $u_n,v_n$ for odd $n$ by
$d_+\ee^{\ii n\theta}\sqrt\Lambda$ and
$d_-\ee^{\ii n\theta}\sqrt\Lambda$, respectively.
For even $n$ divide $E_n,E_n^*$ by
$d_+\ee^{\ii n\theta}$ and $d_-\ee^{\ii n\theta}$.
We denote subsequential limits by $A,C,H,K$, respectively,
using new local notation. We can suppose that $X$ and the two
angles converge.

Put $w=\Lambda/\bar\Lambda$ and let $\mathsf L$ act diagonally
on sequences with entries $\mathsf L_n=1-n^2$. The sequence $e$ has ones at $\pm1$ only.
Write $\mathbf1$ for the unit at frequency zero. Products of sequences
are convolutions in $n$. Let
\[
 h=\lim\frac{-f(X)}{\Lambda d_+},\qquad
 k=\lim\frac{-f(X)}{\bar\Lambda d_-}.
\]
The source is strictly positive on the real circle since
$2\sum_{j\ge1}(1+j)^{-4}<1$. Thus $h\ne0$ and
$|k/h|=\exp(\pi p)$. The limiting system for the odd sequences
$A,C$ and even sequences $H,K$ is
\begin{equation}\label{eq:transsys}
\begin{aligned}
 -A'&=\mathsf L A+A^2C,\qquad -w C'=\mathsf L C+w C^2 A,\\
 -H'&=\mathsf L H+2AC H+A^2 K-h\mathbf1,\\
 -w K'&=\mathsf L K+w(2AC K+C^2H)-k\mathbf1 .
\end{aligned}
\end{equation}
Here primes denote $z$ derivatives.

We need estimates on the full vertical line, including the end
approached before the solution passes near the singularity.
\begin{lemma}\label{lem:limit}
Along a subsequence the four sequences converge locally
uniformly on the closed half-plane $\re z\ge K_*$ in $\ell^1$.
Their limits are holomorphic in the interior and satisfy
\eqref{eq:transsys}.
In the sum norm with weight $1+|n|$ they satisfy, uniformly in
the closed half-plane,
\begin{equation}\label{eq:oddinner}
 A,C=\frac{e}{\sqrt{6z}}+
 O\left(\frac{1+\log |z|}{|z|^{3/2}}\right),
\end{equation}
\begin{equation}\label{eq:eveninner}
 \begin{aligned}
 H_{\ne0},\ K_{\ne0},\ K_0-k&=O(1/|z|),\qquad
 H_0-h=O(|z|^{-2/3}),\\
 H_0-h&=O((1+\log |z|)/|z|)\qquad(\im z\le0).
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
The bounds of \prop{prop:jets} in the variables of \eqref{eq:half}
are locally uniform, including the first moment in $n$. For a fixed
component the scaled first derivatives in both real coordinates
of $z$ are bounded on compact sets. Indeed \eqref{eq:jets}
and the Cauchy--Riemann defect give these derivatives. At
$Z=0$ the spatial derivatives of orders one and two cost
$C/a$ and $C/a^2$ by the polynomial norm. Their contributions
on the new time scale are $O_n(\eta^2/a+\eta^4/a^2)=o(1)$.
Compactness for individual components and the uniform tail
bound therefore give the stated convergence.

The defect tends to zero, so the limiting functions are
holomorphic. Passing in each equation uses ordinary convolution
in the fast index. The limiting linear coefficients before the
time change are $\Lambda(1-n^2),\bar\Lambda(1-n^2)$ after
multiplication by $\eta$. In the odd cubic the even factors
disappear. In the even equations the terms with one even
factor and the constant source remain. The sign of the
cubic changes by $d_+d_-=-1$, and the two odd factors
supply $\Lambda$. This gives exactly \eqref{eq:transsys},
including its factors $w=\Lambda/\bar\Lambda$.

For each fixed $z$, $z_0=\eta z/\Lambda$. The term
$r^{1/3}$ in \eqref{eq:rescomp} tends to zero, while the
relative error $\eta m(r)/r$ is at most
$C(1+\log |z|)/|z|$. After division by the phases in
\eqref{eq:innerconstants} the leading fundamental terms
converge to $1/\sqrt{6z}$. In particular the possibly
nonconvergent factor $\eta^{-\ii\chi/2}$ was removed
\emph{before} the limit $\chi\to0$. Estimate
\eqref{eq:localbounds} for the other odd harmonics gives
$O(|z|^{-3/2})$ in the physical scaling. The even estimates
are \eqref{eq:localbounds} and \eqref{eq:incoming}.
All constants here are independent of the fixed $z$ in the
limit, and the moment bounds pass by lower semicontinuity.
\end{proof}

\subsection{The outgoing coefficient}
The scalar zero equation in \eqref{eq:transsys} and
\eqref{eq:oddinner}--\eqref{eq:eveninner} give, with
$\alpha=2/3$ in this limiting problem and $Y_0=H_0-h$,
\begin{equation}\label{eq:outcoef}
 Y_0'+(1+\alpha/z)Y_0
   =-\frac{\alpha h+k/3}{z}
            +O((1+\log|z|)/|z|^2).
\end{equation}
Indeed $(e^2)_0=2$. Thus on a fixed vertical line
$\re z=\gamma\ge K_*$ the limit
\begin{equation}\label{eq:outgoing}
 S=\lim_{v\to+\infty}\ee^{\gamma+\ii v}(\gamma+\ii v)^\alpha
                                   Y_0(\gamma+\ii v)
\end{equation}
exists. The remainder after multiplication by $\ee^z z^\alpha$
is absolutely integrable at infinity and the leading term has
a convergent integral by integration by parts. The limit is
independent of $\gamma$ by integrating the same derivative on a
horizontal segment of fixed length. These assertions extend to
$\gamma=K_*$ by continuity and the equation on the boundary.
In particular, by integration from $+\ii\infty$,
\begin{equation}\label{eq:missing}
 H_0(z)-h=S\ee^{-z}z^{-2/3}
 +O_{\gamma}((1+\log v)/v),\qquad z=\gamma+\ii v,\quad v\to+\infty .
\end{equation}
Indeed after multiplication by $\ee^zz^{2/3}$ the leading
integral in \eqref{eq:outcoef} has tail $O_{\gamma}(v^{-1/3})$ and the
remainder has absolute tail $O_{\gamma}((1+\log v)v^{-1/3})$.
On the incoming end $v\to-\infty$, \eqref{eq:eveninner} gives
just the error term.

\subsection{Transport between the two scales}
The second zero component also has an oscillation near the
vertex. The next estimate separates the two, using the difference
$\bar\Lambda-\Lambda=2\ii$ on a regular part of the upper edge.

\begin{lemma}\label{lem:reverse}
Along the convergent subsequence of \lem{lem:limit},
$Q_\eta(X)\to0$ if and only if the coefficient $S$ in
\eqref{eq:outgoing} vanishes.
\end{lemma}
\begin{proof}
Use $\partial_t$ on the upper edge for differentiation with
respect to $x$ divided by $1-\ii p$. We first compare the two
ends of the regular part and then pass between the regular
and inner scales.
Fix $t_b$ on the edge at $y=Y-\delta_0$, with $\delta_0$
as in the proof of \prop{prop:jets}.

\textbf{Step 1. From $x_f$ to $t_b$.}
Here $r$ has a fixed lower bound. At the central spatial point
the spatial terms on $E_0,E_0^*$ are $O(\eta^3/a^2)=O(\eta)$.
Set $Z_0$ as in \eqref{eq:alg}, and let $Z_0^*$ denote
the second subtraction with the reflected data. From
\eqref{eq:zero} and the exponentially small defect, on this
part of the edge we obtain
\[
 \begin{aligned}
 \partial_t Z_0&=(\Lambda/\eta+D_3+D_1)Z_0+D_2 Z_0^*+O(\eta),\\
 \partial_t Z_0^*&=(\bar\Lambda/\eta)Z_0^*+O(1).
 \end{aligned}
\]
The coefficients $D_j$ and their derivatives are bounded.
After multiplication of the first equation by
$I(t)=\exp(-\Lambda(t-x_f)/\eta-\int_{x_f}^t(D_3+D_1)\dd t)$,
the off-diagonal integral is $O(\eta)$. In fact $|I|\le C$
and
\[
 \partial_t(ID_2 Z_0^*)=
 (\bar\Lambda-\Lambda) ID_2 Z_0^*/\eta+O(1).
\]
This includes the possible incoming oscillation in $Z_0^*$.
Since $P_0(x_f)=O(\eta)$ and $|I|$ is also bounded below,
$Q_\eta(X)\to0$ is equivalent to $Z_0(t_b)=o(\eta^{2/3})$.

\textbf{Step 2. Towards the inner scale.}
For $J_1$ large and fixed let $t_j$ be the point on the edge
where $z=K_*+\ii J_1$. The edge comes closest to the shifted
center $T_X+\ii Y$ at $\im z=0$. For all small $\eta$, $t_j$
follows this point and precedes $t_b$.
The diagonal estimate \eqref{eq:diagalpha}
is valid for backward as well as forward propagation at
the center. In detail, the modulus of the scalar multiplier
from $t$ to $t_j$ is at most
$C(r(t)/r(t_j))^{2/3}$. The integrated error is bounded
in absolute value and $\re(2\beta/3)=2/3$.

By \eqref{eq:opposite} and \eqref{eq:zero} the nondiagonal
terms in the scalar equation after subtraction are bounded
by $C\eta/r^2$, including the spatial terms.
Changes of comparison cost at most $C\eta$ at fixed distances.
Suppose first that $Z_0(t_b)=o(\eta^{2/3})$. With $r_j=r(t_j)\asymp\eta J_1$ for $J_1\ge2K_*$,
\[
 |Z_0(t_j)|\le
 C r_j^{-2/3}\left[o(\eta^{2/3})+
       C\eta+C\eta\int_{t_j}^{t_b}r(t)^{-4/3}|\dd t|\right]
 \le o(1)J_1^{-2/3}+C/J_1 .
\]
The constants multiplying $1/J_1$ are independent of $J_1$.
Restoring $P_0(t_j)$ costs $O(1/J_1)$. Passing to the limit
first at fixed $J_1$ gives
$|Y_0(K_*+\ii J_1)|\le C/J_1$. Letting $J_1\to\infty$
proves $S=0$.

Conversely, if $S=0$, \eqref{eq:missing} gives
$Y_0(K_*+\ii J_1)=O((1+\log J_1)/J_1)$ by integration
from infinity. Propagate the same equation for $Z_0$
forward with the bound $C(r(t)/r(t_b))^{2/3}$ from
$t$ to $t_b$. Thus
\[
 \limsup_{\eta\to0}\eta^{-2/3}|Z_0(t_b)|
 \le C J_1^{2/3}\left(|Y_0(K_*+\ii J_1)|+1/J_1\right)
                     +C J_1^{-1/3}.
\]
Here the term $1/J_1$ accounts for $P_0(t_j)$, and the
last bound follows by integrating $\eta r^{-4/3}$ from
$t_j$ to $t_b$. Sending $J_1\to\infty$ proves the converse.
\end{proof}

\subsection{The inverse equations on the unit interval}\label{sec:volterra}
The exponential $\ee^{-z}$ in \eqref{eq:missing} singles out
the point $\xi=1$ in the inverse Laplace variable. We will
recover $S$ from the solution to the left of that point.
Fix $\gamma_0>K_*$.
For a transform $F(z)=\int_0^\infty \ee^{-z\xi}f(\xi)\dd\xi$ we
use the inverse convention
\[
 f(\xi)=\frac{\ee^{\gamma\xi}}{2\pi}
 \int_\R \ee^{\ii v\xi} F(\gamma+\ii v)\dd v ,\qquad \gamma\ge \gamma_0.
\]
The integral is interpreted in $L^2$ when necessary. In \eqref{eq:oddinner} the leading
odd term has inverse $e/\sqrt{6\pi\xi}$ for $\xi>0$. The remainder
is absolutely integrable on vertical lines. Its inverse vanishes
for $\xi<0$ by shifting the line to the right. For $0<\xi<1/\gamma_0$,
the choice $\gamma=1/\xi$ gives a bound
$C\sqrt{\xi}(1+|\log\xi|)$ in the same sequence norm.
For the two even remainders the inverse exists after weighting
by $\ee^{-\gamma\xi}$ in
$L^2(\R_\xi,\ell^2((1+|n|)^2))$ by Plancherel.
Shifting the line against a smooth compactly supported test function
shows independence of $\gamma$ and support in $\xi\ge0$. Indeed, on
a compact subset of $\xi<0$ the test integral on a vertical line
decays exponentially as $\gamma\to\infty$, with integrable decay in
$\im z$ by two integrations by parts. These inverses belong to
$L^1(\ee^{-\gamma'\xi}\dd\xi,\ell^1)$ for $\gamma'>\gamma$ by Cauchy--Schwarz
in $n$ and $\xi$. Thus the product rule for Laplace transforms
applies by absolute integration, and $-F'$ has inverse $\xi f$.
Constants have inverse a mass at zero.

Write the odd inverses as $a(\xi)/\sqrt{6\pi\xi}$,
$c(\xi)/\sqrt{6\pi\xi}$, and the even ones as
$h\mathbf1\delta_0+U$, $k\mathbf1\delta_0+V$.
Let $(t_1,t_2,t_3)$ have the Dirichlet distribution with parameters
$(1/2,1/2,1/2)$. Its density on $t_1,t_2>0$, $t_1+t_2<1$ is
$(2\pi\sqrt{t_1t_2t_3})^{-1}$, with $t_3=1-t_1-t_2$.
Using subscripts in parentheses for evaluation at $t_j\xi$, we
obtain
\begin{equation}\label{eq:oddvol}
\begin{aligned}
 a_n(\xi)&=\frac{\xi}{3(\xi-\mathsf L_n)}
              \E(a_{(1)} a_{(2)} c_{(3)})_n,\\
 c_n(\xi)&=\frac{w\xi}{3(w\xi-\mathsf L_n)}
              \E(c_{(1)} c_{(2)} a_{(3)})_n .
\end{aligned}
\end{equation}
At $n=\pm1$ both multipliers are $1/3$, also in the continuation
to $w=0$. For example, in the first numerator the triple
convolution has the factor $2\pi\sqrt{\xi}/(6\pi)^{3/2}$.

For two arguments use the probability measure
$\dd t/(\pi\sqrt{t(1-t)})$ on $(0,1)$, and denote expectation
by $\E_2$. Define
\begin{equation}\label{eq:kervol}
 \begin{split}
 D(\xi)&=\tfrac13\E_2[a(t\xi)c((1-t)\xi)],\\
 B(\xi)&=\tfrac16\E_2[a(t\xi)a((1-t)\xi)],\qquad
 F(\xi)=\tfrac16\E_2[c(t\xi)c((1-t)\xi)] .
 \end{split}
\end{equation}
With $*$ denoting convolution over $0\le u\le\xi$ as well as
multiplication of sequences, the even equations are
\begin{equation}\label{eq:evenvol}
\begin{aligned}
 (\xi-\mathsf L)U&=hD+kB+D*U+B*V,\\
 (w\xi-\mathsf L)V&=w(kD+hF+D*V+F*U).
\end{aligned}
\end{equation}
We use the equations only for $0<\xi<1$. Apart from the
zeroth component of the first equation, all divisors in
\eqref{eq:evenvol} are bounded away from zero on $[0,1]$ for
$w$ in a connected open neighborhood $\mathcal W$ of
$\{|w|\le1,\ \re w\le0\}$. We take $\mathcal W$ invariant under
conjugation and small enough that the same holds for the odd
divisors with $|n|\ge3$.

\subsection{The free translation}
The large-$z$ bounds do not prescribe a time origin in the
inner equation. Translations multiply the inverses by an
exponential. We show that the corresponding coefficient at
order $\xi$ is the only freedom in the odd equations.
Put $l=(1+w)/96$ and $b_1=(1-w)/288$.

\begin{lemma}\label{lem:oddvol}
A continuous solution of \eqref{eq:oddvol} in $\ell^1$ with
$a,c=e+O(\xi(1+|\log\xi|))$ has expansions
\begin{equation}\label{eq:volasym}
\begin{aligned}
 a_{\pm1}&=1+l\xi\log\xi+(\kappa+b_1)\xi+O(\xi^2(1+|\log\xi|^2)),\\
 c_{\pm1}&=1+l\xi\log\xi+(\kappa-b_1)\xi+O(\xi^2(1+|\log\xi|^2)),\\
 a_{\rm h}&=\xi e_3/24+O(\xi^2(1+|\log\xi|)),\\
 c_{\rm h}&=w\xi e_3/24+O(\xi^2(1+|\log\xi|)).
\end{aligned}
\end{equation}
Here $\kappa\in\C$, the subscript $\rm h$ restricts to $|n|\ge3$,
and $e_3$ has ones at $\pm3$ only. For $\kappa=0$ there is a unique
such solution on $[0,1]$. It is even in $n$, analytic in $w\in\mathcal W$
and continuously differentiable for $\xi>0$. The remainders in
\eqref{eq:volasym} obey the same bounds after $\xi\partial_\xi$,
locally uniformly in $w$.
\end{lemma}

\begin{proof}
We determine the coefficient of $\xi$ and then solve for the
remainders.

\textbf{Step 1. The fundamental components.}
The last two expansions follow directly by substitution.
For a scalar function put
\[
 Tf(\xi)=\tfrac12\int_0^1 f(t\xi)t^{-1/2}\dd t .
\]
On $(a_1-1,a_{-1}-1,c_1-1,c_{-1}-1)$ the linear part of the
fundamental equations is
\[
 \tfrac13
 \begin{pmatrix}2&1\\1&2\end{pmatrix}
 \otimes
 \begin{pmatrix}2&1\\1&2\end{pmatrix}T .
\]
The first factor corresponds to the two fields, the second to the
two frequencies. The inhomogeneous terms at order $\xi$ are
$(2+w)\xi/216$ in the first field and $(1+2w)\xi/216$ in
the second. For example, in the first equation there are two
positions for $a_3$ and one for $c_3$, each with the other indices
$-1,-1$ at frequency $1$. The error is $O(\xi^2(1+|\log\xi|^2))$.

The four scalar operators after diagonalization are $\nu T$
with $\nu=3,1,1,1/3$. For $f=\nu Tf+g$, the identity
$2\xi(Tf)'=f-Tf$ gives
\[
 2\xi(Tf)'=(\nu-1)Tf+g.
\]
In the common direction $g=(1+w)\xi/144+
O(\xi^2(1+|\log\xi|^2))$ and $\nu=3$. Integration gives $l$ and
one free multiple of $\xi$. In the difference between the fields,
using half the difference, $\nu=1$ and $g=(1-w)\xi/432+
O(\xi^2(1+|\log\xi|^2))$. The coefficient is $b_1$ there.
The other two leading terms vanish. All homogeneous solutions
for $\nu\le1$ are excluded by the assumed bound.

\textbf{Step 2. Construction and continuation.}
Subtract the displayed terms of \eqref{eq:volasym} with $\kappa=0$.
On $0<\xi\le a_0$ use the sup norm of the remainder divided by
$\xi^{3/2}$, with the maximum of the four fundamental components
and a large fixed multiple of the $\ell^1$ norm of the other
components. In a fixed ball the norm of the linear fundamental
part is at most $3\E t_1^{3/2}=3/4$. The estimate from high to
fundamental components is bounded before weighting. The entire
high part has Lipschitz bound $O(a_0)$ before weighting because
of its divisors. The other changes in the Lipschitz bound are
$O(a_0(1+|\log a_0|))$. Choosing the weight, then $a_0$, gives a
strict contraction. The residual at zero in this ball is
$O(a_0^{1/2}(1+|\log a_0|^2))$. This proves existence and local
uniqueness, uniformly on compact parameter sets. The iterates
are analytic in $w$. For derivatives, the operator
$\xi\partial_\xi$ commutes with evaluation at $t_j\xi$. In the
differentiated iteration the coefficient on the derivative has
the same contraction bound, with an additional bounded operator
on the undifferentiated difference. Equivalently, we can add a
small multiple of the norm of the Euler derivative to the
contraction norm. This gives differentiability and the preliminary
$O(\xi^{3/2})$ derivative bound on the remainders. Substitution
first in the high equations, then in the four scalar equations
of Step 1 after differentiation, gives the stated logarithmic
bounds. In the latter equations the coefficient of a free
$\xi$ in the differentiated remainder is zero by the preliminary
bound.

For continuation from $u\ge a_0$ to $u+\delta$, take
$0<\delta<a_0/2$. If one argument is above $u$ the other two
are at most $\delta$, and the probability of this event for
each position is at most $C\delta/a_0$ by the marginal density.
Thus the new part of the equation is affine in the unknown
continuation with arbitrarily small operator norm, using only the
bounds on $[0,a_0]$ for the coefficient. The derivative equation
has the same property. One may iterate with matching values and
derivatives at $u$. The differentiated integral has the prescribed
value there since the new set has measure zero. Finitely many
steps give the assertions up to $\xi=1$. Symmetry follows from
uniqueness.
\end{proof}

Multiplication of all four inverses by $\ee^{-\kappa\xi}$
preserves \eqref{eq:oddvol} and \eqref{eq:evenvol}, including
the two masses at zero. We henceforth use the solution with
$\kappa=0$. To recover the original inverse at a positive $\xi$
we multiply by $\ee^{\kappa\xi}$.

\subsection{The singularity at one}
The only small divisor in \eqref{eq:evenvol} is $\xi-1$ on the
component $y=U_0$. We shall use the two values of a linear
functional on $(h,k)$ determined by this component.

\begin{lemma}\label{lem:evenvol}
For $w\in\mathcal W$ there is a unique locally integrable solution
of \eqref{eq:evenvol} on $[0,1)$ in $\ell^1$. The limit
\begin{equation}\label{eq:Lj}
 \mathcal L(w;h,k)=\lim_{\xi\uparrow1}(1-\xi)^{1/3}y(\xi)
                 =h\mathcal L_1(w)+k\mathcal L_2(w)
\end{equation}
exists for the continuous representative. Both functions are
analytic on $\mathcal W$ and satisfy
$\mathcal L_j(\bar w)=\overline{\mathcal L_j(w)}$.
\end{lemma}
\begin{proof}
On compact intervals short of one, division in \eqref{eq:evenvol}
gives a Volterra equation with bounded continuous kernel.
Iteration converges by the exponential series, and the integral
gives a continuous representative for every locally integrable
solution. The kernels in \eqref{eq:kervol} have first derivatives
bounded by $C(1+|\log\xi|)$ by \lem{lem:oddvol}. Since
$D_0(0)=2/3=:\alpha$, we can write
\begin{equation}\label{eq:volpsi}
 \begin{aligned}
 (\xi-1)y&=\alpha\int_0^\xi y(u)\dd u+\psi(\xi),\\
 (1-\xi)^{1/3}y(\xi)&=-\psi(0)-
     \int_0^\xi (1-v)^{-2/3}\psi'(v)\dd v .
 \end{aligned}
\end{equation}
The second identity follows by differentiation and integration.
In $\psi'$ the coefficient multiplying $y(\xi)$ directly is zero.
Indeed, the kernel on $y$ in $\psi$ is $D_0-\alpha$.

On $[1-\delta,1)$ use the sup norms of $(1-\xi)^{1/3}y$
and of the other components in $\ell^1$. The equations for
the other components have Lipschitz bound $C\delta^{2/3}$ on
this interval, keeping the earlier history fixed. The bound
for $\psi'$ on differences is $C$ since
\[
 \int_0^v(v-u)^{-1/4}(1-u)^{-1/3}\dd u
 \le \int_0^v(v-u)^{-7/12}\dd u\le12/5.
\]
The bound in the second equation of \eqref{eq:volpsi} is therefore
$C\delta^{1/3}$. This gives a contraction for $\delta$ sufficiently
small. Its last integral converges at $1$, locally uniformly in
$w$. The linearity and both analytic assertions now follow from
the iterations and real coefficients at real $w$.
\end{proof}

We can now express the outgoing coefficient $S$ in terms of
the two limits at one. The translation in \eqref{eq:volasym}
must be restored in this comparison.

\begin{proposition}\label{prop:LS}
For the limiting solution in \lem{lem:limit} let $\kappa$
denote its coefficient in \eqref{eq:volasym}, before the
exponential normalization. Then
\begin{equation}\label{eq:LS}
        \ee^\kappa\mathcal L(w;h,k)
         =-\frac{\ii\,\Gamma_{\rm E}(1/3)}{2\pi} S ,
\end{equation}
where $\Gamma_{\rm E}$ denotes Euler's gamma function.
\end{proposition}
\begin{proof}
On the line $z=\gamma+\ii v$ take the inverse of $H_0-h$ and
average it over $1-r<\xi<1$, $0<r<1/2$. By
\lem{lem:evenvol} and the exponential normalization, the average is
\[
       \tfrac32\ee^\kappa\mathcal L(w;h,k) r^{-1/3}
                       +o(r^{-1/3}).
\]
Use \eqref{eq:missing} on $v>0$ and the incoming estimate in
\eqref{eq:eveninner} on $v<0$, with bounded errors near $v=0$.
The contribution of both errors to
the average is at most
\[
 C_{\gamma}\int_\R \frac{1+\log(2+|v|)}{1+|v|}
              \min\left(1,\frac{1}{r|v|}\right)\dd v
      \le C_{\gamma}'(1+|\log r|^2).
\]
Here we used Plancherel with the interval indicator
multiplied by $\ee^{\gamma\xi}$. Replacing $z^{-2/3}$ on $v>0$
by $\ee^{-\ii\pi/3}v^{-2/3}$ costs $O_{\gamma}(1)$ since the
difference is integrable.

For the remaining integral insert $\ee^{-\theta v}$,
$\theta>0$, and use $a=1-\xi$. Its value is
\[
 \frac{S\ee^{-\ii\pi/3}\Gamma_{\rm E}(1/3)}{2\pi r}
       \int_0^r\ee^{-\gamma a}(\theta+\ii a)^{-1/3}\dd a.
\]
We can let $\theta\downarrow0$ on both sides, using
$v^{-2/3}\min(1,(rv)^{-1})$ after averaging on the
transform side and $a^{-1/3}$ on the other.
The phase in the integral contributes $\ee^{-\ii\pi/6}$,
so comparison of the coefficients of $\tfrac32 r^{-1/3}$
gives \eqref{eq:LS}.
\end{proof}

\subsection{Exceptional values of the diffusion ratio}
The proof of nonvanishing uses a single real inequality on
the diffusion arc. We give the rational enclosure, including
the infinite Fourier tails and the subdivision of the
parameter interval, in Appendix~\ref{sec:arc}.
\begin{lemma}\label{lem:arc}
For $0\le p\le1$,
\begin{equation}\label{eq:arcbound}
 \re\mathcal L_1((p-\ii)/(p+\ii))<-0.08.
\end{equation}
\end{lemma}

For $w(p)=(p-\ii)/(p+\ii)$ put
\begin{equation}\label{eq:exception}
 \mathcal P=\left\{p\in(0,1):
 |\mathcal L_1(w(p))|^2-\ee^{2\pi p}|\mathcal L_2(w(p))|^2=0\right\}.
\end{equation}
This definition only involves integrals on the unit interval.
The next proposition justifies the uniformity in the phases in
the passage from complex to real time.
\begin{proposition}\label{prop:nonvanish}
The set $\mathcal P$ is finite. For $p\in(0,1)\setminus\mathcal P$
every limiting solution in \lem{lem:limit} has a nonzero outgoing
coefficient.
\end{proposition}
\begin{proof}
The two squared moduli without the exponential in
\eqref{eq:exception} are real analytic on a neighborhood of
$[-1,1]$. Both are even since $w(-p)=\overline{w(p)}$.
If the difference in \eqref{eq:exception} vanished identically,
then $(\ee^{2\pi p}-\ee^{-2\pi p})|\mathcal L_2(w(p))|^2=0$
throughout the interval. Both functions would therefore be
zero, contrary to \lem{lem:arc}. The zeros of this difference
on $[0,1]$ are isolated and hence finite in number. Off this finite set,
$h\mathcal L_1+k\mathcal L_2\ne0$ by the reverse triangle
inequality. Equation \eqref{eq:LS} gives the conclusion.
\end{proof}

Equality of moduli in \eqref{eq:exception} is necessary for
cancellation. The phase relation is given in
\cor{cor:phase}. The set $\mathcal P$ may be empty.

\begin{proof}[Proof of \prop{prop:radiation}]
If the uniform lower bound failed for every small interval of
$\chi$, there would exist $\eta\to0$, $\chi\to0$ and $X$ with
$g(X)\le g_0$ and $Q_\eta(X)\to0$. Lemmas~\ref{lem:limit}
and \ref{lem:reverse} would give a limiting solution with
$S=0$. This contradicts \prop{prop:nonvanish}.
\end{proof}

\section{Spatial variation of the free oscillation}\label{sec:moving}

At the vertex, \eqref{eq:q} subtracts only the leading forced
response. Its next term in the physical field has order $\eta^3$.
If $Q_\eta$ is small, this correction can exceed the oscillation
we want to follow. We subtract a solution that stays small for
a prescribed time by imposing terminal data on its zero
harmonic. Analyticity in the center $X$ then allows us to
estimate the remaining amplitude even near its zeros.

\subsection{Moving the time interval with the center}
For $g(X)\le g_0$ write the triangle \eqref{eq:triangle}
in coordinates $\xi=x-t_X,y$ with $t=t_X+\xi+\ii y$. The triangle in $(\xi,y)$ is independent
of $X$. Both $t_X$ and the data can be continued to a
fixed complex neighborhood of this real set. In the
continuation the reflected fields are separate unknowns.
The constants in the following estimates are uniform on
some such neighborhood, which may be decreased a fixed
number of times.

Use time $\tau=(t-x_f(X))/\eta$ after the vertex, and write
\[
 s_f(X)=s_0+\eta^3 x_f(X),\qquad \gamma(X)=\partial_X t_X .
\]
For a pair $P$ of sequences of polynomials let
$\mathcal F_m(\tau,X,P)$ be the right hand side of the
real evolution in this time, with projection to degree $m$.
Its first field, with second field denoted by $P^*$, is
\begin{equation}\label{eq:fastpoly}
 \begin{split}
 (\mathcal F_m)_n={}&
 (s_f(X)+\eps\tau-\ii-D\Lambda\eta^4 n^2N^2)P_n\\
 &+D\Lambda\eta^4(2\ii nN\partial_Z+\partial_Z^2)P_n
   -\beta[P^2 P^*]_n+\eta^2 f_X\mathbf1_{\{n=0\}} .
 \end{split}
\end{equation}
Here $f_X$ is projected to degree $m$. Use the reflected
coefficients in the second field as in \eqref{eq:jets}. In particular $s_f(X)$ is continued in
the same way for both. For a pair we use the sum of the
two norms. Put
\[
 m=\lceil L^2\rceil,\qquad a=\eta^{5/4}.
\]
Let $P(X,Z)$ be the pair $(u,v)$ of \eqref{eq:jets} at the
vertex, projected to degree $m$. We write $O(\eta^\infty)$
for a bound $O_j(\eta^j)$ for each fixed $j>0$.

\begin{lemma}\label{lem:translate}
The coefficients of $P$ are holomorphic in $X$. For each
fixed $A>0$, on radius $Aa$,
\begin{equation}\label{eq:translate}
 \begin{gathered}
 \|P_{\ne0}\|_{Aa}\le C\sqrt\eta,\qquad
  |P_0+\eta^2f_X/\Lambda|_{Aa}\le C\eta^{8/3},\\
 \left\|(\partial_X-\partial_Z)P-
        \frac{\gamma(X)}{\eta}\mathcal F_m(0,X,P)\right\|_{Aa}
       =O(\eta^\infty).
 \end{gathered}
\end{equation}
The second bound in the first line is for the first field,
with the corresponding bound for the second.
\end{lemma}

\begin{proof}
We verify the continuation and the derivative identity
separately.

\textbf{Step 1. A common domain.}
We can use the moving triangle even for $g(X)\le3g_0/2$.
Indeed $x_i=t_X-h_0-2g_0\le t_*-h_0-g_0/2$, and
\lem{lem:lattice} holds up to $3g_0$. At $\xi=-\Delta_0$
the data are bounded and holomorphic in $X$ by
\prop{prop:entrance}, with spare width in space and time.
The distances to the two shifted centers are
$|-\eta\Gamma L\pm\ii Y-\xi-\ii y|$, independent of $X$.
The expansions \eqref{eq:polarform} hold in the continued
coordinates, with coefficients analytic in $X$. Indeed the
positive real products are bounded away from zero, and their
fractional powers use the local branches from real $X$.
Both singularities of \eqref{eq:pair} translate by $t_X$. At fixed positive
distances the continuations and their bounds follow by
compactness from \lem{lem:slit}. Thus every comparison in
\prop{prop:jets} has the same bound on a small fixed
neighborhood. The path estimates use only the real increments
of $\xi,y$ and the leading rates, since the change in $t$
in the linear coefficients costs $O(\eta^2)$. In the lower
region we use the reflected expansions continued from the
real axis. The estimates for the two fields apply there
with their roles reversed. The integral iterations are
holomorphic in $X$ on the common domain. This gives the first
line of \eqref{eq:translate} by \eqref{eq:localbounds}, since
$Aa=o(\eta)$.

\textbf{Step 2. Dependence on the center.}
On the original polynomials of degree $m_*$ apply
\[
             \mathcal V=\partial_X-\partial_Z-\gamma(X)\partial_\xi
\]
to the two transport equations. It annihilates the explicit
time argument and commutes with the transport derivatives.
Ignoring for a moment projection, it also annihilates
$f(X+Z)$. For every product, differentiating the Taylor
projection instead of projecting the derivative costs only
the coefficient of degree $m_*+1$ times $m_*+1$ at degree
$m_*$. On half the radius in \eqref{eq:radius} this is
$O(\eta^{-C}2^{-m_*})$, including the same error for $f$.
The linear spatial derivatives commute with $\partial_Z$.
Consequently $\mathcal V(u,v)$ satisfies the linearized system
up to this error.

At the initial section $\partial_X-\partial_Z$ differentiates
the time argument by $\gamma(X)$ up to the same Taylor error.
The initial $\partial_\xi$ agrees with the actual time
derivative of the data up to exponentially small errors,
by the Cauchy--Riemann defect estimate in \sref{sec:jets}.
These differentiations are valid componentwise. For fixed
$\eta$ we can also sum the derivatives in the norm. The
initial data have two extra moments in $n$ as in the proof
of \prop{prop:jets}. The equations and the $y$ derivative bounds thus give the
needed $\xi$ derivatives. One may first differentiate in
the interior and take limits on the edges.

The linearized bound used for the defect in
\sref{sec:jets} applies on half the radius, taking $R_*$
sufficiently large for that radius. The loss is polynomial.
At the vertex $\partial_\xi(u,v)$ equals the right side
of the horizontal equation up to the exponentially small
defect. Projecting to degree $m$ commutes with projected
products. For $|n|\ge2$ the damping retained after
\eqref{eq:derjet} gives $|n|\ee^{-c_2 n^2 l/\eta}\le C(\eta/l)^{1/2}$
over a horizontal distance $l>0$. Since this bound is integrable
at $l=0$, \eqref{eq:localbounds} and the initial moment estimate
give a bound polynomial in $\eta^{-1}$ for the extra moment
needed by $n\partial_Z$ in \eqref{eq:fastpoly}.
Thus the commutators with
$\partial_Z,\partial_Z^2$ on $Aa$ are $O(\eta^\infty)$ by
the spare radius of order $\eta$ and $m\ge L^2$.
This proves the second line of \eqref{eq:translate}.
\end{proof}

\subsection{Removing the bounded forced solution}
We need the real evolution for times of order $L$ after
the vertex. We impose a terminal condition on the zero
harmonic at $L^2$ so that its influence at the vertex is
smaller than any power of $\eta$. We use both fields for
complex $X$.

\begin{definition}\label{def:mismatch}
For $g(X)\le g_0$ let $S$ be the solution of size $O(\sqrt\eta)$ of
\begin{equation}\label{eq:stableaux}
 S'=\mathcal F_m(\tau,X,S),\qquad
 S_{\ne0}(0)=P_{\ne0},\qquad S_0(L^2)=0 .
\end{equation}
Define the pair of polynomials and the two scalar amplitudes
\begin{equation}\label{eq:dmoving}
 \begin{gathered}
 \mathcal D_\eta(X,Z)=\eta^{-8/3}(P_0(X,Z)-S_0(0,X,Z)),\\
 d_\eta(X)=\mathcal D_\eta(X,0)_{\rm first},\qquad
                 q_\eta(X)=\ee^{K_*}|d_\eta(X)|\quad(X\ \text{real}).
 \end{gathered}
\end{equation}
The subscript $\rm first$ refers to the first field. For real
$X$ the coefficients of the second polynomial are the complex
conjugates of those of the first.
\end{definition}

The next lemma specifies the small solution and compares
$d_\eta$ with the amplitude of \eqref{eq:q}. We also estimate
$(\partial_X-\partial_Z)\mathcal D_\eta$ to relate changes
in the center to changes in the displacement.
\begin{lemma}\label{lem:mismatch}
On each fixed multiple of the radius $a$ the problem
\eqref{eq:stableaux} has a unique solution of norm
$O(\sqrt\eta)$ on $0\le\tau\le L^2$. It is holomorphic
in the center $X$ and satisfies
\begin{equation}\label{eq:stablesizes}
 \|S_{\od}\|_{Aa}\le C_A\sqrt\eta,\qquad
 \|S_{\ev\setminus\{0\}}\|_{Aa}\le C_A\eta^3,\qquad
                         |S_0|_{Aa}\le C_A\eta^2 .
\end{equation}
In particular $\|\mathcal D_\eta\|_{Aa}\le C_A$,
$d_\eta=Q_\eta+O(\eta^{1/3})$ and
\begin{equation}\label{eq:relsp}
 \|(\partial_X-\partial_Z)\mathcal D_\eta\|_{Aa}
 \le C_A\frac{|\gamma|}{\eta}\|\mathcal D_\eta\|_{Aa}
                                      +O(\eta^\infty).
\end{equation}
\end{lemma}

\begin{proof}
We use the gap between the rate $p$ at zero and the rates
at all other frequencies, both for the mixed problem and
for its derivative.

\textbf{Step 1. The integral equation.}
On radius $Aa$ the norm of $\partial_Z$ is at most $m/(Aa)$.
The two spatial terms in \eqref{eq:fastpoly} therefore cost
at most
\[
             C_A(|n|\eta^{3/4}L^2+\eta^{3/2}L^4).
\]
The diagonal propagator including these terms on $|n|\ge2$
has forward bound $\exp(-c n^2(\tau-\tau'))$ since
$D\eta^4N^2=1+O(\eta)$ and $s_f=p+O(\eta)$.
The bound on $|n|=1$ is $2$ on the full interval since
$(\eta+\eta^{3/4}L^2)L^2=o(1)$. At zero the backward
bound is $\exp(-p(\tau'-\tau)/2)$ for $\tau'\ge\tau$.
We integrate the nonzero components forward from their
initial data and the two zero components backwards from zero.
On a ball of radius $C_1\sqrt\eta$ the cubic gives a Lipschitz
bound $O(C_1^2\eta L^2)$ after integration. For $C_1$
large enough for the initial and forced terms the map
is a contraction into the ball. The same argument gives
uniqueness in any larger fixed multiple of this ball,
holomorphic dependence and consistency on different radii.
Reflection gives the stated relation of the two fields.

Every term at an even frequency contains an even input.
Using the bounded time integrals on the even propagators
gives first $\|S_{\ev}\|_{Aa}\le C\eta^2+C\eta\|S_{\ev}\|_{Aa}$
in the time supremum norm, and then $C\eta^3$ on its nonzero
components. This proves \eqref{eq:stablesizes}. On comparing
the first zero equation with the constant $-\eta^2 f_X/\Lambda$,
the residual is $O(\eta^3)$, including the detuning, spatial
term and the cubic. The terminal mismatch costs
$O(\eta^2\exp(-pL^2/2))$ at zero time. Thus
\[
                  |S_0(0)+\eta^2 f_X/\Lambda|_{Aa}\le C\eta^3
\]
in that field. The amplitude comparison follows from
\eqref{eq:q} and \eqref{eq:translate}.

\textbf{Step 2. The derivative of the mixed problem.}
Put $R=(\partial_X-\partial_Z-(\gamma/\eta)\partial_\tau)S$.
Since $s_f'=\eta^3\gamma=\eps\gamma/\eta$, this derivative
annihilates the explicit slow time in \eqref{eq:fastpoly}.
The equations for $R$ are the linearized ones up to
$O(\eta^\infty)$ in the norm on $Aa$, by the projection
estimate of \lem{lem:translate} on using $2Aa$ in Step 1.
The two extra Fourier moments needed for time differentiation
are finite for fixed $\eta$. For instance, for the nonzero
modes the forward equations with the known zero components
have finite initial moments. The product inequality in
\sref{sec:jets} propagates them. At the terminal
end $R_0(L^2)=-(\gamma/\eta)\partial_\tau S_0(L^2)$ is bounded.
At the initial end \eqref{eq:translate} gives
\[
 R_{\ne0}(0)=\frac{\gamma}{\eta}\left(
     \mathcal F_m(0,X,P)-\mathcal F_m(0,X,S(0))\right)_{\ne0}
                                      +O(\eta^\infty).
\]
The linear terms cancel because $P_{\ne0}=S_{\ne0}(0)$.
The norm of the difference
on the right before multiplication by $\gamma/\eta$ is at
most $C\eta\|P_0-S_0(0)\|_{Aa}$.

In the integral equation for $R$ use the norm
$\sup_\tau\exp(-p\tau/4)\|R(\tau)\|_{Aa}$. Both propagators
then have bounded integrals, with Lipschitz bound $O(\eta)$
for the linearized cubic. The weighted terminal contribution
is $O(\eta^\infty)$, so
\[
 \|R(0)\|_{Aa}\le
 C|\gamma|\|P_0-S_0(0)\|_{Aa}+O(\eta^\infty).
\]
By the definition of $R$ and \eqref{eq:stableaux},
\[
 (\partial_X-\partial_Z)S_0(0)
 =R_0(0)+\frac{\gamma}{\eta}\big(\mathcal F_m(0,X,S(0))\big)_0 .
\]
For $P$ the analogous formula holds with $O(\eta^\infty)$
in place of $R_0(0)$ by \eqref{eq:translate}.
By the spatial bounds of Step 1, the difference of the two zero
components of $\mathcal F_m$ has norm at most $C\|P_0-S_0(0)\|_{Aa}$.
Subtracting and dividing by $\eta^{8/3}$ gives \eqref{eq:relsp}.
\end{proof}

\subsection{The incident phase and the order of cancellation}
By \lem{lem:arc} the two coefficients in \eqref{eq:Lj}
cannot vanish together. If one lattice limit of $d_\eta$
vanished on an interval as $\chi\to0$, the two terms would have
to cancel at every point of the interval. We first show why
the phase required for this is impossible.

\begin{lemma}\label{lem:phase}
In every lattice limit of \lem{lem:lattice} the function
\[
 \Phi_+\Phi_-=(2M\mathcal T)^{-\ii p}
                         C_+C_-/\sqrt{PQ}
\]
for $\chi=0$ is nonconstant on each real interval with
positive inputs.
\end{lemma}
\begin{proof}
Write $C=C_+C_-$ and $C^\#(X)=\overline{C(\bar X)}$ in
the limit. Then $PQ=CC^\#$. Constancy of the square of
the indicated phase would imply
\begin{equation}\label{eq:phaseid}
 \frac{(C/C^\#)'}{C/C^\#}=2\ii p\,\mathcal T'/\mathcal T .
\end{equation}
If $P=Q$ identically, $\mathcal T=1/(6P)$ and $P$ has a
complex zero by \lem{lem:lattice}. The right side has
nonreal residue there, whereas a logarithmic derivative
of a meromorphic function has integer residues.

If $P\ne Q$ as functions, the meromorphic quotient $P/Q$
has a zero or a pole. Otherwise it has an entire logarithm.
The mean bound on its real part in Step~2 of the proof of
\lem{lem:lattice} gives a polynomial logarithm. Periodicity
then implies it is linear with purely imaginary slope, and
positivity on a real interval implies zero slope. Reflection
would give $P/Q=1$. On any subinterval with distinct inputs
integration in \eqref{eq:g} gives
\[
 \mathcal T=\frac{P+Q}{2(P-Q)^2}
                      -\frac{PQ}{(P-Q)^3}\log(P/Q).
\]
Continue around a zero or pole of $P/Q$ along a loop avoiding
the discrete zeros and poles of the factors. The change of
$\mathcal T$ is a nonzero meromorphic germ $J$, an integer
multiple of $2\pi\ii PQ/(P-Q)^3$. After two circuits it
is $2J$. On the other hand \eqref{eq:phaseid} is a scalar
linear differential equation for $\mathcal T$ with single
valued meromorphic coefficient. We may avoid its poles on
the same loop. The two returns thus give $c\mathcal T$
and $c^2\mathcal T$ for some $c\ne0$. The identities
$(c-1)\mathcal T=J$, $(c^2-1)\mathcal T=2J$ are inconsistent.
\end{proof}

We can test cancellation on the real axis, including at
$p\in\mathcal P$. The test concerns the leading amplitude
and does not imply the vanishing of higher corrections.

\begin{corollary}\label{cor:phase}
Take any sequence $\eta\downarrow0$, $\chi\to0$ and $X$
with $g(X)\le g_0$. Let $\Phi_\pm$ be the actual phases
in \eqref{eq:polar}, and $w=w(p)$. Then $d_\eta(X)\to0$
if and only if
\begin{equation}\label{eq:phasetest}
 \mathcal L_1(w)+w\ee^{\pi p}\eta^{-\ii\chi}
                 \Phi_+\Phi_-\,\mathcal L_2(w)\longrightarrow0 .
\end{equation}
\end{corollary}
\begin{proof}
Every subsequence has a further subsequence as in
\lem{lem:limit}. By \eqref{eq:innerconstants} the limit
of $w\ee^{\pi p}\eta^{-\ii\chi}\Phi_+\Phi_-$ is $k/h$
there, with $h\ne0$. By \prop{prop:LS} the expression
in \eqref{eq:phasetest} tends to zero precisely when the
outgoing coefficient $S$ in \eqref{eq:outgoing} is zero.
This is equivalent to $d_\eta(X)\to0$ on that subsequence
by Lemmas~\ref{lem:reverse} and \ref{lem:mismatch}.
Applying this argument to any subsequence on which one
of the two moduli is bounded below proves both implications.
\end{proof}

We next use the analytic neighborhood of \lem{lem:translate}
to bound the order of a cancellation. Statements about
complex zeros refer to a finite number of disks covering
the region of interest.
\begin{proposition}\label{prop:order}
Fix any $0<p<1$. There are $\chi_0,c_2>0$ and a positive
integer $d$ such that for $|\chi|\le\chi_0$ and all small
$\eta$,
\begin{equation}\label{eq:finiteorder}
 \max_{0\le j\le d}|\partial_X^j d_\eta(X)|\ge c_2
                                \qquad(g(X)\le g_0).
\end{equation}
This real set can be covered by a bounded number of disks
of radii bounded below, on twice each of which
\begin{equation}\label{eq:factord}
 d_\eta(z)=G(z)\prod_{j=1}^k(z-z_j),\qquad
 k\le d,\qquad |G|+|G|^{-1}+|G'|\le C .
\end{equation}
The centers of the disks are real. The zeros in each product
are counted with multiplicities.
\end{proposition}
\begin{proof}
If \eqref{eq:finiteorder} failed, there would be a sequence
with $\eta\to0$, $\chi\to0$ and centers tending to a real
point, such that every fixed derivative including order zero
tends to zero at the centers. By \lem{lem:mismatch}, local
uniform compactness gives a holomorphic limit on a disk of
fixed radius about that point. It vanishes there by its
Taylor series. In particular $Q_\eta\to0$ throughout a
smaller real interval, using the moving triangles. The
estimates on these triangles hold on that interval even if
an endpoint of $\{g\le g_0\}$ occurs inside it, by Step~1
of \lem{lem:translate}. In particular the same proof of
\cor{cor:phase} applies there, since the terms in
\eqref{eq:phasetest} use only the moving triangle.

Take a lattice limit on this interval and a limit
$\zeta$ of $\eta^{-\ii\chi}$ along the same subsequence.
By \cor{cor:phase}, throughout this interval
\[
      \mathcal L_1(w)+w\ee^{\pi p}\zeta
                      \Phi_+\Phi_-\,\mathcal L_2(w)=0
\]
with the limiting phases at $\chi=0$. Since $\mathcal L_1(w)\ne0$
by \lem{lem:arc}, this identity requires $\mathcal L_2(w)\ne0$.
Then $\Phi_+\Phi_-$ would be constant, contrary to \lem{lem:phase}.
This proves \eqref{eq:finiteorder}.

For the factorization, center a fixed small disk at any
point in question. Every locally uniform limit on such
translated disks has order of vanishing at most $d$ at zero.
For each limit choose a smaller circle containing only its
possible zero at the center and with no zeros on it.
By the argument principle, for functions sufficiently close
on the closed disk all zeros inside are in the concentric
disk of one quarter the radius, and the number is unchanged.
After division by the corresponding product the function
and its reciprocal are uniformly bounded on the circle and
hence inside. Cauchy's inequality bounds the derivative on
half the disk. Compactness gives uniform constants and a
positive lower bound for the available radii, by using a
finite subcover of the family of translated functions and
its limits. Covering the real set by disks with a quarter
of these radii gives \eqref{eq:factord}.
\end{proof}

\subsection{Two spatial scales for the first hit}
For the maximum we control the amplitude near the minima of $g$
on $\{g\le C_0\eta L\}$ with $C_0$ fixed and large. For the root
mean square we compare the normalized length $F_\eta(h)$ at a
trial height $h$ with $\rho^2/p$ to find the quantile in
\eqref{eq:qexit}. Figure~\ref{fig:sublevels} shows the two scales.
\begin{figure}[tbp]
 \centering
 % Schematic only. Two wells on a period. On the central part of each
% well use a parabola, so both pairs of chord endpoints lie on the curve.
\begin{tikzpicture}[x=1.13cm,y=1cm,>=Stealth,font=\small,line join=round]
  \draw[->,thin] (0,0)--(8.42,0) node[right] {$X$};
  \draw[->,thin] (0,0)--(0,2.02) node[above] {$g(X)$};
  \draw[thin] (8,.06)--(8,-.06);
  \node[below] at (0,0) {$0$};
  \node[below] at (8,0) {$2\pi$};
  \draw[dashed,edgeblue] (0,1.12) node[left] {$h$} --(8,1.12);
  \draw[densely dotted,poleorange,thick]
    (0,.28) node[left] {$C_0\eta L$} --(8,.28);
  \foreach \m/\j/\leftpeak/\rightpeak in {2/1/1.78/1.61,6/2/1.61/1.78} {
    \begin{scope}[shift={(\m,0)}]
      \draw[thick] (-2,\leftpeak) .. controls (-1.5,\leftpeak) and (-1.2,1.568) .. (-1,1.12)
         parabola bend (0,0) (1,1.12)
         .. controls (1.2,1.568) and (1.5,\rightpeak) .. (2,\rightpeak);
      \draw[edgeblue,line width=1.65pt] (-1,1.12)--(1,1.12)
            node[midway,above] {$\ell_{\j}$};
      \draw[poleorange,line width=1.65pt] (-.5,.28)--(.5,.28);
      \fill (0,0) circle (1.35pt);
    \end{scope}
  }
  \node[right] at (8.35,1.12)
    {$F_\eta(h)=\dfrac{\ell_1+\ell_2}{2\pi}$};
\end{tikzpicture}
 \caption{Thick segments mark sublevel sets of $g$ at one sweep rate (schematic).}
 \label{fig:sublevels}
\end{figure}
Put
\begin{equation}\label{eq:qmax}
 q_*=\max_{g(X)\le g_0}\ee^{-pg(X)/\eta}q_\eta(X),\qquad
                 A_X=\ee^{-K_*+pg(X)/\eta}q_* .
\end{equation}
Let $\mathcal B_\eta$ be the union of the real intervals
of radius $2\eta$ about the real parts of all zeros used in
\eqref{eq:factord}. Coordinates are taken modulo $2\pi$.
Its length is $O(\eta)$. When \eqref{eq:nonzeroq} holds,
we may decrease the disk radii by a fixed factor to have
no such zeros, by Cauchy's inequality and \lem{lem:mismatch}.

\begin{lemma}\label{lem:twoscales}
Under \prop{prop:order}, $c\eta^{d/2}\le q_*\le C$.
With $a=\eta^{5/4}$ define
\[
 B_X=\|\mathcal D_\eta(X,Z)-\mathcal D_\eta(X,0)\|_a .
\]
For every fixed $C_0$ and $g(X)\le C_0\eta L$ we have
\begin{equation}\label{eq:nearm}
               |d_\eta(X)|\le A_X,\qquad
               B_X\le C\eta^{3/4}L A_X .
\end{equation}
For $g(X)\le g_0$, $X\notin\mathcal B_\eta$ we have
\begin{equation}\label{eq:awaym}
 |d_\eta(X)|\ge c\eta^d,\qquad B_X\le C\eta^{1/4}|d_\eta(X)|.
\end{equation}
The last estimates also hold at real points within $\eta/2$
of such an $X$ in the domain, and $|d_\eta|$ there is
comparable to $|d_\eta(X)|$.
\end{lemma}

\begin{proof}
Within $\sqrt\eta$ of a minimum, $g\le C\eta$ by the second
derivative bound. In this interval one can stay at distance
$c\sqrt\eta$ from each of the at most $d$ zeros in the
local product. This proves the lower bound for $q_*$.
The upper bound follows from \lem{lem:mismatch}.

We next estimate the center values on a complex disk of
radius $r$ about $X$. Near the minima, take
$r=\sqrt\eta/L$. The bound $|\gamma(X)|\le C\sqrt{g(X)}$
follows from nonnegativity of $g$ and the uniform second
derivative bound, by Taylor expansion towards smaller values.
In particular $|\gamma|\le C\sqrt{\eta L}$ throughout the
disk. On its real diameter $g$ changes by $O(\eta)$, so
$|d_\eta|\le C A_X$ there. This bound holds on the full
disk with a changed constant. Indeed, on the diameter choose
a point at distance at least $c r$ from all the local
zeros. Its distance to each zero is then at least a fixed
multiple of the largest distance to that zero anywhere
in the disk. Now use \eqref{eq:factord}. Away from
$\mathcal B_\eta$ use $r=\eta/2$. Each factor in
\eqref{eq:factord} has modulus at least $\eta$ and varies
by a bounded factor on this disk. This gives the lower
bound in \eqref{eq:awaym} and the bound
$C|d_\eta(X)|$ on the disk. The same argument works
at the indicated neighboring points. Reflection gives
the same disk bounds for the second field.

To pass to the polynomial, denote these upper bounds for
the center values by $M_0$, and let $M(v)$ be the supremum
of $\|\mathcal D_\eta\|_a$ on the disk of radius $v$.
For $0\le v<v'\le r$ we have
\begin{equation}\label{eq:polyd}
 \sup_{|z-X|\le v}B_z
 \le Ca\left(\frac1{v'-v}+
       \frac{\sup_{|z-X|\le r}|\gamma(z)|}{\eta}\right)M(v')
                                             +O(\eta^\infty).
\end{equation}
Here for complex centers $B_z$ uses both fields as before.
Indeed the nonconstant terms are bounded by $a$ times the
norm of the $Z$ derivative. Apply \eqref{eq:relsp} and
Cauchy's inequality in the center variable. Since $M(v)$
is at most $2M_0$ plus the left side, we iterate \eqref{eq:polyd}
on equally spaced radii from $0$ to $r$, in a fixed number
of steps larger than $4d+8$. The multiplier is
$O(\eta^{3/4}L)$ in the first case and $O(\eta^{1/4})$
in the second. Since $M(r)=O(1)$ and $M_0$ may be taken
at least $c\eta^d$, this proves both assertions.
\end{proof}

\section{Growth and saturation on the real axis}\label{sec:growth}

The free part of the zero harmonic at the vertex has physical
amplitude $\eta^{8/3}d_\eta(X)$. Its growth to a small fixed
value takes a time of order $L$ in physical units at points
where $|d_\eta|$ has a polynomial lower bound. To determine
the spatial average, we also need control over a much longer
interval, of order $1/\eta$. We first relate the local
polynomials to the solution of \eqref{eq:local}.

Take $\chi_0$ small enough for \prop{prop:order}, for
\prop{prop:radiation} if $p\notin\mathcal P$, and for
\begin{equation}\label{eq:stabchi}
 p-|\chi|>0,\qquad p^2+2p\chi<1\qquad(|\chi|\le\chi_0).
\end{equation}
The first inequality will be used for stability at long
wavelengths and the second for decay of the fast harmonics.
On bounded intervals of $t$ we have
\begin{equation}\label{eq:plateau}
 s=P_\eta+O(\eta^2),\qquad P_\eta=p+B\eta .
\end{equation}

\subsection{Real comparison on a spatial interval}
Fix $X$ and use the fast variables
$y=(X'-X)/(\sqrt D\,\eta^2)$, $\tau=(s-s')/\eps$, with a
chosen starting time $s'$. The solution, extended periodically
to the line, satisfies
\begin{equation}\label{eq:fast}
 u_\tau=(s-\ii)u+\Lambda u_{yy}-\beta|u|^2u
                       +\eta^2 f(X+\sqrt D\,\eta^2 y).
\end{equation}
We need two elementary bounds on this equation.

\begin{lemma}\label{lem:real}
The solution starting at $-T$ exists and is uniformly bounded
in the supremum norm up to $s=p+1$. A uniform bound also
holds for solutions on the line with
bounded uniformly continuous initial data, starting at any
$s'\in[-T,p+1]$ and continued up to $p+1$. The bound may
depend on the initial supremum norm.
Suppose $u,\widetilde u$ are bounded on $0\le\tau\le T_1$
and the equation for $\widetilde u$ has residual $R_1$.
Then with $\|v\|_*=\sup_{y\in\R}\ee^{-|y|}|v(y)|$,
\begin{equation}\label{eq:realweight}
 \|(u-\widetilde u)(\tau)\|_*
 \le C\ee^{C\tau}\left(\|(u-\widetilde u)(0)\|_*+
             \sup_{0\le v\le \tau}\|R_1(v)\|_*\right)
\end{equation}
for $0\le\tau\le T_1$. The constants depend only on the
uniform bounds and fixed equation parameters.
\end{lemma}
\begin{proof}
Take a translate $\zeta$ of $\exp(-\sqrt{1+y^2})$.
Integration by parts, using $|\zeta'|\le\zeta$ and
$\re\Lambda=p>0$, gives
\[
 \frac{\dd}{\dd\tau}\int\zeta|u|^2\dd y
 \le C-\int\zeta |u|^2\dd y-c_1\int\zeta(|u_y|^2+|u|^4)\dd y .
\]
The terms of order at most two are absorbed by the quartic.
One can apply the inequality after a positive time of local
existence and pass to the initial time by continuity. Thus
the $L^2$ norm on every unit interval is uniformly bounded.
The heat kernel of $\Lambda\partial_y^2$ has modulus bounded
by $Ct^{-1/2}\exp(-c_2 y^2/t)$. For $0<t\le1$ it maps this
uniformly local $L^2$ bound to a supremum bound $Ct^{-1/4}$,
by summing the kernel estimates on unit intervals.

Starting at any time, the integral formula and the $L^1$
kernel bound give for $M_l=\sup_{0<t\le l}t^{1/4}\|u(t)\|_\infty$
with time measured from that start,
$M_l\le C+C l^{1/2}(1+M_l^3)$.
By continuity this bounds $M_l$ on a uniform short interval.
Restarting and using the initial supremum bound for the first
short interval gives the assertion and continuation.
For \eqref{eq:realweight} the same Gaussian has
$\int|G_t(y)|\ee^{|y|}\dd y\le C\ee^{Ct}$.
The difference equation has bounded Lipschitz coefficient,
so Gronwall with this exponential weight gives the result.
\end{proof}

For the reconstruction in \eqref{eq:reconstruct} the available
half-length in $y$ is $R_*/(2\sqrt D\,\eta)$. Multiplication
by a smooth cutoff equal to one on half of this interval and
zero outside it costs $C\eta^{-C}\exp(-cR_*/\eta)$ in the
weighted residual, including the forcing outside the interval.
Indeed the derivative in $y$ has the factor
$\sqrt D\,\eta^2 N=O(1)$ for the fast angle derivative and
$\sqrt D\,\eta^2$ for the slow derivative. The first moment
bound and the Taylor norms on a spare radius therefore suffice.
The same comparison works at points a fixed fraction of the
half-length from the center, after translating the weight.
The duration from $x_i$ to $x_f$ in \eqref{eq:fast} is at most
$C_0/\eta$ with $C_0$ fixed independently of $C_*,R_*,K_*$.
Take $B_*$ and $R_*$ so large that \eqref{eq:realweight}
gives an exponentially small error, including a reserve for
$O(L)$ further fast time with bounded amplitudes. This is
possible without a circular choice of bounds. Before the
vertex the reconstruction tends uniformly to zero. In the
next comparison we stop at a fixed small amplitude with a
uniform upper bound of one. We need only the uniform bound of
\lem{lem:real} for the true solution.
In particular, for real $x_i\le t\le x_f$ at the center,
\begin{equation}\label{eq:realodd}
 u(s,X)=\sqrt\eta\left(\ee^{\ii NX}a_+(t,X)
                      +\ee^{-\ii NX}a_-(t,X)\right)+O(\eta^{3/2}).
\end{equation}
This holds also in the regular triangle.

\subsection{Amplification of the small free component}
For $g(X)\le g_0$ let $\tau=(t-x_f)/\eta$ be physical
time measured from the vertex. At the slow time $s_c+\eta^3h$ we have
\begin{equation}\label{eq:relation}
 \tau=\frac{8}{3p}L+\frac{K_*}p+\frac{h-g(X)}\eta .
\end{equation}
We now solve \eqref{eq:fastpoly} with the data $P$ of
\lem{lem:translate} and degree $m=\lceil L^2\rceil$.
We denote the solution by $u_n$ and its reflection, using
the same letters as for the earlier polynomials. The radius
is $a=\eta^{5/4}$.

\begin{lemma}\label{lem:amp}
Suppose $A>0$ is an upper bound for $|d_\eta(X)|+B_X$, with
$B_X$ from \lem{lem:twoscales}. Put
\[
       v(\tau)=A\eta^{8/3}\ee^{p\tau}.
\]
Fix $C_0>0$ and a sufficiently small $v_0>0$. The following
estimates hold for $0\le\tau\le C_0L$ with $v(\tau)\le v_0$.
The polynomials satisfy
\begin{equation}\label{eq:amp}
 \|u_{\ne0}\|_a\le C\sqrt\eta,\qquad
                       \|u-S\|_a\le C v(\tau).
\end{equation}
For $z$ solving $z'=\Lambda z-\beta |z|^2 z$ from
$z(0)=\eta^{8/3}d_\eta(X)$ we have in the first field
\begin{equation}\label{eq:ampdiff}
 |u_0-S_0-z|_a\le C(\eta L+B_X/A)v(\tau) .
\end{equation}
On a fixed smaller fraction of the spatial interval
of radius $a$, the reconstructed solution differs
from the true one by $O(\eta^\infty)$.
\end{lemma}

\begin{proof}
In the polynomial norm, the upper linear rates on the
nonzero frequencies are at most $C\eta^{3/4}L^2$ by
Step~1 of \lem{lem:mismatch}. At zero they are bounded
by $p+C\eta$. The difference $W_0=u_0-S_0$ is initially
$\eta^{8/3}\mathcal D_\eta$ and the other differences
vanish. For the full norm $R=\|u-S\|_a$ and
$H=\|u_{\ne0}\|_a$ the upper derivatives satisfy
\[
 R'\le (p+C\eta+C R^2)R,\qquad
 H'\le (C\eta^{3/4}L^2+C\eta+C R^2)H .
\]
The first bound follows from \eqref{eq:stablesizes} and
the cubic difference formula. The second uses that each
nonzero output has a nonzero input. Since
$\int_0^\tau v(l)^2\dd l\le v(\tau)^2/(2p)$,
assuming $R\le 8v$ gives $R\le4v$ by integration for
$v_0$ sufficiently small. The other inequality then gives
the bound for $H$.

The equation for the first zero difference is
\[
 W_0'=\Lambda W_0-\beta[W_0^2 W_0^*]+O_a(\eta v).
\]
Here $O_a$ denotes the polynomial norm bound, and $W_0^*$
is the second zero difference. In fact the linear perturbation
is $O(\eta)$ on this component. The terms with $S_0$
in the zero cubic have at least one factor $O(\eta^2)$.
Every other product at zero has at least two nonzero inputs.
If a difference is on just one such input and another factor
is at zero, the bound includes $C\sqrt\eta\,v^2$ unless a
better estimate is used on the nonzero difference. To see
the needed estimate, subtract the nonzero equations. The
terms containing a zero difference have at least one nonzero
factor of size $C\sqrt\eta$, so
\[
 \begin{split}
 \frac{\dd^+}{\dd\tau}\|(u-S)_{\ne0}\|_a
 &\le C(\eta^{3/4}L^2+\eta+v^2)\|(u-S)_{\ne0}\|_a\\
 &\quad+C\sqrt\eta(\sqrt\eta+v)v .
 \end{split}
\]
The exponent has bounded integral, and $\int_0^\tau v\le v(\tau)/p$.
Thus $\|(u-S)_{\ne0}\|_a\le C\sqrt\eta\,v$, proving the
stated error in the zero equation. The reflected equation is
the conjugate on coefficients. Since $|z|\le v$, the upper
rate for the difference from $z$ is at most $p+C v^2$.
Its initial norm is at most $\eta^{8/3} B_X$. Integration
now proves \eqref{eq:ampdiff}.

The old polynomials at the vertex are bounded on a radius
of order $\eta$. The projection to degree $m$ therefore costs
$O(\eta^\infty)$ on the new radius. On half of that radius
the omitted powers in the nonlinear terms cost $O(2^{-m})$
by the same argument as in \prop{prop:jets}. The cutoff
in the proof of \eqref{eq:realodd} now has half-length
of order $\eta^{-3/4}$ in $y$. Its weighted residual is
$O(\exp(-c\eta^{-3/4}))$, still smaller than every power
after propagation over $C_0L$ by \eqref{eq:realweight}.
This gives the claimed comparison.
\end{proof}

We will apply this lemma at points with
\begin{equation}\label{eq:usable}
 |d_\eta(X)|\ge c\eta^{D_0},\qquad
                       B_X\le C\eta^{1/10}|d_\eta(X)|
\end{equation}
for fixed $c,C,D_0>0$. Take a fixed small $v_b>0$ with
$2v_b\le v_0$. At such points let $\tau_b$ be defined by
\begin{equation}\label{eq:amplification}
      \eta^{8/3}|d_\eta(X)|\ee^{p\tau_b}=v_b .
\end{equation}
Then $0<\tau_b\le C_0L$ for $C_0$ sufficiently large.
We use \lem{lem:amp} with $A=2|d_\eta(X)|$. For
$0\le\tau\le\tau_b$ the scalar solution satisfies
\[
 |z(\tau)|^{-2}=p^{-1}+
   (\eta^{-16/3}|d_\eta(X)|^{-2}-p^{-1})\ee^{-2p\tau}.
\]
In particular $z_b=u_0(\tau_b,0)$ satisfies
\begin{equation}\label{eq:bstart}
 |z_b|^{-2}=p^{-1}+v_b^{-2}+O(\eta^{1/10}),\qquad
                   |u_0(\tau_b)-z_b|_a\le C\eta^{1/10}
\end{equation}
by \eqref{eq:ampdiff} and \eqref{eq:stablesizes}.
Here and below constants can depend on the fixed $v_b$.

\subsection{Decay of the nonzero harmonics}
The low component now has order one. At the saturation threshold
we need an estimate sharper than an $o(1)$ error in its modulus.
The estimate also provides small spatial derivatives on a
whole interval for the stability argument that follows.

Measure time $l$ from $\tau_b$. At the center write $z(l)$
for the solution of
\begin{equation}\label{eq:uniformode}
 z'=(s-\ii)z-\beta |z|^2 z,\qquad z(0)=z_b,\qquad
 \frac{\dd s}{\dd l}=\eps .
\end{equation}
Here $s$ starts at the actual value at $\tau_b$.
By \eqref{eq:plateau} and the linear equation for $|z|^{-2}$
we obtain, uniformly
for $0\le l\le C_5 L$ with fixed $C_5$, that
\begin{equation}\label{eq:invlogistic}
 |z(l)|^{-2}=P_\eta^{-1}+
         (|z_b|^{-2}-P_\eta^{-1})\ee^{-2P_\eta l}
                 +O_{v_b}(\eta^2).
\end{equation}
The lower bound on $|z_b|$ allows constants depending on
$v_b$. Also $||z(l)|^2-p|\le C_{v_b}(\ee^{-2pl}+\eta)$.

We give the detailed control of the other harmonics on this
logarithmic interval. The parameter $C_5$ can be arbitrarily
large but fixed.

\begin{lemma}\label{lem:highdecay}
At centers satisfying \eqref{eq:usable} there is $d_1>p$
such that for $0\le l\le C_5L$,
\begin{equation}\label{eq:localdecay}
 \big||u(s,X)|^2-|z(l)|^2\big|
 \le C_{v_b,C_5}\left(\sqrt\eta\,\ee^{-d_1 l}+
                    \eta^{3/2}+\eta\ee^{-2pl}\right).
\end{equation}
If also $g(X)\le g_0/2$ and $X\notin\mathcal B_\eta$,
then for $C_5$ sufficiently large and $l=C_5 L$ there is
a uniform $c_4>0$ such that on $|y|\le c_4/\eta$ in the
fast spatial coordinate,
\begin{equation}\label{eq:post}
 \big||u|^2-s\big|\le C\eta^{3/2},\qquad
                 |u_y|\le C\eta^{3/4},\qquad |u_{yy}|\le C\eta^{3/2}.
\end{equation}
\end{lemma}
\begin{proof}
We estimate the evolution linearized at the spatially constant
oscillation, continue the local polynomials and finally compare
them at all centers of a smaller interval.

\textbf{Step 1. The linearization.}
Rotate by the phase of $z(l)$ and take real and imaginary
components in the fast spatial variable. On Fourier indices
$n$ of this real two-component field the constant limiting
matrix at $|z|^2=s=p$, $D\eta^4N^2=1$, is
\begin{equation}\label{eq:stabilitymatrix}
 M_n=
 \begin{pmatrix}
 -pn^2-2p&-n^2\\
 n^2-2p\chi&-pn^2
 \end{pmatrix}.
\end{equation}
The actual linearization without spatial derivatives of
the slow coefficients differs by
$O_{v_b}(\ee^{-2pl}+\eta(1+n^2))$.
The eigenvalues in \eqref{eq:stabilitymatrix} are
\[
 -p(1+n^2)\pm\sqrt{p^2+2p\chi n^2-n^4}.
\]
By \eqref{eq:stabchi} for $|n|\ge1$ the real parts are
$-p(1+n^2)$, and for $n=0$ the eigenvalues are $-2p,0$.
Choose $p<d_1<d_2<2p$. On each nonzero component use an
equivalent norm with upper rate at most $-d_2-c_5 n^2$
for $M_n$, for some small $c_5>0$. For large $|n|$ the
Euclidean norm works by the symmetric part. For the remaining
finite set we can diagonalize over $\C$.
At zero use the diagonalizing norm with upper rate zero.
These estimates apply to Taylor coefficients of the real and
imaginary parts, defined by conjugating coefficients and
reversing the Fourier index. The coordinate changes have
uniformly bounded condition numbers.

\textbf{Step 2. Evolution of the Taylor coefficients.}
Continue the equations \eqref{eq:fastpoly} from $\tau_b$
on the same radius $a=\eta^{5/4}$. The bound in Step~1 of
\lem{lem:mismatch} on the spatial terms is $o(1)n^2$ on
the nonzero modes and $o(\eta)$ on the zero mode.
In the norms of Step~1 put
$D_0=|u_0-z(l)|_a$ and $D_+=\|u_{n\ne0}\|_a$.
At $l=0$ these are $O_{v_b}(\eta^{1/10})$ and $O(\sqrt\eta)$
by \eqref{eq:bstart} and \eqref{eq:amp}. For small $D_0+D_+$,
the upper derivative bounds are
\begin{align*}
 D_0'&\le C_{v_b}(\ee^{-2pl}+\eta)D_0+
                  C(D_0^2+D_+^2+\eta^2),\\
 D_+'&\le(-d_2+C_{v_b}\ee^{-2pl}+C\eta+C(D_0+D_+))D_+ .
\end{align*}
Every nonzero output contains a nonzero input and any
contribution of nonzero inputs to frequency zero contains
at least two. Since $L\eta^{1/10}\to0$, integration gives
$D_0\le C_{v_b,C_5}\eta^{1/10}$,
$D_+\le C_{v_b,C_5}\sqrt\eta\,\ee^{-d_1l}$.
For instance, provisionally bounding $D_0$ by a large multiple
of its initial upper bound, the integrated quadratic coefficient
on $D_0$ tends to zero. The exponential loss in both inequalities
from $\ee^{-2pl}$ is bounded, which gives strict improvement
for that multiple sufficiently large.

At the center $u_0(l,0)$ has the scalar equation
\eqref{eq:uniformode} up to
$O_{v_b,C_5}(\eta^{3/2}+\eta\ee^{-2d_1l})$,
because $\eta^4/a^2=O(\eta^{3/2})$ and the high inputs
occur in pairs. Its modulus is bounded away from zero.
The same error bound applies to the linear equation on the
inverse squared modulus. Integration against the rate $-2s$
therefore gives
\[
 \big||u_0(l,0)|^2-|z(l)|^2\big|
       \le C_{v_b,C_5}(\eta^{3/2}+\eta\ee^{-2pl})
\]
since $s\ge p$ and $d_1>p$. Adding $D_+$ gives the bound
in \eqref{eq:localdecay} for the reconstructed solution.

\textbf{Step 3. Spatial uniformity and comparison.}
The comparison of \lem{lem:amp} on a smaller interval
continues with error $O(\eta^\infty)$ through $C_5 L$.
The two extra moments needed for the residual are propagated
as in \sref{sec:jets}. The polynomial tails are $O(2^{-m})$ and the
weighted cutoff error is $O(\exp(-c\eta^{-3/4}))$.
For $l\ge1$ the first $y$ derivative of the difference
at the center is also $O(\eta^\infty)$. Use the difference
formula over the last unit interval with the weighted
derivative kernel bound $C t^{-1/2}$ for $0<t\le1$.
For $l<1$ the comparison of values suffices.

Suppose now that $g(X)\le g_0/2$ and $X\notin\mathcal B_\eta$.
At every real $X'$ with $|X'-X|\le\eta/2$, the hypotheses
\eqref{eq:usable} hold by \lem{lem:twoscales}. Use the
polynomials at each such center. At a common slow time,
the local values of $l$ differ by a bounded amount, by
\eqref{eq:relation}, \eqref{eq:amplification}, bounded
$\gamma$ and comparability in \eqref{eq:awaym}. Thus when
$l=C_5L$ at $X$, Steps 1 and 2 apply at every $X'$ with
$l$ between $C_5L/2$ and $2C_5L$, using $2C_5$ in those
steps. The contribution of a first derivative in $y$ is at
most $C\eta^2/a$ on the slow factors, plus $C D_+$ from
differentiation of the fast angle. The first moment was
included in $D_+$. Taking $C_5$ large in \eqref{eq:invlogistic}
and \eqref{eq:localdecay} proves the first two bounds
of \eqref{eq:post}.

For the second derivative take $C_5$ large enough that
$D_+\le C\eta^6$. On a fast interval of unit radius
around each center the true field then differs from the
slow polynomial $u_0$ by at most $C\eta^6$. The polynomial
has second $y$ derivative bounded by
$C(\eta^2/a)^2=O(\eta^{3/2})$. The true solution has
uniformly bounded third derivative, by applying the
$L^1$ derivative kernel bound on three successive unit
intervals, differentiating the smooth nonlinearity and the
source for the last two steps. These estimates start with
the uniform bound in \lem{lem:real}. A centered second
difference with step $\eta^2$ therefore bounds the true
second derivative by $C(\eta^{3/2}+\eta^6/\eta^4+\eta^2)$.
All estimates are uniform on a smaller interval, as required.
\end{proof}

\subsection{Persistence of saturation}
We now have an interval of width comparable to $\eta^{-1}$
in fast space on which the solution has almost constant
modulus. To compute a fixed $L^2$ exit we need this estimate
for times of order $\eta^{-1}$, long compared with
\eqref{eq:amplification}. The phase can vary along the interval.

\begin{lemma}\label{lem:persist}
Suppose $g(X)\le g_0/2$ and $X\notin\mathcal B_\eta$.
Fix $v_b$ and $C_5$ as in \lem{lem:highdecay} so that
\eqref{eq:post} holds. There exists $h_2>0$ such that at $X$,
for
$C_5 L\le l\le h_2/\eta$,
\begin{equation}\label{eq:persist}
 \big||u|^2-P_\eta\big|=O(\eta^{3/2}(1+L))=o(\eta).
\end{equation}
\end{lemma}
\begin{proof}
We use the linear decay estimates in amplitude and phase
variables, first on the whole line and then at the center
of the original interval.

\textbf{Step 1. Variables near a nonzero oscillation.}
At the start of \eqref{eq:post} extend $u$ from half the
indicated interval to the line, preserving the bounds there
up to a constant. For instance compose with a smooth map of
the line into the interval equal to the identity on its middle
half and constant near both infinities, with bounded first derivative and
second derivative of order $\eta$. Start \eqref{eq:fast} with this
extension and reset the fast time $v$ to zero.

As long as the modulus is bounded away from zero choose a
continuous phase on the line and write
\[
 u=\sqrt{s}\exp\big(r+\ii(\theta(v)+\psi+\chi r)\big),
 \qquad \theta'=-1-\chi s,\qquad W=(r,\psi)^{\mathsf T}.
\]
Initially $\|r\|_\infty\le C\eta^{3/2}$,
$\|W_y\|_\infty\le C\eta^{3/4}$ and
$\|W_{yy}\|_\infty\le C\eta^{3/2}$. The equation is
\begin{equation}\label{eq:logvars}
 \begin{split}
 W_v&=\mathcal B W_{yy}-\diag(2p,0)W+F,\\
 \mathcal B&=\begin{pmatrix}p+\chi&1\\-(1+\chi^2)&p-\chi\end{pmatrix},
 \qquad |F|\le C(\eta|r|+r^2+|W_y|^2+\eta^2)
 \end{split}
\end{equation}
for $|r|\le1/2$, $0\le v\le1/\eta$.
Indeed the complex logarithm gives a diffusion term
$\Lambda(\partial_y^2\log u+(\partial_y\log u)^2)$ and the
reaction after rotation is $\beta s(1-\ee^{2r})$.
Taking the imaginary part minus $\chi$ times the real part
removes this reaction. The source divided by $u$ is $O(\eta^2)$
and $(\log\sqrt{s})'=O(\eta^4)$.

\textbf{Step 2. Kernel bounds.}
For the matrix convolution kernel $G_v$ of the linear part of
\eqref{eq:logvars} let $(G_v)_{1\cdot}$ denote its first row.
We claim
\begin{equation}\label{eq:kernel}
 \|G_v\|_1\le C,\qquad
 \|\partial_y G_v\|_1\le C v^{-1/2},\qquad
 \|(G_v)_{1\cdot}\|_1\le C/(1+v).
\end{equation}
In addition the multiplier of $(G_v)_{12}$ divided by
$-\xi^2$ has inverse Fourier transform of norm at most $C$
in $L^1$, uniformly for $v>0$.
For $v\le1$, $\mathcal B$ is similar to the real matrix for
multiplication by $p-\ii$. Its heat kernel and derivative
therefore have the first two bounds. The bounded zero-order
perturbation preserves them by Duhamel's formula.
For these times the bound on the first row follows from the
bound on the full kernel.

For $v\ge1$ the symbol of the generator has trace
$-2p(1+\xi^2)$ and determinant
$2p(p-\chi)\xi^2+(1+p^2)\xi^4$. Near zero its two eigenvalues
are $-(p-\chi)\xi^2+O(\xi^4)$ and $-2p+O(\xi^2)$, with
projectors analytic in $\xi^2$. The first row of the slow
projector is $O(\xi^2)$ since the slow eigenspace at zero
is the second axis. With a smooth cutoff near zero, rescale
$\xi=\zeta/\sqrt v$. The slow exponential and its first two
$\zeta$ derivatives are bounded by a polynomial in $|\zeta|$
times $\exp(-c_1\zeta^2)$. In the first row these bounds
have an extra factor $v^{-1}$, and the spatial derivative
has an extra factor $v^{-1/2}$. For a scalar multiplier $m$
the inverse transform has $L^1$ norm at most
$C(\|m\|_1+\|m''\|_1)$ by integrating twice by parts for
$|y|\ge1$. This proves the estimates for the slow part.
The other part near zero decays exponentially in $v$.
On compact frequency annuli the spectral bound is strictly
negative by the trace and determinant. The exponential and
its first two frequency derivatives decay uniformly there,
for example by a common resolvent contour enclosing the
spectrum strictly in the left half-plane. For large
frequencies the matrix divided by $\xi^2$ has distinct limiting
eigenvalues $-p\pm\ii$ and bounded smooth projectors analytic
in $\xi^{-2}$. Direct differentiation gives bounds by
polynomials in $v,|\xi|$ times $\exp(-c_2v\xi^2)$. This proves
\eqref{eq:kernel}.

For the assertion about $(G_v)_{12}$, start with just the
second component. The first satisfies a heat equation with
diffusivity $p+\chi>0$, absorption $2p$ and source the second
derivative of the second component. Thus after division by
$-\xi^2$ the kernel has norm bounded by
$\int_0^v\ee^{-2p(v-t)}\|(G_t)_{22}\|_1\dd t\le C$.

\textbf{Step 3. Continuation.}
Assume provisionally $\|W_y\|_\infty\le A\eta^{3/4}$ and
$\|r\|_\infty\le B\eta^{3/2}(1+L)$. Then for fixed $A,B$
and small $\eta$, $\|F\|_\infty\le C(1+A^2)\eta^{3/2}$.

By \eqref{eq:kernel} and the bound on $W_y(0)$,
$\|\partial_y(G_v*W(0))\|_\infty\le C\eta^{3/4}$.
For the first component we have
$\|(G_v*W(0))_1\|_\infty\le C\eta^{3/2}$ by the bound on
$r(0)$ and the last assertion of Step 2 applied to
$\psi_{yy}(0)$. Hence for $v\le1/\eta$,
\begin{align*}
 \|W_y\|_\infty&\le C\eta^{3/4}
         +C(1+A^2)\eta^{3/2}\sqrt v,\\
 \|r\|_\infty&\le C\eta^{3/2}
         +C(1+A^2)\eta^{3/2}\log(1+v).
\end{align*}
Taking $A$, then $B$, large improves the bounds for all small
$\eta$. There is no dependence on the initial phase range.
The initial phase can be taken bounded for each $\eta$ since
the extension is constant near both ends. The phase continues
by \eqref{eq:logvars} while the modulus has the uniform
positive lower bound just proved.

The difference from the true data is supported outside
$|y|\le c_4/(2\eta)$. Applying \eqref{eq:realweight} to the
two bounded solutions, the error at the center remains
exponentially small for $v\le h_2/\eta$ with $h_2>0$
sufficiently small. Since $s=P_\eta+O(\eta^2)$ this proves
\eqref{eq:persist}.
\end{proof}

\section{First passage in the two norms}\label{sec:switch}

At points satisfying \eqref{eq:usable} we use the scalar equation
in \lem{lem:amp} up to $\tau_b$ and \eqref{eq:uniformode} for
$0\le\tau-\tau_b\le C_5L$. These comparisons give the profile
\eqref{eq:logistic} for the squared modulus. We use its maximum
for the supremum hit and the corrected average
\eqref{eq:mass} for the root mean square.

\subsection{The exit formulas at the scale of the sweep rate}
We start with the solution on the complex section of
\prop{prop:entrance}. At the vertex we subtract the leading
forced response to obtain $Q_\eta$ in \eqref{eq:q}. To obtain
$d_\eta$ we subtract the zero harmonic $S_0(0)$ of
Definition~\ref{def:mismatch}. For real $X$ with $g(X)\le g_0$,
\lem{lem:mismatch}, \eqref{eq:dmoving} and \eqref{eq:qmax} give
\[
 d_\eta=Q_\eta+O(\eta^{1/3}),\qquad
 q_\eta=\ee^{K_*}|d_\eta|,\qquad
 q_*=\max_{g(X)\le g_0}\ee^{-pg(X)/\eta}q_\eta(X).
\]
The bound on $d_\eta-Q_\eta$ is absolute. We replace $d_\eta$
by $Q_\eta$ in $q_\eta$ only for $p\notin\mathcal P$, where
$|Q_\eta|\ge c_1$ by \eqref{eq:nonzeroq}. Set
\begin{equation}\label{eq:tableq}
 m_\eta=-\frac{\log q_*}p .
\end{equation}
By \lem{lem:twoscales}, $-C\le m_\eta\le C L$.
For $p\notin\mathcal P$ we have $m_\eta=O(1)$ by
\prop{prop:radiation} and \lem{lem:mismatch}. For real $h$ put
\begin{equation}\label{eq:logistic}
 \begin{aligned}
 W_\eta(h,X)&=
 \left(P_\eta^{-1}+
        q_\eta(X)^{-2}\ee^{-2p(h-g(X))/\eta}\right)^{-1}
                      &&(g(X)\le g_0),\\
 W_\eta(h,X)&=0 &&(g(X)>g_0).
 \end{aligned}
\end{equation}
Use the continuous value zero when $q_\eta(X)=0$.
For $s=s_c+\eta^3 h$ put $t=(s-s_0)/\eta^3$ and set
\begin{equation}\label{eq:mass}
 I_\eta(h)=
 \left\langle W_\eta(h,\cdot)+
     \eta(1-W_\eta(h,\cdot)/P_\eta)
                 (|a_+(t,\cdot)|^2+|a_-(t,\cdot)|^2)\right\rangle .
\end{equation}
The second term accounts for the energy of the waves where the
transition is still incomplete. This $O(\eta)$ correction to the
mean square can affect the first hit at order $\eps$ in slow time.

\begin{theorem}\label{thm:resolved}
Under the hypotheses of \thm{thm:switch}, take
$\chi_0,h_1,\rho_0$ sufficiently small as in \eqref{eq:stabchi}
and the estimates below. The first hits satisfy
\begin{align}
 \smax&=s_c+\eps\left[m_\eta-
       \frac{\log(\rho^{-2}-P_\eta^{-1})}{2p}\right]
                        +o_\rho(\eps),\qquad 0<\rho\le\sqrt p,
                    \label{eq:supanswer}\\
 \srms&=s_c+\eta^3 H_\eta+O_\rho(\eps),
       \qquad I_\eta(H_\eta)=\rho^2,\qquad 0<\rho\le\rho_0 .
                    \label{eq:massanswer}
\end{align}
The root $H_\eta$ is unique on $[0,h_1]$ for all sufficiently
small $\eta$ at fixed $\rho$. For $p\notin\mathcal P$ the error
in \eqref{eq:massanswer} is $o_\rho(\eps)$ and one can use
$\ee^{K_*}|Q_\eta|$ in place of $q_\eta$ in both formulas.
Equation \eqref{eq:ordinary} then holds as well.
The parameters $C_*,R_*,K_*$ can be chosen independently of
the level for every fixed $p$.

For each fixed $\rho>\sqrt p$ and $C>0$ no supremum hit
occurs up to $s_c+\eps(L/(2p)+C)$. If $p\notin\mathcal P$
this exclusion extends to $s_c+h_1\eta^3$.
\end{theorem}

\subsection{Comparison with the scalar growth law}
For the remainder of the section fix $v_b$ as in
\eqref{eq:amplification}, with $v_b<\sqrt p/10$, and
$h_1<\min(g_0/4,h_2/2)$ sufficiently small. Write
\[
 h=(s-s_c)/\eta^3,\qquad W=W_\eta(h,X),\qquad
                        D_W=W(1-W/P_\eta).
\]
We compare $|u|^2$ with $W$ for $t\ge t_*-h_0$ and $h\le h_1$.
Prior to $t_*-h_0$ the uniform smallness follows from
\prop{prop:entrance}.

\begin{lemma}\label{lem:compare}
\begin{enumerate}
\item[(a)] Up to the vertex, and on the regular triangles,
\eqref{eq:realodd} holds. In this range $W=O(\eta^{16/3})$
when it is nonzero.
\item[(b)] At points with \eqref{eq:usable}, for
$0\le\tau\le\tau_b$ we have for every fixed $\delta_1>0$,
\begin{equation}\label{eq:banderror}
 \big||u|^2-W\big|\le\delta_1 D_W+C_{\delta_1}\eta .
\end{equation}
\item[(c)] At the same points for $0\le l=\tau-\tau_b\le C_5 L$,
\begin{equation}\label{eq:hiterror}
           \big||u|^2-W\big|=o(D_W+\eta)
\end{equation}
for any fixed $C_5$. This bound continues up to $h=h_1$
outside $\mathcal B_\eta$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{(a)} This follows from \eqref{eq:relation} and
the upper bound on $q_\eta$. In the regular case $g>g_0$
the chosen time range precedes the vertex for all small
$\eta$.

\textbf{(b)} By \eqref{eq:relation},
\[
 r=\eta^{8/3}|d_\eta(X)|\ee^{p\tau}
     =q_\eta(X)\ee^{p(h-g(X))/\eta},\qquad
 W^{-1}=P_\eta^{-1}+r^{-2}.
\]
Here $D_W\asymp W\asymp r^2$. For $z$ in \lem{lem:amp},
the formula for $|z(\tau)|^{-2}$ following \eqref{eq:amplification}
gives $|z|^2=W(1+O(\eta))$. By \eqref{eq:ampdiff} and
\eqref{eq:stablesizes}, the first zero component differs from $z$ by
$o(r)+O(\eta^2)$. The other components have total modulus
$O(\sqrt\eta)$. For their cross product with the low
amplitude use $C\sqrt\eta\,r\le c\delta_1r^2+C_{\delta_1}\eta$
with $c>0$ sufficiently small. This gives \eqref{eq:banderror}.

\textbf{(c)} We now use the scalar solution of
\eqref{eq:uniformode}. By \eqref{eq:bstart} and
\eqref{eq:invlogistic},
\[
 |z(l)|^{-2}=P_\eta^{-1}+
             (W^{-1}-P_\eta^{-1})(1+o(1))+O(\eta^2).
\]
Indeed $W^{-1}-P_\eta^{-1}=v_b^{-2}\ee^{-2pl}$ and
$\ee^{-2(P_\eta-p)l}=1+O(\eta L)$. A small relative
error in $W^{-1}-P_\eta^{-1}$ gives at most twice that
error times $D_W$ after inversion. Also
$D_W\asymp\ee^{-2pl}$. The right hand side of
\eqref{eq:localdecay} is $o(\eta+\ee^{-2pl})$ uniformly.
For the first term this uses $d_1>p$, by splitting at
$l=L/(2p)$. This proves \eqref{eq:hiterror} on the
logarithmic interval. For longer times $g(X)\le g_0/2$
by \eqref{eq:relation} and $h\le h_1$. Outside
$\mathcal B_\eta$, \lem{lem:persist} gives the result since
$W=P_\eta+o(\eta)$ if $C_5$ is chosen sufficiently large.
\end{proof}

\subsection{Taking the spatial maximum}
For $|d_\eta(X)|\le\eta^{5/8}A_X$, we use \eqref{eq:nearm}
and \lem{lem:amp} to show that $|u(s,X)|$ stays small
for $\tau\ge0$ in the window \eqref{eq:supwindow}.

\begin{proof}[Proof of \eqref{eq:supanswer}]
The maximum of $W$ is
\[
      (P_\eta^{-1}+\ee^{-2p(h/\eta-m_\eta)})^{-1}.
\]
It is strictly increasing and equals $\rho^2$ at
$h_\rho=\eta[m_\eta-\log(\rho^{-2}-P_\eta^{-1})/(2p)]$.
For $g(X)\le g_0$ we have $s=s_c+\eta^3h=s_f(X)+\eps\tau$,
where \eqref{eq:relation} gives
$\tau=8L/(3p)+K_*/p+(h-g(X))/\eta$.
Consider all times through
\begin{equation}\label{eq:supwindow}
          h\le\eta(m_\eta+L/(2p)+C_1)
\end{equation}
for an arbitrary fixed $C_1$. Since $-C\le m_\eta\le CL$
by \lem{lem:twoscales}, all points after their vertex
have $g(X)\le C_0\eta L$ and $\tau\le C_0 L$ for a fixed
large $C_0$.
At such a point,
\[
     \eta^{8/3}\ee^{p\tau} A_X=q_* \ee^{ph/\eta}
                      \le \ee^{pC_1}\eta^{-1/2}.
\]

If $|d_\eta(X)|\le\eta^{5/8}A_X$, we may use
\lem{lem:amp} with $A=2\eta^{5/8}A_X$ by
\eqref{eq:nearm}. Then $v=O(\eta^{1/8})$ up to the end
of \eqref{eq:supwindow}. Thus both $W$ and the true
modulus tend uniformly to zero on this set.
If $|d_\eta(X)|>\eta^{5/8}A_X$, \eqref{eq:usable} holds
since $\eta^{1/8}L=o(\eta^{1/10})$ and
$A_X\ge c\eta^{d/2}$. Hence \lem{lem:compare}(b),(c) cover all such
points after the vertex by taking $C_5$ large enough.
In particular the supremum is at most $\sqrt p+o(1)$
through \eqref{eq:supwindow}.

For fixed $0<r<1$ a change of $h$ by $\pm r\eta$ changes
$W$ in the indicated direction by at least $c r D_W$ since
$\eta\partial_h W=2pD_W$ and $D_W$ stays comparable during
such a change. At a maximizer at $h_\rho$,
$D_W=\rho^2(1-\rho^2/P_\eta)\ge c_\rho\eta$.
For $0<\rho<\sqrt p$, the uniform $o(1)$ errors on (b)
and (c) suffice to exclude a hit up to $h_\rho-r\eta$
and give a value above the level at $h_\rho+r\eta$.
In fact the change of the maximum is then bounded away
from zero, and any maximizer there has $|d_\eta(X)|=A_X$.

For $\rho=\sqrt p$, take $C_1$ large enough that
$h_\rho+2r\eta$ satisfies \eqref{eq:supwindow}.
Points in (b) have $W\le v_b^2$ and hence remain below the
level. On (c) the true squared modulus is between
$W(h-r\eta,X)-o(\eta)$ and $W(h+r\eta,X)+o(\eta)$.
Consequently a hit is excluded up to $h_\rho-2r\eta$,
and at $h_\rho+2r\eta$ the supremum exceeds $\rho$
using a maximizer of $W$. Such a point is in (c) by
the bound on $W$ in (a) and (b).
Continuity and then $r\downarrow0$ prove \eqref{eq:supanswer}.
\end{proof}

\subsection{The spatial integral and the first time}
For the $L^2$ observation we apply \lem{lem:compare} outside
$\mathcal B_\eta$. The omitted intervals contribute at most
$C|\mathcal B_\eta|=O(\eta)$ to the error in \eqref{eq:intcmp}.
Near $H_\eta$ we have $I_\eta'(h)\ge c>0$ by
\eqref{eq:massprime}--\eqref{eq:dwb}, so a shift of $O(\eta)$
in $h$ suffices to absorb this contribution. For $p\notin\mathcal P$
we may take $\mathcal B_\eta=\varnothing$ as explained after
\eqref{eq:qmax}. Even then, a slow-time step $\eps$ near the
root increases $h$ by $\eta$ and $I_\eta$ by at least $c\eta$.

\begin{proof}[Proof of \eqref{eq:massanswer}]
We compare the integrals, then bound the derivative needed
to invert the comparison.

\textbf{Step 1. Integration in space.}
For $0\le h\le h_1$ and fixed $\delta_1>0$ we claim
\begin{equation}\label{eq:intcmp}
 \left|\|u\|_2^2-I_\eta(h)\right|
       \le \delta_1\langle D_W\rangle+o_{\delta_1}(\eta)
                                   +C|\mathcal B_\eta| .
\end{equation}
Use (a)--(c) for the regions in \lem{lem:compare} at time $h$.
Outside $\mathcal B_\eta$, (b) has length $o(1)$ uniformly
by \eqref{eq:relation}, \eqref{eq:awaym} and
\eqref{eq:sublevel}, since $|g-h|\le C\eta L$ there.
The last error in \eqref{eq:banderror} integrates to
$o_{\delta_1}(\eta)$. On (c) the main error is already as
required by \eqref{eq:hiterror}. The integral of the second
term of \eqref{eq:mass} over (b) and (c) outside
$\mathcal B_\eta$ is $o(\eta)$. Indeed outside
$|g-h|\le C\eta L$ in these regions $1-W/P_\eta=o(1)$,
taking $C$ large. For the part after the vertex in
$\mathcal B_\eta$ we use \lem{lem:real}.

On (a), \eqref{eq:realodd} gives the two individual energies
in \eqref{eq:mass} up to $o(\eta)$, together with the cross
term
$2\eta\re(\ee^{2\ii NX}a_+\overline{a_-})$.
The set (a) is, up to endpoints,
$\{g>h+\eta(8L/(3p)+K_*/p)\}$ by \eqref{eq:relation}.
It has a bounded number of components. Indeed on each
of the finite intervals in the proof of \lem{lem:lattice}
a derivative of order $\le d_0$ has a fixed nonzero sign,
so a level there has at most $d_0$ preimages.
The spatial first derivatives of the pair are uniformly
bounded at the bounded real times in question.
Integration by parts on these intervals gives a total
cross term $O(\eta/N)$. This proves \eqref{eq:intcmp}.

Uniformly for $0\le h\le h_1$,
\begin{equation}\label{eq:cdf}
 I_\eta(h)=p\,|\{g\le h\}|/(2\pi)+o(1).
\end{equation}
Use \eqref{eq:sublevel} with $|g-h|\le C\eta L$ and
\eqref{eq:logistic} off that set, omitting
$\mathcal B_\eta$. More quantitatively, for $C_2$ large
we have
\begin{equation}\label{eq:distcmp}
 p F_\eta(h-C_2\eta L)-C\eta
       \le I_\eta(h)\le p F_\eta(h+C_2\eta L)+C\eta .
\end{equation}
In fact \eqref{eq:awaym} gives $W=P_\eta+O(\eta)$ below
the lower cutoff in $g$ and $W=O(\eta)$ above the upper
one, off $\mathcal B_\eta$.

\textbf{Step 2. A lower bound on the slope.}
Uniformly on $[0,h_1]$ we have
\begin{equation}\label{eq:massprime}
 I_\eta'(h)=\frac{2p}{\eta}
 \left\langle(1-\eta|a|^2/P_\eta)D_W\right\rangle+O(\eta)
\end{equation}
by differentiation under the integral, with
$|a|^2=|a_+|^2+|a_-|^2$. On every $[h',h_1]$ with
$0<h'<h_1$ we have
\begin{equation}\label{eq:dwb}
                    \langle D_W\rangle\ge c\eta
\end{equation}
for small enough $\eta$. To see this, take an arc along
the real circle from a minimum up to first contact with
$2h_1$. Such a contact exists for $h_1$ small by
\eqref{eq:sublevel}. Consider
$R(X)=q_\eta(X)\exp(p(h-g(X))/\eta)$ on this arc off
$\mathcal B_\eta$. The value at the first available point
tends to infinity and that at the last tends to zero, by
\eqref{eq:awaym} and the bounded derivative of $g$.
We may use the endpoints of the omitted intervals as
available points.

Across any connected omitted interval of length $O(\eta)$
with both endpoints on the arc, the endpoint values of
$R$ are comparable. The exponential factor changes by a
bounded factor. Both endpoints are covered by a common
factorization \eqref{eq:factord} and have distances at
least $2\eta$ to the zeros in it. The ratio of distances
to each such zero is therefore bounded above and away from
zero. Thus there is an available point where $R$ lies
between two fixed positive constants. On a neighborhood
of length $\eta/2$ the same remains true with larger
constants by \lem{lem:twoscales}. There $D_W$ is bounded
below, proving \eqref{eq:dwb}.

\textbf{Step 3. First contact.}
By \eqref{eq:sublevel}, $I_\eta(0)\to0$. The bound on
the spatial derivative near a minimum gives a uniform
positive lower bound for $I_\eta(h_1/2)$. For fixed
$0<\rho\le\rho_0$, with $\rho_0$ sufficiently small,
we may choose $h'>0$ such that both $I_\eta$ and the
squared norm stay below $\rho^2$ on $[0,2h']$ by
\eqref{eq:cdf}, \eqref{eq:intcmp} and \eqref{eq:sublevel}.
Equations \eqref{eq:massprime} and \eqref{eq:dwb} now give
a unique root $H_\eta\in(2h',h_1/2)$. For $h\le0$ the
supremum of the $L^2$ norm tends to zero. Indeed prior
to $t_*-h_0$ use \prop{prop:entrance}. Later, outside
$\{g\le C\eta L\}$ all points are in (a) for $C$ large,
and inside use \lem{lem:real} and \eqref{eq:sublevel}.

For a change of $h$ by at most $\eta$, $D_W$ changes by
at most a fixed factor wherever nonzero. Thus on
$[2h',h_1/2]$ the first two errors of \eqref{eq:intcmp}
are dominated by the respective increases and decreases
of $I_\eta$ under shifts $\pm r\eta$ for any fixed
$0<r<1$, taking $\delta_1$ sufficiently small compared
with $r$ and then $\eta$ small. The remaining error
$C|\mathcal B_\eta|$ is dominated by an additional shift
of $C_3\eta$ in either direction by \eqref{eq:dwb} and
\eqref{eq:massprime}, with $C_3$ fixed and $C_3=0$ if
$\mathcal B_\eta$ is empty. These comparisons also hold
on a fixed enlargement of $[2h',h_1/2]$ within $(h',h_1)$.
They exclude a hit before $H_\eta-(C_3+2r)\eta$ and
give a value above the level at $H_\eta+(C_3+2r)\eta$.
Continuity proves \eqref{eq:massanswer}. We may let $r$
decrease to zero when $\mathcal B_\eta$ is empty.

For $p\notin\mathcal P$, \prop{prop:radiation} gives this
last case. Also $|Q_\eta|/|d_\eta|=1+O(\eta^{1/3})$
uniformly. Replacing $q_\eta$ by $\ee^{K_*}|Q_\eta|$
changes $m_\eta$ by $o(1)$ and $W$ by $o(D_W)$ uniformly.
The derivative in \eqref{eq:massprime} changes by
$o(\langle D_W\rangle/\eta)$, so the same comparisons apply.
\end{proof}

\begin{proof}[Completion of the proof of \thm{thm:resolved}]
We fix the constants in \prop{prop:jets} as in the derivation
of \eqref{eq:realodd}, independently of $\rho$.
Off $\mathcal P$ we have $m_\eta=O(1)$ in \eqref{eq:tableq}, so
\eqref{eq:supanswer} gives \eqref{eq:ordinary}, using
$p^{-1}-P_\eta^{-1}\sim B\eta/p^2$ at the endpoint.
For all $p$ we have $m_\eta\ge-C$. Hence \eqref{eq:supwindow}
includes the times up to $s_c+\eps(L/(2p)+C)$ on increasing
$C_1$. The supremum bound there excludes every fixed
$\rho>\sqrt p$ for small $\eta$. Off $\mathcal P$,
\lem{lem:compare} covers every point up to $h=h_1$ and gives
the upper bound $\sqrt p+o(1)$ there.
\end{proof}

\begin{proof}[Proof of \thm{thm:switch}]
The boundedness of $t_*$ follows from \lem{lem:lattice}.
We take $h_1$ strictly inside the range just proved for
\thm{thm:resolved}, reducing $\rho_0$ so that
$pF_\eta(h_1/2)>\rho_0^2$ by a fixed margin. This is possible
by the uniform derivative bound near a minimum of $g$.

\textbf{(1)} By \lem{lem:twoscales}, $-C\le m_\eta\le CL$.
Thus \eqref{eq:supanswer}, with \eqref{eq:sa} and
\eqref{eq:switchpars}, gives the first estimate in
\eqref{eq:firstmax}, also at $\rho=\sqrt p$. Through
$h=O(\eta L)$ the region after its vertex is contained in
$\{g\le C\eta L\}$ by \eqref{eq:relation}. Its measure tends
to zero by \lem{lem:lattice}. On this region use the uniform
bound of \lem{lem:real}, elsewhere \eqref{eq:realodd}, and
on the preceding interval \prop{prop:entrance}. This gives
the second estimate in \eqref{eq:firstmax}.

\textbf{(2)} By \eqref{eq:intcmp} and \eqref{eq:cdf},
$\|u(s_c+\eta^3h)\|_2^2=pF_\eta(h)+o(1)$ uniformly on
$[0,h_1]$, on letting $\delta_1\downarrow0$. Since
$|s_c-s_a|/\eta^3=O(\eta L)$, \eqref{eq:sublevel}
allows the change of origin from $s_c$ to $s_a$. At negative shifted arguments use
the estimate through $h=O(\eta L)$ just proved. This proves
\eqref{eq:distribution}.
The distribution of $g$ has no atoms at these levels by
\eqref{eq:sublevel}, and the normalized length gained
between two levels is bounded below by a positive constant
times their difference. For the latter assertion take
a path from a minimum to a point above the upper level
and use the spatial Lipschitz bound between the last
lower and first upper contacts. Thus by \eqref{eq:distcmp}
we have $H_\eta=h_\eta(\rho^2/p)+O_\rho(\eta L)$.
The bounds on the quantile follow from \eqref{eq:sublevel}
and the length lower bound at $h_1/2$. Substitution into
\eqref{eq:massanswer}, using \eqref{eq:switchpars}, proves
\eqref{eq:qexit}.
\end{proof}

The precision in \thm{thm:resolved} refers to exact solutions
of the comparison problems. At a cancellation
\eqref{eq:stableaux} avoids an absolute error in the initial
amplitude of size $O(\eta^3)$, possibly large relative to
the growing component. For $p\notin\mathcal P$, numerical
use of \eqref{eq:q} still requires absolute accuracy
$o(\eta^{2/3})$ in $E_0$ after the constant term is known.
The quantile in \thm{thm:switch} requires no such subtraction.

\appendix
\section{The entrance estimate on the circle}\label{sec:cut}

We prove \lem{lem:cut} in the notation of
\sref{sec:entrance}. The contour and moving-frequency bounds
are from \cite[Section~3]{modes}. The paths chosen for
different Fourier coefficients have to give estimates in
a common domain because the cubic is local in space.

\subsection{A family of contours}
We construct paths for the two fields separately.
In this appendix $z=x+\ii y$ is complex slow time. Put
$b_0=s_0+\eta^3 B_0$, $x_c=s_0-\eta^3 L_0$ and take the domain
\[
 -T\le x\le x_c,\qquad
 |y|\le\min\{\ell_0(x+T),q(b_0-x)\},
 \qquad \ell_0=q(b_0+1)/(T-1).
\]
The two lines meet at $x=-1$. By \eqref{eq:entryT}, $\ell_0<p/2$ and
$\ell_0(1+q(b_0+1))<1/2$ for small $\eta$.
We use the weights
\begin{align*}
 r&=x-p+p|y|,\qquad \nu=(p(x-p)+|y|)/c,\qquad
 J_\nu=(1-\nu/2)/(\sqrt D\,\delta),\\
 F&=\eta^8\exp\left(\frac{r_+^2}{2c\eps}-\sigma J_\nu\right),\quad
 P_j=\delta\ee^{-\sigma |j|}(1+|j|)^{-3},\qquad
 D_j=\ee^{-a_0||j|-J_\nu|},
\end{align*}
with $0<a_0<\sigma/2$. Here $\nu\le1$ since its upper
bound for $x\ge-1$ is $[p(b_0-p)+(q-p)(b_0+1)]/c$, and
the upper bound decreases further left. We have
$r\le b_0-p-(1-pq)(b_0-x)$. Since $F(b_0)\asymp\sqrt\eta$
by \eqref{eq:clock}, for $d=b_0-x$ and fixed small $d_0>0$
\begin{equation}\label{eq:costcut}
 F/\sqrt\eta\le C
 \begin{cases}
 \exp(-c_1 d/\eta^3)&d\le d_0\eta,\\
 \exp(-c_1/\delta)&d>d_0\eta .
 \end{cases}
\end{equation}
For $r\ge0$, $d=O(\eta)$ and the loss in $r_+^2/(2c)$
is at least $c_2\eta d$, whereas the change in $\eps J_\nu$
is $O(\delta d)$. For $r<0$ use $\nu\le1$.

With $U=x-\re \zeta_j$, $V=\omega_j-y$ take $\alpha$ equal
to $V/U$ clipped to $[-q,q]$ if $U>0$ and to
$q\,\sgn V$ otherwise (either endpoint at $V=0$ in the
latter case). Starting at $z$ go back on
$w=z-l(1-\ii\alpha)$ to the first intersection with the
left boundary $|\im w|=\ell_0(\re w+T)$, then to $-T$ along
the boundary. Reflect the construction for the second field.
For $K_j(z,w)=\exp(((z-\zeta_j)^2-(w-\zeta_j)^2)/(2\eps))$ we need
\begin{align}
 P_j\int |K_j(z,w)|\,|\dd w|
       &\le C\delta(P_j+F(z)D_j(z)),\label{eq:kplain}\\
 \int |K_j(z,w)|\frac{F(w)}{F(z)}
       \exp\left(\frac{a_0|\nu(w)-\nu(z)|}{2\sqrt D\,\delta}\right)
                       |\dd w|&\le C\eta.\label{eq:kweight}
\end{align}
When $\delta |j|$ is small enough, the integral alone
in \eqref{eq:kplain} is $O(\eps)$.

\begin{proof}[Proof of \eqref{eq:kplain} and \eqref{eq:kweight}]
We first estimate the Gaussian gain for a single mode and
then compare the gain with the variation of the common weight.

\textbf{Step 1. The single mode.}
Use $U,V$ also at the running point. On a straight portion
$V=\alpha U+\gamma$, with $\gamma=0$ or
$|\alpha|=q$ and $\alpha\gamma\ge0$. The real forward
rate times $\eps$ is
$R_j=U-\alpha V=(1-\alpha^2)U-\alpha\gamma$.
On the left boundary the forward rate times $\eps$ is
at most $-1/2$ by the choice of $\ell_0$ since
$|V|\le 1+|y|+\re \zeta_j/p$.
Gaussian integration on the straight part thus costs
$C\delta\exp(G/\eps)$ including the boundary tail, where
$G=(R_j(z)_+)^2/(2(1-\alpha^2))$.
At $\delta |j|=0$ the rate at the endpoint is uniformly
negative. For $x\ge0$, $1-y>qx$ and
$x-q(1-y)\le b_0-q<0$. For $x\le0$ use $x-q|1-y|$
and the strict bound near zero. The same margins hold for
small $\delta |j|$, giving the improved length.

If $G>0$ we have $U>0$, $|V|<U/q$ and
$0<U-pV\le r$, so $U,|V|,|y|,|\omega_j|=O(\eta)$.
With no clipping,
$2cG=(U-pV)^2-(V-pU)^2$.
With clipping,
$2G\le(1-q^2)(U-pV)^2/(1-pq)^2$ and
$c(1-q^2)<(1-pq)^2$. In either case,
\[
 G\le r^2/(2c)-c_3(\omega_j-\nu)^2 .
\]
Indeed $r=U-pV+p(|y|-y)$ and
$V-pU=c(\omega_j-\nu)+|y|-y$. The difference of the
squares of $r$ and $U-pV$ controls $(|y|-y)^2$,
and $|V-pU|\le C(U-pV)$ in the clipped case.
Since
$|j|=J_\nu-(\omega_j-\nu)/(2\sqrt D\,\delta)+O(1)$
and $\delta/(1+|j|)^3\asymp\eta^8$, the Gaussian loss
absorbs the two linear exponent costs. This proves
\eqref{eq:kplain}.

\textbf{Step 2. The common weight.}
Along a straight portion in the forward direction,
\begin{equation}\label{eq:dphi}
 (r_+^2/(2c))'-R_j\ge
 c_4\left((\nu')^2+\mathbf1_{\{r<0\}}\right)|U|,
 \qquad \nu'=(p-\alpha\sgn y)/c .
\end{equation}
Use the upper sign on a horizontal segment at zero.
For $U\le0$ use $R_j\le-(1-q^2)|U|$ and $r'>0$.
For $U>0$, $U-pV<0$ gives $\alpha=q$,
$R_j\le-(q/p-1)U$. These cases cover $r<0$.
Otherwise $U>0$ and $U-pV\ge0$. When $y\ge0$ the left
side times $c$ equals
$(p-\alpha)^2U+(\alpha-p)\gamma\ge(p-\alpha)^2U$.
When $y<0$ the lower bound from $r\ge U-pV$ after the
same multiplication is
\[
 (p^2+\alpha^2-2p^2\alpha^2)U+
                  (c\alpha-p(1+p\alpha))\gamma .
\]
The first coefficient has positive lower bound. If
$\gamma<0$ the other term is positive. If $\gamma>0$,
$\alpha=q$ and $\gamma\le(1-pq)U/p$. At the upper
endpoint the expression equals $c(q/p-1)U$.
This proves \eqref{eq:dphi}.

On an interval of length $l$ we have $\int|U|\dd x\ge l^2/4$.
Split at the changes of signs of $y,r$, so $\nu'$ is constant
on each of a bounded number of pieces. By \eqref{eq:dphi}
the kernel times $F(w)/F(z)$ is bounded by
\[
 C\exp\left(-\frac{c_5}{\eps}
       (|\nu(w)-\nu(z)|^2+l_-^2)\right)
\]
where $l_-$ is the real length with $r<0$ between $w$ and $z$.
Here the linear variation of $\eps\sigma J_\nu$ is absorbed
by completing the square since $\delta^2=\eps$. The boundary
portion also satisfies the estimate by its strictly negative
rate and bounded length. The same square absorbs the extra
exponential in \eqref{eq:kweight}. The part with $r\ge0$
has length $O(\eta)$, and the rest costs $O(\delta)$.
\end{proof}

\subsection{A common bound for the nonlinear integral}
We finish the proof of \lem{lem:cut} by estimating the integral
of a triple product. We use weights
$w_j=(1+\delta|j|)\exp(a_1\dist(j,N\Z))$ with
$0<a_1<a_0$ small. These are submultiplicative. For the
unscaled physical Fourier coefficients use the infimum
of $A+\sum_j w_j R_j$ over nonnegative bounds
\begin{equation}\label{eq:maj}
 |\widehat u_j(z)|,\ |\widehat v_j(z)|
       \le A(P_j+F(z)D_j(z))+F(z)R_j.
\end{equation}
For fixed $\eta$ this is equivalent to the weighted sum of
the individual supremum norms, since $F$ has positive minimum
and $\sum_j w_j\sup_z D_j(z)$ is finite. Use continuous
coefficients holomorphic in the interior, so each component
of the integral from $-T$ is path independent. For integrals
in slow time the factor outside is $1/\eps$.
By \eqref{eq:kplain} the linear solution has bounded norm.
Indeed the source is $\delta\widehat f_j$ and
$|\widehat f_j|\le CP_j$ for $\delta|j|$ bounded below.
For small $\delta|j|$ use the improved $O(\eps)$ length.

For three inputs of unit norm, the product of three $P$
parts is bounded coefficientwise by $C\delta^2P$ by summing
first over the two smaller indices. Its integral therefore
costs $O(\delta)$ by \eqref{eq:kplain}. With two $P$ parts
and one $F$ part the convolution with $D$ costs at most
$C\delta^2D$ since $a_0<\sigma$, and the convolution with
$R$ costs $C\delta^2$ in the weighted sum. By
\eqref{eq:kweight} the integrated norm is $O(\delta^2\eta/\eps)$,
since $D_j(w)/D_j(z)$ is bounded by the extra exponential
in that estimate.

For two or three $F$ parts use
\begin{equation}\label{eq:cutsum}
 \sum_j w_j\sup_z (F(z)/\sqrt\eta)^{1/4}D_j(z)
          \le C\exp(-c_6 L_0).
\end{equation}
Indeed $|J_\nu-N|\le C(1+d/\delta)$ by \eqref{eq:clock}.
For $d\le d_0\eta$ the first bound in \eqref{eq:costcut}
absorbs $\exp(Cd/\delta)$, leaving a summable exponential
about $|j|=N$ and decay since $d\ge\eta^3(B_0+L_0)$.
Further left all centers are in $[0,C/\delta]$ and
$\dist(j,N\Z)\le N/2$, giving the bound
$C\delta^{-1}\exp((C'a_1-c_7)/\delta)$. Choose $a_1$ small.
The same estimate as \eqref{eq:cutsum} holds with $R$ of
weighted norm at most one. Reserve one $F$ for
\eqref{eq:kweight}. In a product of $j'=2,3$ such factors
there remain $j'-1\ge j'/4$ powers, enough for
\eqref{eq:cutsum} on each $D$ and $R$. Thus the integrated
norm is bounded by
\[
 C\frac\eta\eps(\delta\sqrt\eta+\eta)\exp(-c_6 L_0)=O(\eta)
\]
for $A_0$ large. Contraction on a fixed ball about the
linear solution gives existence, reflection by uniqueness,
and a nonlinear correction of norm $O(\eta)$.
The preceding real bound follows from \eqref{eq:maj},
$\sum_j D_j\le C$ and \eqref{eq:costcut}.

At $z=s_0+\eta^3t$, $\re t=-L_0$ we have
$J_\nu=N+O(1)$ and $F/\sqrt\eta\asymp W(t)$ by Taylor
expansion of its exponent. The linear change from $s_0$
is $M(\re t+p|\im t|)+O(\eta L_0)$ and the quadratic error
is $O(\eta^2L_0^2)$. Also
$w_{nN+m}\asymp(1+|n|)\exp(a_1|m|)$, so the bounds for
the nonlinear correction suffice on a narrower strip.
For $||j|-N|\le C_8 L_0$ the linear solution equals
\[
 \frac{\widehat f_j}{\delta}\ee^{(z-\zeta_j)^2/(2\eps)}
          \int_{-T}^{z}\ee^{-(w-\zeta_j)^2/(2\eps)}\dd w .
\]
The two rays from $\zeta_j$ to the endpoints make angles with the
negative and positive real directions of size $O(\eta)$ and
$\arctan(p+O(\eta L_0))$, respectively. Extending them and
rotating the Gaussian integral gives
$\sqrt{2\pi}\delta(1+O(\ee^{-c_9/\delta}))$ for the integral.
This is the contribution $\sqrt\eta\,\mathcal D_\pm$
in \lem{lem:cut}. By \eqref{eq:lattice} and \eqref{eq:firstL},
the coefficients of $\mathcal D_\pm$ are bounded by
$C W(t)\exp(-c_{10}m^2)$. Beyond $C_8 L_0$ the $D$ terms
and this Gaussian tail cost at most $C\eta^{3/2}W(t)$
on a smaller strip for sufficiently large $C_8$. The $P$
terms there are exponentially small in $N$ except on the
zero band, where they give the separate bound in
\lem{lem:cut}. This proves the lemma.

\section{A rational enclosure on the diffusion arc}\label{sec:arc}
We prove \lem{lem:arc} for the normalized inverse equations.
Throughout the appendix $0\le p\le1$, $w=(p-\ii)/(p+\ii)$,
$h=1$ and $k=0$. Only the final enclosure involves a finite
subdivision. First we bound the infinite odd system and the
tails in the even system. All terminating decimals in the
bounds denote exact rationals.

\subsection{Factoring out a logarithm}
In the equations of \sref{sec:volterra} we take $\kappa=0$
in \eqref{eq:volasym} and $l=(1+w)/96$. Place a hat over each of $a,c,D,B,F,U,V$
to indicate multiplication by $\exp(-l\xi\log\xi)$.
This factor is one at zero and at one. In a product with
fractions $t_i$ of the argument we now have the extra factor
\[
              \exp\left(l\xi\sum_i t_i\log t_i\right)
\]
inside the expectation with the hatted inputs. It is analytic
at zero. The absolute series for this factor is bounded
coefficientwise by $\exp(\lambda_0\xi)$ for the triple product,
and by $\exp(\mu_0\xi)$ for the double product, with
\[
 |l|\le0.01474,\qquad \lambda_0=0.0163,\qquad
                         \mu_0=0.0103 .
\]
Indeed $|1+w|\le\sqrt2$, and by concavity the entropy is
at most the logarithm of the number of arguments. The first
nine terms of the exponential series give $\log3<1.1$ and
$\log2<0.694$.

Consider the hatted odd equations as power series at zero.
The terms of degree at most one are given by
\eqref{eq:volasym} without the logarithm. They satisfy the
coefficient equations by that expansion. At order $j\ge2$
the high coefficients use only lower orders, and on the
fundamental terms the norm of the same-order part is at most
$3/(2j+1)$ by the Dirichlet marginal. Thus the formal solution
exists uniquely and is even in the Fourier index.

For each degree take the larger of the absolute fundamental
coefficients of $\hat a,\hat c$, and separately the larger
of their sums of absolute values over positive high frequencies.
We claim that the sums over $j\ge2$ of these two bounds,
weighted by $j$, are at most
\[
                         R=0.030,\qquad Z=0.039
\]
respectively. We verify strict improvements on any partial
sum with an additional factor $u^j$, $0\le u\le1$.
Those sums vanish at $u=0$, so the improvements give the
bounds by continuity for every partial sum. All coefficient
comparisons use nonnegative series, truncating outputs to
the chosen order.

For the calculation a pair $(a,b)$ bounds the sum of the
series and the sum for its Euler derivative. Pairs add
componentwise and multiply by
$(a,b)(c,d)=(ac,ad+bc)$. Scalars denote $(a,0)$ and $[\,]_{2}$
denotes the second entry. Put
\[
 \begin{gathered}
 d=0.00695\ge |b_1|,\quad t=1/24,\quad
 f_1=(d,d),\quad g_1=(t,t),\\
 f_2=(R/2,R),\quad g_2=(Z/2,Z),\qquad
 f=f_1+f_2,\quad g=g_1+g_2,\\
 E_x=(1,x)/(1-x),\qquad E=E_{\lambda_0}.
 \end{gathered}
\]
Thus $f$ bounds the fundamental deviation from one, $g$
the positive high part. The exponential pair $E_x$ follows
from $\exp(x)\le(1-x)^{-1}$ for $0\le x<1$.
Use
\begin{align*}
 P_1&=(3f_1+g_1)/3+(3f_2+g_2)/5,\\
 P_2&=(3f^2+2fg+2g^2)/15+
                       (f^3+gf^2+2g^2f+4g^3/3)/105,\\
 P_3&=1+(3f_1+9g_1)/3+(3f_2+12g_2)/5\\
    &\qquad +(3f^2+24gf+12g^2)/15+
                 (f^3+12gf^2+12g^2f+4g^3)/105 .
\end{align*}
The single deviations use $\E t_i=1/3$,
$\E t_i^2=1/5$ for their first and higher orders.
Two and three deviations use $\E t_1t_2=1/15$,
$\E t_1t_2t_3=1/105$. For the fundamental coefficient
at frequency one there are three pure sign choices.
With one high index only $3,-1,-1$ and its permutations
are possible. For two high absolute indices there are at most
two sign choices for each placement, and for three there
are at most four. Including the multiplier $1/3$ gives
$P_1,P_2$. For the positive high output there is one pure
choice, and with a single high of index three and two
fundamentals there are three sign choices for each placement.
All other terms with high inputs use at most four choices.
These counts give $P_3$ before the high multiplier.
The latter has absolute series bounded by
$\xi/(3(8-\xi))$ with pair $(1/21,8/147)$.

Subtracting the degree-one contributions in the majorants
gives the desired improvements
\begin{align*}
 [P_1]_{2}-(3d+t)/3+[E]_{2}-\lambda_0+
            [(E-1)P_1+E P_2]_{2}&<0.0297,\\
              [E P_3(1/21,8/147)]_{2}-t&<0.0378 .
\end{align*}
The subtractions remove the degree-one terms of the
nonnegative bounds, evaluated at one to bound all partial
sums at $u\le1$. In particular no cancellation in the
actual coefficients is required. The resulting series
converge with one derivative up to $\xi=1$.
Undoing the normalization and using \lem{lem:oddvol}
identifies the solutions.

For any $K$ among $\hat D,2\hat B,2\hat F$ we have $K(0)=e^2/3$,
where $e$ is supported on $\{\pm1\}$ with both entries one. The common estimates are
\begin{equation}\label{eq:arcK}
 \begin{aligned}
 |K_0(\xi)-2/3|&\le0.020\xi,& |K'_0(\xi)|&\le0.028,\\
 \|(K(\xi)-K(0))_{\ne0}\|_1&\le0.097\xi,&
                 \|K'_{\ne0}(\xi)\|_1&\le0.127 .
 \end{aligned}
\end{equation}
For verification, set $f_*=f_1+3f_2/4$, $g_*=g_1+3g_2/4$.
Including the constant terms, the two pairs for the zero
and nonzero components are bounded by
\begin{align*}
 \tfrac23 E_{\mu_0}\big(1+f_*+(f^2+g^2)/8\big),\\
 \tfrac23 E_{\mu_0}\big(1+f_*+2g_*+(f^2+4fg+2g^2)/8\big).
\end{align*}
Here the moments for one argument in the double product
are $1/2,3/8$, and $\E_2 t(1-t)=1/8$. There are two signs
giving zero when the absolute indices agree. For nonzero
output there are two choices with two fundamentals and at
most four otherwise. Subtracting $2/3$ from the first
entry of each pair gives \eqref{eq:arcK}.

\subsection{Enclosing the even equations}
We now use $h=1,k=0$ in \eqref{eq:evenvol}.
The even solutions are symmetric in $n$ by uniqueness and
the symmetry of the kernels. In this subsection and the next
we use $A=2/3$, $B=1/3$ and the variables
\begin{equation}\label{eq:arcstates}
 \begin{gathered}
 y=\hat U_0,\quad Y=(1-\xi)^{1/3}y,\quad
 x=2\hat U_2,\quad z=\hat V_0,\quad t=2\hat V_2,\\
 u_H=\|\hat U_{|n|\ge4}\|_1,\quad v_H=\|\hat V_{|n|\ge4}\|_1,\\
 (F,X,Z,T)=(1,0,0,0)+\int_0^\xi (y,x,z,t)\dd v .
 \end{gathered}
\end{equation}
The letter $F$ here denotes a primitive and the kernel
in \eqref{eq:kervol} is used only with a hat.
Let $(a,b,c,d,u,v)$ be upper bounds for the integrals from
zero to the current argument of
$(|y|,|x|,|z|,|t|,u_H,v_H)$, respectively.
We give pointwise estimates on any interval
$[l_0,h_0]\subset[0,1]$ where the integral bounds hold.
All quantities used on right sides are bounds over that
interval or over the indicated history.

In a convolution the kernel at $\xi-\xi'$ acquires a factor
\[
 J=\exp\left(l\left((\xi-\xi')\log(\xi-\xi')
                   +\xi'\log\xi'-\xi\log\xi\right)\right).
\]
Since $\re l\ge0$, we have $|J|\le1$,
$|J-1|\le0.011 h_0$ and
$\partial_\xi J=l J\log(1-\xi'/\xi)$.
At either endpoint in the convolution $J=1$.
Use
\begin{equation}\label{eq:arcerrors}
 \begin{aligned}
 d_0&=0.020 h_0,\qquad d_2=0.097 h_0,\qquad
                    e_i=d_i+0.011 h_0 A\quad(i=0,2),\\
 E_U&=e_2 a+(e_0+e_2)(b+u),\quad
 E_V=e_2 c+(e_0+e_2)(d+v),\\
 E_x&=d_2+E_U+E_V/2,\quad E_t=d_2/2+E_V+E_U/2,\\
 E_z&=(d_0+e_0 a+e_2(b+u)/2)/2+e_0 c+e_2(d+v)/2 .
 \end{aligned}
\end{equation}
The letters $E_x,E_t$ in \eqref{eq:arcerrors} are error
bounds. In particular $E_x$ bounds the sum over nonzero
outputs in the first equation due to replacing all kernels
by their constant terms. Indeed the zero and nonzero
deviations in \eqref{eq:arcK} have bounds $d_0,d_2$ in
the source and $e_0,e_2$ in a convolution. For a contribution
from nonzero inputs to zero output, the maximum nonzero
coefficient of a kernel is bounded by half its nonzero sum
by symmetry. This gives $E_z$, including the factor $1/2$
on terms with $\hat F$.

Define linear forms on $P=(F,X,Z,T)$ by
\[
 \begin{aligned}
 R_x(P)&=AF+AX+BZ+BT,\qquad
 R_t(P)=BF+BX+AZ+AT,\\
 R_z(P)&=BF+(B/2)X+AZ+BT .
 \end{aligned}
\]
The first two nonnegative frequencies and their reflections
in \eqref{eq:evenvol} give
\begin{equation}\label{eq:arclinear}
 \begin{aligned}
 |(3+\xi)x-R_x(P)|&\le Bu+Bv/2+E_x,\\
 |(\xi-w^{-1})z-R_z(P)|&\le E_z,\\
 |(\xi+3w^{-1})t-R_t(P)|&\le Bu/2+Bv+E_t,\\
 u_H&\le (Bb+4Bu+Bd/2+2Bv+E_x)/(15+l_0),\\
 v_H&\le (Bd+4Bv+Bb/2+2Bu+E_t)/(15-h_0).
 \end{aligned}
\end{equation}
For these bounds, the constant kernel $e^2/3$ has entries
$A,B,B$ at $0,2,-2$. Its full sum is $4B$, and only the
shift by two away from zero sends a frequency of modulus two
to the tail. The last divisors use $n^2-1\ge15$ there.

As in \eqref{eq:volpsi}, write
$(\xi-1)y=A\int_0^\xi y+\psi(\xi)$, now with the hatted
kernels and the factor $J$. Thus
\[
              Y'=-(1-\xi)^{-2/3}\psi',\qquad Y(0)=-A .
\]
We use provisional bounds on the whole history through
the current point,
\begin{equation}\label{eq:arcboot}
 |Y|\le7/4,\qquad |x|,|z|,|t|,|\psi'|\le1/2,\qquad
                                    u_H,v_H\le1/16 .
\end{equation}
Then
\begin{equation}\label{eq:arcy}
 \begin{split}
 |\psi'-Bx-Bz-Bt/2|\le E_y
   :={}&0.028(1+a+c/2)\\
       &+0.127(b+u+(d+v)/2)/2+0.049 .
 \end{split}
\end{equation}
In the derivative the three boundary terms are exactly
$Bx+Bz+Bt/2$. The direct $y$ term was removed.
Differentiating the hatted kernels costs the first two
terms by \eqref{eq:arcK}. For the derivative on $J$ use
\[
 \int_0^\xi|\log(1-v/\xi)|(1-v)^{-1/3}\dd v\le9/4,
           \qquad \int_0^\xi|\log(1-v/\xi)|\dd v=\xi
\]
by scaling. The contribution is at most
\[
 0.01474\left((A+0.020)\tfrac74\,\tfrac94+
      (A+0.097)\tfrac34\,\tfrac9{16}+(A+0.020)/4\right)<0.049 .
\]
Differentiation on $\xi<1$ is justified by the integrable
logarithm, first off the endpoint and then by a limit.
These formulas also give continuity of $\psi'$ at zero.

\subsection{Finite arithmetic}
We specify the disk calculation for \eqref{eq:arcbound}. Divide
$[0,1]$ into sixteen closed intervals of equal length with
disjoint interiors. At the midpoint $p_m$ of each use
\[
       W=\frac{p_m^2-1+2\ii p_m}{1+p_m^2},\qquad
       |w^{-1}-W|\le d_w=1/16 ,
\]
since $|(w^{-1})'|\le2$ on the real axis. For this whole
parameter interval use the cells
$[l_0,h_0]=[\xi_i,\xi_{i+1}]$,
$\xi_i=1-(1-i/96)^3$, $0\le i<96$. Put
$m=(l_0+h_0)/2$, $\Delta=h_0-l_0$, $\delta=\Delta/2$ and
\[
 \Delta_F=\tfrac32\big((1-l_0)^{2/3}-(1-h_0)^{2/3}\big),
                  \qquad \Delta_Y=3/96 .
\]
These are the integrals of $(1-\xi)^{-1/3}$ and
$(1-\xi)^{-2/3}$ on the cell.

At the left end we have disks for $P,Y$ with centers $P_c,Y_c$
and radii $r_P,r_Y$. Initially the disks are points as specified
in \eqref{eq:arcstates} and $Y_c=-A$. The six integral bounds
start at zero. To bound the entire cell, leave the centers fixed
and use
\[
 \begin{gathered}
 r_Y^*=r_Y+\Delta_Y/2,\qquad M_Y=|Y_c|+r_Y^*,\\
 r_P^*=r_P+(\Delta_F M_Y,\Delta/2,\Delta/2,\Delta/2).
 \end{gathered}
\]
Increase the first four integral bounds by the same increments
as $r_P$ and the last two by $\Delta/16$ each. In the estimates
on the cell, including \eqref{eq:arcerrors}, use these increased
bounds. All these estimates follow from \eqref{eq:arcboot}
on any initial part of the cell where it holds.

From \eqref{eq:arclinear} use the disks with centers
\[
 x_c=R_x(P_c)/(3+m),\quad z_c=R_z(P_c)/(m-W),\quad
                   t_c=R_t(P_c)/(m+3W)
\]
and radii
\[
 \begin{aligned}
 r_x&=\big(R_x(r_P^*)+Bu+Bv/2+E_x+\delta|x_c|\big)/(3+l_0),\\
 r_z&=R_z(r_P^*)+E_z+(d_w+\delta)|z_c|,\\
 r_t&=\big(R_t(r_P^*)+Bu/2+Bv+E_t+(3d_w+\delta)|t_c|\big)/(3-h_0).
 \end{aligned}
\]
Here $|\xi-w^{-1}|\ge1$ since $\re w\le0$. For $\psi'$ use \eqref{eq:arcy} with
$g_c=Bx_c+Bz_c+Bt_c/2$ and $r_g=E_y+Br_x+Br_z+Br_t/2$.
Bound $|x|,|z|,|t|,|\psi'|$ by the moduli of the centers plus
the radii, and use \eqref{eq:arclinear} for the tails.

The initial bounds in \eqref{eq:arcboot} hold strictly.
Indeed at zero $|x|=2/9$, $|z|=1/3$, $|t|=1/9$ and both
tails vanish. The boundary terms in $\psi'$ and the direct
kernel derivative give $|\psi'(0)|\le11/54+0.028$.
The cell estimates strictly improve \eqref{eq:arcboot} as
reported below. Continuity therefore gives the bounds on each
cell and at the last endpoint in the sense of limits. For the next cell use the old left disks plus the disks
\[
 \begin{gathered}
 (\Delta_F Y_c,\Delta_F r_Y^*),\quad
 (\Delta x_c,\Delta r_x),\quad
 (\Delta z_c,\Delta r_z),\quad
 (\Delta t_c,\Delta r_t),\quad
 (-\Delta_Y g_c,\Delta_Y r_g)
 \end{gathered}
\]
in the order $F,X,Z,T,Y$. Increase the old six integral bounds
by $\Delta_F M_Y$ for the first and by $\Delta$ times the
respective cell bounds for the other five.

For reproducibility, take $N_0=10^{15}$. Replace each modulus
of a center with squared modulus $q$ by
$(1+\lfloor\sqrt{\lfloor N_0^2q\rfloor}\rfloor)/N_0$.
After each cell round the two coordinates of each updated
center down to multiples of $1/N_0$, add $2/N_0$ to its
updated radius and round that radius up on the same grid.
Round the six updated integral bounds up as well. All other
operations are rational and exact. Over the $16\cdot96$
cells the upper bounds, in the order
$|Y|,|x|,|z|,|t|,u_H,v_H,|\psi'|$, are at most
\[
      (1.51,\ 0.236,\ 0.386,\ 0.243,\ 0.026,\ 0.022,\ 0.318).
\]
At the sixteen final endpoints $\re Y_c+r_Y<-0.0956$.
Since the hat factor is one at $\xi=1$, $Y(1)=\mathcal L_1(w)$.
This proves \eqref{eq:arcbound}.

\section*{Use of artificial intelligence}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.

\end{document}